\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{mathtools,amssymb,array,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\definecolor{sea}{HTML}{006D88}
\definecolor{clay}{HTML}{B84A17}
\definecolor{violetblue}{HTML}{644DAB}
\definecolor{ink}{HTML}{374754}
\usepackage[colorlinks,bookmarksnumbered,linkcolor=sea,citecolor=sea,urlcolor=sea,
  pdftitle={Galerkin resolution of tangent spaces at a reaction-diffusion fold},
  pdfauthor={Haibo Lu}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newcommand{\head}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\step}[2]{\head{Step #1. #2}}
\newcommand{\ep}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\nm}[1]{\lVert#1\rVert}
\newcommand{\nn}[2]{\lVert#1\rVert_{#2}}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Reach}{\mathcal U}
\newcommand{\Sing}{\mathcal S}
\newcommand{\Arc}{\mathcal C}
\newcommand{\HH}{\mathrm H}
\newcommand{\PP}{\mathcal P}
\newcommand{\unit}[1]{\phi_{#1}}
\newcommand{\eA}{\mathbf e_a}
\newcommand{\eB}{\mathbf e_b}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\rel}{\operatorname{rel}}
\newcommand{\Tend}{T_{\Box}}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\ang}{\mathfrak G}
\newcommand{\normspace}{\mathcal X}
\newcommand{\poly}{\mathcal P_{\ep}}
\newcommand{\EE}{\mathcal E}
\newcommand{\HHH}{\mathcal H}
\newcommand{\DD}{\mathcal D}
\newcommand{\FF}{\mathcal F}
\newcommand{\Tobs}{T_{\mathrm o}}
\newcommand{\Rem}{\mathfrak R}
\newcommand{\Bfull}{\mathfrak B}

\title[Tangent spaces at a reaction--diffusion fold]{Galerkin resolution of tangent spaces at a reaction--diffusion fold}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{}

\begin{document}
{\fontencoding{OT1}\fontsize{5}{6}\selectfont}
\begin{abstract}
We compare first-hit tangents at a reaction--diffusion fold
on a fixed small Neumann $H^h$ ball of slow fluctuations, $h>1/2$,
adjoining omitted slow axes at Galerkin rank $N$. On locally
forward invariant embedded $C^1$ manifolds the differential
of the slow mean at entry must be nonzero with kernel equal
to the entrance graph tangent. Entrance derivatives are
uniformly bounded and homogeneous centres lie within $O(\ep)$
of the attracting equilibrium at $\ep=0$.
For every such family the worst projection gap
tends to one as the time-scale ratio $\ep\downarrow0$
for $N\le c/\sqrt\ep$. For fast and slow reactions
$f=u^2-v$, $g=0$ this holds for $N\le c/\ep$.
If $g_{vv}\ne0$ at homogeneous entry for $\ep=0$, it holds for $\log N\le c/\ep$
assuming diagonal entrance derivatives at zero for all ranks
and a uniform $H^{-s_0}$ derivative bound throughout the PDE
ball, $1/2<s_0<\min(1,h)$. We construct one family per system
attaining convergence for $N\ge D/\ep$ and $\log N\ge D/\ep$,
respectively.
\end{abstract}
\maketitle

\section{Introduction}
By the time a slowly diffusing field reaches a fold, its short
waves may be exceedingly small. Can we neglect them when we
approximate the tangent space of a slow manifold? Even
a variation that has almost disappeared can contribute a
unit vector to the tangent space. Its direction depends on
the interaction of waves throughout the passage.

Engel, Hummel, Kuehn, Popovi\'c, Ptashnyk and Zacharis
\cite[\S6]{E} ask about the joint limit of increasing Galerkin
rank and decreasing time-scale ratio near a fold. In particular,
they ask whether one can obtain a limiting invariant manifold
uniformly in the small parameter. A related question about
continuing the Galerkin approximation past the fold occurs in
Zacharis \cite[\S1.6]{Z}. We study the tangent spaces in this
problem for a class of manifolds with all slow modes free at
entry. The equations on a fixed interval are
\[
 u_t=\Delta u+f(u,v,\ep),\qquad
 v_t=\ep\big(\Delta v-1+g(u,v,\ep)-\av{g(u,v,\ep)}\big),
\]
with Neumann conditions, smooth reactions and leading fast
terms $u^2-v$. Brackets denote spatial average.

At slow mean $\av v=b_0>0$ we prescribe a small ball of
fluctuations of $v$ and choose $u$ as a $C^1$ function of
this input. Its derivative is uniformly bounded and its
central value is homogeneous, within $O(\ep)$ of the attracting
equilibrium at $\ep=0$. A selection specifies such graphs and
locally forward invariant embedded $C^1$ manifolds continuing
them through the fold. At entry the tangent directions with
zero slow mean are exactly the graph directions, even at a
boundary. At rank $N$ we use the first $N$ cosine
coefficients of the same input, counting the
constant. We compare full tangents, including the direction
of motion, at the first hits of a common nonnegative mean of
$u$. Following \cite{Fold}, we adjoin the omitted slow axes to
the finite tangent. We measure the gap by the operator norm
of the difference of the two orthogonal projections and take
its supremum over the input ball. The ball and the projections
use the same Sobolev order $h>1/2$. The radius stays fixed.

\subsection{Dependence on the selection}
For one entrance the author's earlier manuscript
\cite[Construction~5.2, Theorems A--C]{Fold} reports convergence
at fixed $\ep>0$ and opposite iterated tangent limits, even
though the set limits agree in weaker norms. We prove that
for every selection in Definition~\ref{def:selection} the
worst gap tends to one as $\ep\downarrow0$, uniformly over
levels and $N\le c/\sqrt\ep$ for some $c>0$. Thus the limits
differ whenever the fixed-$\ep$ limit is zero. Under uniform
$C^1$ entrance convergence, Theorem~\ref{thm:fixed} characterizes
convergence at exit by equicontinuity of the finite tangents
at fixed slow mean along the orbits, with time measured as a
fraction of the travel time.

How much larger must the rank be? In
\cite[(5.5), Construction~5.2]{Fold} the slow modes below
$J=\lceil e^{B/\ep}\rceil$ are prescribed together
$J^{-2h-6}$ before entry. For $J\le j<N$ the
\emph{increment} is the difference of successive solution
paths at the same equation rank $N$. Its slow coefficient
in mode $j$ is prescribed at the current time.
For this family \cite[Theorem~C]{Fold} reports a gap tending
to one for $N<J$. A class criterion even gives a second
exponential. Take length $\pi$ and a smooth class containing
relative neighbourhoods of $(u^2-v,0)$ and $(u^2-v-2v^2,0)$
in a sufficiently high finite $C^l$ norm on a fixed local box.
Fix common small sections and $J$ as in \cite[(6.1), (A.0)]{Fold}.
Along $N\to\infty$, $\ep\downarrow0$, \cite[Theorem~10.6]{Fold}
reports the following equivalence. Every pair admits its own
fixed ball about zero with tangent convergence uniform in
input and level if and only if
\[
 (2h+2)\liminf\frac{\log N}{(J-1)^2}>b_0 .
\]
The example excluding equality uses a coefficient in $g$ flat
in $\ep$ at zero \cite[Proposition~A.1]{Fold}.

For each smooth pair we construct a \emph{different entrance}
for which $\log N\ge D/\ep$ suffices. Below $J$ we group
slow modes by rate. At entry we prescribe the first block
directly and each later block on its own increment.
From $J$ onwards we prescribe the current slow coefficient
in each added mode on its increment. Later increments can
alter earlier physical coefficients
(see \eqref{eq:group}, \eqref{eq:tail}--\eqref{eq:chart}).
These initial and current data together with time give
mixed coordinates. We extend the inverse differential by
zero on the orthogonal complement of the augmented tangent.
For $B>D$ sufficiently large and $e^{D/\ep}\le N<J$, the
gap tends to zero but the relative error of this mixed
inverse tends to one (Proposition~\ref{prop:mixed}).

For the matching lower bound assume the entrance derivative
at zero preserves frequencies at every rank including the PDE.
In the first two cases assume also that the PDE entrance
derivative is uniformly bounded throughout the ball in order
$-s_0$, $1/2<s_0<\min(1,h)$.
At homogeneous attracting entry at $\ep=0$, suppose either
$g_{vv}\ne0$ or $g_u f_{vv}\ne0$ with $g$ locally affine in
$u,v$. Every such selection has gap tending to one for
$\log N\le c/\ep$ for some $c>0$. The same conclusion holds
with only frequency preservation beyond admissibility if
$g=g(v,\ep)$ near entry and
$\partial_v^j\partial_\ep^l g_{vv}(b_0,0)\ne0$ for some
$j,l\ge0$. In all three cases two PDE inputs can agree
in the first $N$ coefficients while their tangent gap tends to one.

For $f=u^2-v$, $g=0$ every selection has gap tending to one
for $N\le c/\ep$, already for one slow input supported on
the first harmonic and fully retained for $N\ge2$.
One construction gives convergence for $N\ge D_1/\ep$.
Both optimal orders compare a necessary bound for every
selection in the stated class with an attainable one.
Equation \eqref{eq:prepared} bounds the differences in value
and first derivative between the entrance and the elliptic graph.
Even with this estimate, $C^1$ convergence of entrances and
gap convergence of tangents at fixed $\ep>0$ give no common
sufficient rank (Proposition~\ref{prop:norate}).

\subsection{How a small variation changes the plane}
A slow wave of frequency $j$ decays under free diffusion at
rate $\ep(j\pi/L)^2$ in fast time, where $L$ is the interval
length. For $j\asymp\ep^{-1/2}$ this rate can cross the rate
of contraction of the fast mean. We find a background on
which a slow variation then reaches the section almost parallel
to the fast mean axis. The normalized velocity is already
close to this axis. The span of the two vectors contains a direction close
to the slow mean axis, which the low-rank tangent misses.
The unpublished notes
\cite[Theorem~25.4 and Lemma~25.5]{Long} already treat this
transfer at full PDE rank. Their more general entrance allows
a correction in the nonfree slow modes. Their \emph{comparison}
of unrelated entrances \cite[Corollaries~23.3 and~25.6]{Long}
uses, for smooth reactions, bounded split graph derivatives and
a growing number $K$ of free slow modes with
$\ep^2((K-1)\pi/L)^6=O(1+|\log\ep|)$.
We prove the transfer for the full slow entrance and compare
directly with every finite equation rank up to $c/\sqrt\ep$,
including bounded ranks. The separate choice of the background
in this proof also permits inputs with vanishing observed
coefficients.

To obtain an information bound, we generate the background
from differences of frequencies in a band near $e^{\kappa/\ep}$
for a small constant $\kappa>0$.
When the slow equation depends on $u$, a change of the fast
entrance can affect precisely the low frequencies we want to
prescribe. We estimate this effect by adjusting slow inputs
at successively lower frequencies.

For $f=u^2-v$, $g=0$ and a negative first cosine as slow
input, we keep the actual fast mean and start an auxiliary
fast fluctuation at zero. This fluctuation has nonnegative
Fourier coefficients, as does the auxiliary adjoint above
the test frequency. Controlling the transient error in the
actual adjoint, we show that an omitted slow variation can
excite a much lower fast mode.

For the upper bounds we group slow modes by decay rate.
When we add a group, we prescribe the change in some rows at
entry and in others beyond exit. We use the adjoint equation
to estimate combinations of the resulting tangent vectors
after compensating for diffusion. With pure slow diffusion
we can exploit spatial analyticity and shift the division
between initial and terminal conditions.

\subsection{Related approximations}
Hummel and Kuehn \cite[arXiv version, \S\S5.1--5.2]{HK} construct graphs by
splitting the slow field and solving a backward history problem.
Under their respective semigroup and gap hypotheses,
\cite[arXiv version, Theorem~3.1]{EHK} and \cite[Proposition~3.3]{E}
compare graph values over the same free slow subspace.
The restriction on that subspace and the fixed-rank passage
theorem of \cite{E} are detailed in Section~\ref{sec:results}.
Our continuations use the original diffusion rates on every
retained row. Related constructions include explicit graphs
for a linear fast-reaction system \cite[arXiv version, Theorem~3.3]{KLS}
and invariant manifolds for equations with a modified
high-frequency spectrum \cite{KSul}.

The unpublished first-exit analysis
\cite[Theorems~2.3 and~9.1]{Exit} treats independent fast
and slow data and detects omitted pairs through changes in
the exit fields and time. For the split entrances of
\cite[(12.9), (14.1), Theorem~14.1]{Middle}, with integer
$h\ge1$ and bounded derivatives, the reported limit of the
section-map derivatives as $\ep\downarrow0$ and the free
dimension grows is compact. Comparing planes requires
control of directions after division by small singular
values. The present paper develops the rank results of the
author's longer unpublished version \cite[Theorems A--D]{Full}
with the entry condition \eqref{eq:entrytangent}. We give the
arguments needed here, including the results used from the
unpublished analyses.

\head{Organization}
Section~\ref{sec:results} states the rank bounds.
Section~\ref{sec:passage} justifies the first hits and
compares the reached sets. Section~\ref{sec:fixed} gives the
criterion at fixed $\ep$. Section~\ref{sec:detect} and
Appendix~\ref{app:poles} prove the transfer to the fast mean.
Sections~\ref{sec:information} and~\ref{sec:purelower} give
the two stronger lower bounds. We construct the manifolds
in Sections~\ref{sec:groups} and~\ref{sec:extension}, compare
their tangent spaces in Section~\ref{sec:comparison} and
improve the rank for pure diffusion in
Section~\ref{sec:pureupper}.

\head{Conventions and notation}
The spaces are real, with complexification for Fourier
calculations. We identify constants with constant fields
and finite vectors with their zero extensions. Products
carry Hilbert norms. A dot denotes differentiation in fast
time $t$, and $\theta=\ep t$ is slow time. Constants in
$\lesssim$, $O(\cdot)$ and the two-sided comparison $\asymp$
are uniform in rank and small $\ep$ unless indicated otherwise.

\section{Entrances, first hits and optimal ranks}\label{sec:results}
We first specify the data held fixed as the rank changes.
The choice of a manifold can affect the fast entrance field
and both fields at the observation.

\subsection{The equations and sections}
On $(-L/2,L/2)$ we take the real Neumann basis orthonormal
for the average pairing, with
\[
 \chi=\pi(x+L/2)/L,\quad e_0=1,\quad e_j=\sqrt2\cos(j\chi)
 \ (j\ge1),\qquad \mu_j=(j\pi/L)^2,\quad q_j=1+\mu_j .
\]
Write $X^i$ for the space of order $i\in\R$ with squared norm
$\nn wi^2=\sum_{j\ge0}q_j^i w_j^2$, $w_j=\av{we_j}$.
Positive orders use even periodic reflection, so $X^2$
consists of $H^2$ functions with Neumann conditions.
Negative orders use duality under the average pairing.
Fix $h>1/2$ and write $\unit j=q_j^{-h/2}e_j$ for the
corresponding unit vectors of $X^h$. Let $P_N$ retain $0\le j<N$,
$P_\infty=\id$, $\Pi_N=\id-P_N$, $Q=\Pi_1$ and $W^i=QX^i$.
At rank $1\le N\le\infty$ the equations on $(P_NX^h)^2$ are
\begin{equation}\label{eq:pde}
 \begin{aligned}
 \dot u&=\Delta u+P_N f(u,v,\ep),\\
 \dot v&=\ep(\Delta v-1+P_N Qg(u,v,\ep)),\\
 f(u,v,\ep)&=u^2-v+O(\ep+|uv|+v^2+|u|^3).
 \end{aligned}
\end{equation}
We assume $f,g$ are fixed smooth scalar functions near
$(0,0,0)$ and take $0<\ep\le\ep_0$ unless passing to the
singular problem.
Composition precedes projection. We set
\begin{equation}\label{eq:means}
 a=\av u,\quad y=Qu,\quad b=\av v=b_0-\ep t,\quad
 z=Qv,\quad \omega_j=\ep\mu_j .
\end{equation}
Entry is at $b=b_0$ and observations are at $a=\alpha$,
$0\le\alpha\le\rho$. We fix $L$ first, then sufficiently small
$b_0,\rho>0$. For small $b>0$ the negative root of
$f(u,b,0)=0$ is $u_-(b)=-\sqrt b+O(b)$. Put
\[
 u_b=u_-(b_0),\qquad \gamma_b=-f_u^b>0,\qquad
 f_u^b=f_u(u_b,b_0,0),
\]
using the same superscript for other derivatives.
The attracting equilibrium near $u_b$ for frozen $v$ near
$b_0$ in $X^h$ is the solution $U_N(v)\in P_N X^{h+2}$ of
\begin{equation}\label{eq:elliptic}
 \Delta U_N+P_N f(U_N,v,0)=0 .
\end{equation}
It is smooth on a common neighbourhood by inversion of
$\Delta-\gamma_b$ on the retained space. Here $v$ may
have components outside that space.

We use the journal numbering in \cite{E}. To compare (6)--(7)
there with \eqref{eq:pde}, consider the mean subtraction on
p.~6 of \cite{E}. The local reaction $g=v^2$ has the quadratic
order in (7b). The projected reaction $Q(v^2)=2bz+Q(z^2)$
has zero mean and the modal form in (15). At a zero of a
nontrivial $v$ it equals $-\av{v^2}$, so a pointwise
$O(|v(x)|^2)$ bound need not survive projection. We allow
general smooth $g$. For instance at constant $v=b$,
$Q(uv^2)=b^2Qu$ can be nonzero whereas (15) gives zero.

For half-length $a_{\rm dom}=L/2$ (called $a$ in \cite{E}),
the integral-normalized coefficients with index $j+1$ are
$\sqrt{2a_{\rm dom}}$ times ours. Rescaling by $a_{\rm dom}^{-1/2}$
in \cite[(32)]{E} gives the factor $\sqrt2$. Denoting the
section parameter in
\cite[(42)--(44)]{E} by $p_0$ gives
$b_0=p_0^2/\sqrt2$, $\rho=p_0/\sqrt2$. Theorem~4.3 there
fixes equation rank $k_0$ before choosing $\ep_0(k_0)$
and gives $|b_{\rm out}|=O(\ep^{2/3})$ for its section map.
The incoming slow box in (44) becomes
$|z_j(0)|\le C_j\ep^{4/3}$ for $1\le j<k_0$. In particular
its radius in $W^h$ is
$\ep^{4/3}(\sum_{1\le j<k_0}q_j^h C_j^2)^{1/2}$.
The blow-up analysis in \cite[(47)--(50)]{E} separately
sets $a_{\rm dom}=A\ep^{-1/6}$. Here $L$ stays fixed.

The split in \cite[(20), (26)--(29)]{E} prescribes the
fast field and the upper slow modes over $K$ free slow
coefficients. In the indexing of (26),
$K=k_0+1$ and $\mu_{K-1}\le|\omega_A|/\zeta<\mu_K$.
The restriction $\ep<c(\omega_f/\omega_A)\zeta$ in the
comparison of graph values, with $\omega_A,\omega_f<0$
and $0<c<1$, gives $\omega_{K-1}<c|\omega_f|$. Thus
$K=O(\ep^{-1/2})$ for fixed rate bounds.
Proposition~3.3 there estimates the difference of the fast
graph values and the upper slow part in $H^2$ by
$C k_0^{-1}$ times the $H^2$ norm of the free input. We
compare manifolds with all retained slow modes free. At PDE
rank a graph over finitely many slow coefficients alone
cannot supply this entrance. We assume no agreement of the
two constructions on their common modes.

\subsection{Selection and comparison}
We impose the following conditions on individual entrances.
The basic class allows any uniformly bounded first derivative.
For the information bound we will impose one or both of two
additional conditions.

\begin{definition}\label{def:entrance}
Write $B_N(r)$ for the open radius-$r$ ball in $P_NW^h$
and $B(r)=B_\infty(r)$. An \emph{admissible entrance}
is a $C^1$ graph $H_N=H_N^\ep:B_N(r)\to P_N X^h$ with
\begin{equation}\label{eq:entrance}
 \begin{gathered}
 (u(0),v(0))=(H_N(w),b_0+w),\qquad H_N(0)=a_{\rm in}\in\R,\\
 |a_{\rm in}-u_b|\le C\ep,\qquad \sup_w\nm{DH_N(w)}_{h\to h}\le C .
 \end{gathered}
\end{equation}
The constants and the radius are common to the family for
all small $\ep$ and all ranks, while $a_{\rm in}$ may depend on
$N,\ep$. We require no continuity in $\ep$. We call the entrance \emph{calibrated}
if $DH_N(0)\unit j\in\R\unit j$ for $1\le j<N$. It is
\emph{normalized} if it is calibrated and, for some fixed
$1/2<s_0<\min(1,h)$,
\begin{equation}\label{eq:weak}
 \nn{DH_N(w)p}{-s_0}\le C\nn p{-s_0}
 \qquad(w\in B_N(r),\ p\in P_N W^h).
\end{equation}
\end{definition}

Elliptic entrances $H_N(w)=U_N(b_0+w)$ satisfy these
conditions by linearization and the multiplier estimates
of Section~\ref{sec:passage}. A constant translation of
size $O(\ep)$ preserves all these bounds.

We take $r$ sufficiently small after fixing the constants
in \eqref{eq:entrance} and keep it independent of $\ep,N$.
Section~\ref{sec:passage} gives transverse first hits
$T_N=T_N(\alpha,w)$ in fast time and continuation of the
solutions through exit at $\alpha=\rho$.
Write $\eA=(1,0)$ and $\eB=(0,1)$ for the constant unit
vectors, so $db[U,V]=\av V$.

\begin{definition}\label{def:selection}
A \emph{selection} specifies, for every small $\ep$ and
every rank including $\infty$, an admissible entrance and
an embedded $C^1$ manifold $M_N$ in $(P_N X^h)^2$ modelled
on $\R\times P_NW^h$. It contains all solution arcs from
the entrance through exit, continues past exit and is locally
forward invariant, meaning that every point stays on it for
some positive time. Charts are homeomorphisms onto relatively
open subsets with injective differentials of closed range.
At an entry boundary we require a local $C^1$ extension of
the chart and use its full differential to define the tangent.

On $M_N$ the differential of $b$ is nonzero at $b=b_0$.
For every $w\in B_N(r)$ this level coincides locally with
the entrance graph at $Y_N(w)=(H_N(w),b_0+w)$. Even at the
boundary we require the \emph{unaugmented} tangent to satisfy
\begin{equation*}\tag{2.5a}\label{eq:entrytangent}
 T_{Y_N(w)}M_N\cap\eB^\perp
     =\{(DH_N(w)p,p):p\in P_NW^h\}.
\end{equation*}
For conclusions concerning only the PDE or only the finite
ranks, a selection need only be given at those ranks.
Calibration and normalization refer to its entrances.
\end{definition}

The graph directions in \eqref{eq:entrytangent} belong to the
kernel by differentiation. Equality follows at finite rank by
dimension, at an interior point by the regular level theorem,
and when the boundary locally equals the level since its
tangent has codimension one. For a general PDE half-chart,
set equality and $db\ne0$ alone do not suffice. For example,
the side $b_0-b\ge\|u-u_b\|_h^2$ has section $u=u_b$ but
its extended tangent there contains every fast direction.

Corollary~\ref{cor:tracking} gives exponential tracking through
passage after a small change of slow input. We require no
domination over all tangent directions.

Let $E_N(\alpha,w)$ be the tangent of $M_N$ at the hit,
augmented at finite rank by the orthogonal summand
$\{0\}\times\Pi_N W^h$. At positive times the tangent contains
the velocity by forward invariance. Before exit it contains
the fixed-time entrance variations by differentiation of the
family of arcs. At a hit, including exit, we recover them by
subtracting the velocity times the variation of $T_N$ from
the derivative of the first-hit map. At finite rank the $N-1$ independent
variations remain independent by invertibility of the linearized
flow. They have zero slow mean, so together with the velocity
($\dot b=-\ep$) they span the unaugmented tangent. We impose
no spanning assumption at positive times for the PDE.

For a closed subspace $E$ of $\normspace=(X^h)^2$ write
$\PP_E$ for its orthogonal projection. With $0<R<r$ fixed,
put
\begin{equation}\label{eq:gap}
 \begin{aligned}
 \gap(E,F)&=\nm{\PP_E-\PP_F},\\
 \ang_N(\alpha)&=\sup_{w\in\overline B(R)}
 \gap\big(E_N(\alpha,P_Nw),E_\infty(\alpha,w)\big),
 \qquad \ang_N=\sup_{0\le\alpha\le\rho}\ang_N(\alpha).
 \end{aligned}
\end{equation}
The comparison uses one $\ep>0$ and the two orbits' own
hit times. The gap is the larger of the two one-sided
distances of unit balls to subspaces, as follows by squaring
$\PP_E-\PP_F$ on $E\oplus E^\perp$. Hence the gap is at most one.

Fix a sufficiently small $\ep>0$ and prescribe
$H_N(w)=U_N(b_0+w)+a_{\rm in}-u_b$ as in
\cite[(3.20), (8.12)]{Fold},
where $f(a_{\rm in},b_0,\ep)=\ep f_v^b/f_u^b$ and
$a_{\rm in}=u_b+O(\ep)$. By \cite[Definition~2.1, Theorem~8.3]{Fold}
no embedded locally forward invariant $C^1$ PDE manifold
through the homogeneous passage has this graph as the entire
local entry level of an extended chart near zero.
Pairs of high frequencies differing by $0,1$ or $2$ yield
two independent directions in a single low mode in the limit
at positive time. Continuity back to entry would give a pure
fast direction, contrary to \eqref{eq:entrytangent}.

For the finite flow cylinders fix either a common interior time
$t>0$ or a level $\alpha\in[0,\rho]$ with each orbit taken
at its own first hit. By \cite[Theorem~8.3]{Fold} the
augmented tangent projections pulled back by $P_N$ do not
converge uniformly on any neighbourhood of zero.
Using \cite[Lemmas~8.1--8.2]{Fold}, the proof gives
$N_\ell\to\infty$ and $w_\ell\in B_{N_\ell}(r)$ with
$\nn{w_\ell}h\to0$ such that the augmented tangents at
$w_\ell$ and zero, both at rank $N_\ell$, have gap tending
to one. Each finite projection field is continuous, so a
uniform limit would be continuous at zero.

\subsection{The rank bounds}
The first obstruction holds even when the entrance mixes
frequencies at zero. All constants may depend on the reactions,
sections, fixed radius and bounds on entrances.

\begin{main}\label{thm:A}
For every selection there is $c>0$ such that
\[
 \lim_{\ep\downarrow0}\inf_{\substack{1\le N\le c/\sqrt\ep\\
                         0\le\alpha\le\rho}}\ang_N(\alpha)=1 .
\]
\end{main}

The next result concerns recovery of the PDE plane from
exact coefficients. We allow arbitrary dependence of the
prediction on the selection, equations, section and parameters.

\begin{main}\label{thm:B}
Suppose the PDE selection is calibrated and one of the
following conditions holds.
\begin{itemize}
\item We have \eqref{eq:weak} at PDE rank and $g_{vv}^b\ne0$.
\item We have \eqref{eq:weak} at PDE rank, $g$ is affine in
$u,v$ near $(u_b,b_0,0)$ and $g_u^b f_{vv}^b\ne0$.
\item Near $(u_b,b_0,0)$ we have $g=g(v,\ep)$, and
$\partial_v^j\partial_\ep^l g_{vv}(b_0,0)\ne0$
for some $j,l\ge0$.
\end{itemize}
Then for some $c>0$, uniformly for $N\le e^{c/\ep}$ and
$0\le\alpha\le\rho$,
\begin{equation}\label{eq:diameter}
 \sup_{\substack{\nn wh\le e^{-c/\ep}\\ P_Nw=0}}
 \gap(E_\infty(\alpha,w),E_\infty(\alpha,0))=1-o(1).
\end{equation}
Any calibrated finite selection has $\ang_N(\alpha)=1-o(1)$
in this range. For any rule $A$ assigning a bounded linear
operator on $\normspace$ to $P_Nw$,
\[
 \sup_{w\in\overline B(R)}
 \nm{A(P_Nw)-\PP_{E_\infty(\alpha,w)}}\ \ge\
 \begin{cases}
  1/\sqrt2-o(1)&\text{if every value is an orthogonal projection},\\
  1/2-o(1)&\text{in general}.
 \end{cases}
\]
\end{main}

The general bound includes idempotents without self-adjointness.
For attainability we construct actual manifolds. Write
$\|\,\cdot\,\|_{C^1_h}$ for the supremum norm of values and
first derivatives on the entrance ball, using order $h$
in both domain and range. The accuracy at entry depends on
whether $f$ is locally affine in $v$ at $\ep=0$. Set
\begin{equation}\label{eq:beta}
 a_h=\min(h,1),\qquad
 \beta_h=\begin{cases}
 1&\text{if } f_{vv}(\cdot,\cdot,0)=0\text{ near }(u_b,b_0),\\
 a_h&\text{otherwise}.
 \end{cases}
\end{equation}

\begin{main}\label{thm:C}
For every smooth pair in \eqref{eq:pde} there is a normalized
selection with
\begin{equation}\label{eq:prepared}
 \nn{H_N-U_N(b_0+\cdot)}{C^1_h}\le C\ep^{\beta_h}.
\end{equation}
For each fixed small $\ep>0$, $H_N\circ P_N\to H_\infty$ in
$C^1_h$ on $\overline B(R)$ and $\ang_N\to0$ as $N\to\infty$.
There are $D,c>0$ such that
\[
 \sup_{N\ge e^{D/\ep}}\ang_N\le e^{-c/\ep}
 \qquad(\ep>0\ \text{sufficiently small}).
\]
\end{main}

Thus the optimal order of $\log N$ is $\ep^{-1}$ in each
class of Theorem~\ref{thm:B}, with calibration also at finite
rank. For instance the first two cases include
$(f,g)=(u^2-v,u+v^2)$ and $(u^2-v+v^2,u)$, respectively.
In the third, calibration alone suffices even for a reaction
such as $g=\ep v^2$.
For each such selection there is a $c>0$ for which ranks
with $\log N\le c/\ep$ fail even at a fixed gap tolerance in
$(0,1)$. One selection gives convergence for $\log N\ge D/\ep$.
We do not identify a critical constant.
Proposition~\ref{prop:norate} shows that even
\eqref{eq:prepared} and the fixed-parameter conclusions of
Theorem~\ref{thm:C} give no common sufficient rank.

For $g=0$ the slow fluctuation from $P_Nw$ is
$z(t)=e^{\ep t\Delta}P_Nw$. Even in this case
the optimal rank for $u^2-v$ is larger
than the scale in Theorem~\ref{thm:A}.

\begin{main}\label{thm:D}
Let $f=u^2-v$, $g=0$.
\begin{enumerate}
\item Every selection satisfies $\ang_N(\alpha)=1-o(1)$
uniformly in $\alpha$ and $N\le c/\ep$ for some $c>0$.
In fact there is a single $w=-d\cos\chi\in B(R)$ with $d>0$
such that in this range
\[
 \gap\big(E_\infty(\alpha,w),\,F_N\oplus
                     (\{0\}\times\Pi_N W^h)\big)=1-o(1)
\]
uniformly over all $N$-dimensional subspaces $F_N$ of $(P_NX^h)^2$.
\item There is a normalized selection satisfying
\eqref{eq:prepared} and the fixed-$\ep$ conclusions of
Theorem~\ref{thm:C} for which, with some $D_1,c>0$,
\[
 \ang_N\le C N^{-3/2}+e^{-c/\ep}
             \qquad(N\ge D_1/\ep).
\]
\end{enumerate}
\end{main}

In both constructions the two iterated limits are therefore
\[
 \lim_{\ep\downarrow0}\lim_{N\to\infty}\ang_N=0,\qquad
 \lim_{N\to\infty}\lim_{\ep\downarrow0}\ang_N=1 .
\]
Only the second identity follows for all selections from
Theorem~\ref{thm:A}. We will also compare inverse
differentials in specified coordinates. These depend on how
one parametrizes a fixed tangent, whereas \eqref{eq:gap}
is invariant under every change of chart.

\section{Passage, variational estimates and reached sets}\label{sec:passage}
To compare tangent spaces we first need transverse hits
and control of their times as we vary the rank or the
entrance. The same estimates will give sharp errors for
the sets of points reached from the entrance ball.
We allow the fast and slow data at entry to vary independently
in a small $X^h$ neighbourhood of $(u_b,b_0)$ with $\av v=b_0$.
To compare two ranks we also allow the multiplier
\begin{equation}\label{eq:interp}
 \mathcal R=P_N+\lambda\Pi_N,\qquad 0\le\lambda\le1,
\end{equation}
in place of $P_N$ in the reactions on the full space.
The rank-$N$ subspace is invariant at $\lambda=0$.
Our argument adapts \cite[Proposition~3.2 and Lemma~4.1]{Fold}.

For $-h\le i\le h$, $t>0$, $l\ge0$ we have
\begin{equation}\label{eq:scale}
 \nn{uv}i\lesssim\nn uh\nn vi,\quad
 \nm{e^{t\Delta}\Pi_n}_{i\to i}\le e^{-\mu_nt},\quad
 \nm{e^{t\Delta}}_{i\to i+l}\le C_l(1+t^{-l/2}).
\end{equation}
For the product in $X^h$ we put the weight on a largest
frequency in the convolution and use $\ell^1$ summability.
Interpolation with order zero and duality give the other
indices, also for convolution with absolute coefficients.
The heat estimates follow from the multipliers.
Smooth composition on bounded $X^h$ sets of small range
satisfies $\nn{\varphi(v)-\varphi(0)}m\le C_m\nn vm$ for
$m\ge h$. Indeed we may extend $\varphi$ smoothly and
telescope the compositions of $P_{2^k}v$, using blocks of
frequencies $[2^k,2^{k+1})$ for $k\ge0$. The $k$th difference
is the input block times a coefficient with $l$th spatial
derivative bounded by $C_l2^{kl}$, by the chain rule
and absolute summability. The $X^0$ norm of this difference in block $n$ is bounded by the input block norm
times $C_l\min(1,2^{l(k-n)})$. After multiplication by
$2^{m(n-k)}$ this kernel is summable for integer $l>m$.
The constant input is estimated separately. Applying the
estimate to derivatives gives smoothness in $X^h$.
The mild equations therefore give local existence, uniqueness
and smooth dependence by contraction. On interior time
intervals one gains one spatial order at a time by
\eqref{eq:scale}.

\subsection{The singular arc}
At $\ep=0$ we first need a graph containing both the local
equilibria and the orbit leaving the fold with $v$ frozen.
For $a,v$ small there is a $C^3$ function $G(a,v)\in W^h$
with uniformly bounded derivatives, zero for constant $v$,
such that
\begin{equation}\label{eq:froz}
 F(a,v)=\av{f(a+G,v,0)},\qquad
 \Delta G+Q\mathcal R f(a+G,v,0)=G_aF .
\end{equation}
To see this, cut off $f(u,v,0)+v$ smoothly in $\nn uh^2/d^2$
outside $\nn uh\le d$, with support in $\nn uh\le2d$.
The resulting $n(u,v)$ has $u$-Lipschitz bound $Cd$ for
$\nn vh\le d$. On $t\le0$ solve
\[
 \begin{aligned}
 A(t)&=a+\int_0^t(-b+\av{n(A+y,v)})\dd l,\\
 y(t)&=\int_{-\infty}^t e^{(t-l)\Delta}
                  Q\mathcal R(-v+n(A+y,v))\dd l .
 \end{aligned}
\]
For $0<5\omega<\mu_1$ the contraction bounds in supremum
norm with weight $e^{k\omega t}$, $1\le k\le5$, are
$Cd((k\omega)^{-1}+(\mu_1-k\omega)^{-1})$. The fixed points
agree by nesting. The linear equations for the variations
have the same contraction bounds. Products use the sum of
the weight indices. Inductively an order-$k$ variation uses
weight $k$, and its difference at parameters a distance $l$
apart is $O(l)$ in weight $k+1$. For $1\le k\le3$, subtracting
the linearization of the order-$(k-1)$ variation leaves
$O(l^2)$ in weight $k+1$, since each product remainder has
two differences or a lower quadratic remainder. Absorbing
the linear term and evaluating at zero proves the assertion
for $G=y(0)$. Constant histories include the equilibria.
Translation, with a short forward continuation, gives
invariance. Differentiating the resulting graph orbit via
its mean gives \eqref{eq:froz} by the mild equation.

At zero $F_b=-1$, $F_a=0$, $F_{aa}=2$.
At constant $v$ the derivative in every mean-zero direction
vanishes by averaging. Thus $F=0$ has the form
$b=\mathcal B(a,z)$ with $\mathcal B_{aa}\ge c>0$ and
$\mathcal B_z(a,0)=0$. At its minimum $(a_f(z),b_f(z))$
we have $|a_f|+|b_f|\le C\nn zh^2$. Write $d(v)=b-b_f(z)$.
Factoring $\mathcal B-b_f$ by $(a-a_f)^2$ and inverting the
signed square root gives the attracting branch
\begin{equation}\label{eq:root}
 U(v)=a_-+G(a_-,v),\quad
 a_-=a_f(z)-\sqrt d\,D(\sqrt d,z),\quad F_a(a_-,v)\le-c\sqrt d
\end{equation}
with $D$ positive, bounded away from zero and uniformly
Lipschitz. For frozen $v$ the linear part of the equation
for $e=y-G(a,v)$ in \eqref{eq:transverse} is a small
perturbation of $\Delta$ on $W^h$, giving transverse
stability. We follow
\begin{equation}\label{eq:reduced}
 \bar v_\theta=\Delta\bar v-1+\mathcal R Q g(U(\bar v),\bar v,0),
 \qquad \bar v(0)=b_0+w
\end{equation}
to $d=0$ at age $\Theta$. Write $v_*=\bar v(\Theta)$ and
$a_*=a_f(Qv_*)$. We then follow $(a+G(a,v_*),v_*)$ for
$a_*\le a\le\rho$. This is the unique local outgoing arc
up to time translation, since $F(a,v_*)\asymp(a-a_*)^2$
and every orbit tending to the fold backwards satisfies
the history equations. Denote the concatenation at rank $N$
by $\Arc_N(w)$, for $w\in P_N W^h$ small. Write $\Gamma_N(w)$
for the positive-parameter arc from the chosen entrance up
to the first hit of $\rho$.

\subsection{First hits on the fixed ball}
We give the passage bounds, including the uniformity needed
when we perturb the data by exponentially small amounts.
With $\beta_h$ from \eqref{eq:beta}, set
$\lambda_h=\min(\beta_h,2/3)$.
The distance $d_{\ord,i}$ between
oriented arcs in order $i$ is the infimum of their uniform
$(X^i)^2$ distances over increasing homeomorphisms matching
their parameter intervals.

\begin{prop}\label{prop:pass}
The reduced contact is unique and $b_0/2<\Theta<2b_0$.
For small positive $\ep$ all stated first hits, also through
$2\rho$, are transverse and satisfy
$b_0/2<\ep T_N<2b_0$. At exit $\dot a\ge c_\rho>0$.
After a short initial strip, from a fixed age $\theta_0>0$
through the enlarged exit, we have
\begin{equation}\label{eq:speeds}
 p=a_\theta\ge c,\qquad q=y_\theta,\qquad
 \nn qh\le d_1p,\qquad \nn{z_\theta}h\le d_1,\qquad |\dot a|\le C
\end{equation}
with $d_1$ arbitrarily small for small initial neighbourhoods
and $\ep_0$. For homogeneous data the hits satisfy
$\ep T_N=b_0+O(\ep^{2/3})$ and $\dot a\ge c\ep^{2/3}$.
From exact elliptic data $u(0)=U(v(0))$ the oriented
distance to the singular arc in order $h$ is $O(\ep^{\lambda_h})$.
All bounds hold also for \eqref{eq:interp}.
\end{prop}

\begin{proof}
We first control the velocities, then compare the passage
with the regular and frozen parts of $\Arc_N$. We work up to
departure from a small box of means containing the passage
to $2\rho$ or age $3b_0$. The initial strip is
$0\le\theta\le\theta_r$ with $0<\theta_r<b_0/4$ fixed
sufficiently small, and $\theta_0=\theta_r/2$. We choose
the sizes of the initial neighbourhoods after $\theta_r$.

\step{1}{Relaxation}
If the initial distance to $(u_b,b_0)$ is $\delta$, then
$\nn yh+\nn zh\le C\delta$. Indeed, subtracting the reaction
at the means and using smallness of $f_u$ gives
\[
 \nn{y(t)}h\le C e^{-ct}\delta+
 C\int_0^t e^{-c(t-l)}\nn{z(l)}h\dd l .
\]
The slow source is bounded by $C(\nn yh+\nn zh)$ in slow
units, so Gronwall gives the assertion. For the reduced
equation use $\nn{QU}h\lesssim\nn zh$. Away from zero in
slow time the same bounds hold at each fixed higher spatial
order by successive interior smoothing. In each step we gain
one order by \eqref{eq:scale} on a shorter interval,
using the fluctuation gap for the fast integral and the
elliptic equation for $QU$ on the reduced orbit.
Thus $\nn{z_\theta}h\le C\delta$ there. The height $d$
stays positive on the initial strip since $|b_f(z)|\le C\delta^2$.
From $\theta_0/4$ onward,
$d_\theta=-1-Db_f(z)[z_\theta]\in[-3/2,-1/2]$ on both paths.
This gives $\Theta=b_0+O(\delta^2)$, with convergence
of $\bar v$ at contact in every fixed order by the velocity
bounds.

On the initial strip the equation for
$u-U(v)$ has operator $\Delta-\gamma_b\mathcal R$ plus a
small bounded perturbation and source
$O_{X^h}(\ep)-\ep DU(v)[v_\theta]$. The inverse of this
unperturbed operator gains two derivatives uniformly,
including at $\lambda=0$. Inverting the elliptic linearization
by a Neumann series in $X^h$, we get
\begin{equation*}\tag{3.6a}\label{eq:duage}
 \nn{DU(v)[v_\theta]}h
 \lesssim\nn{f_v(U(v),v,0)v_\theta}{h-2}
 \lesssim 1+\theta^{\beta_h-1}.
\end{equation*}
For $h\ge1$ use \eqref{eq:scale} at $h-2$ and
$\nn{v_\theta}{h-2}\le C$. This works also for $h<1$
in the first case of \eqref{eq:beta}, since the multiplier
$f_v(U(v),v,0)$ then depends only on $U(v)$ and is bounded
in $X^{h+2}$. In the remaining case use \eqref{eq:scale}
at $-h$ and the slow heat estimate
$\nn v{2-h}\le C(1+\theta^{h-1})$.
This integrable bound justifies starting the equation at
positive time and passing to zero. Convolution with $e^{-ct}$
gives, uniformly on the strip,
\begin{equation}\label{eq:relax}
 \nn{u-U(v)}h\le C e^{-ct}\nn{u(0)-U(v(0))}h+
 C\ep^{\beta_h}(1+t)^{\beta_h-1}.
\end{equation}
This also keeps the solution near entry with negative mean
and costs $O(\ep)$ in the slow time integral.

\step{2}{An increasing fast mean}
By smoothing,
$\nn{u_\theta}h=O(1/\ep)$ at $\theta_0/4$. In
\[
 (u_\theta)_t=\Delta u_\theta+
     \mathcal R(f_u u_\theta+f_v(-1+z_\theta))
\]
subtract the constant $-f_v^b/\gamma_b>0$ from $u_\theta$.
The new source is arbitrarily small for a short strip, small
$\delta$ and small $\ep$. By stability $u_\theta$ is close
to this constant from $\theta_0/2$ to the end of the strip.
Subsequently, with $m=\nn qh$ and $p>0$,
\[
 \dot p\ge-\delta_1p-C\delta m+1/2,\qquad
 D_t^+m\le-(\mu_1-\delta_1)m+C\delta(p+1).
\]
Here $D^+$ is the upper right derivative,
$\nn{Q f_u}h+\nn{Qf_v}h\le C\delta$, and multiplication
by $f_u$ costs $\delta_1<\mu_1/4$ throughout the box.
For $p\ge c$ with $c$ small and then $\delta$ small,
$D_t^+(m-d_1p)<0$ on $m=d_1p$, and $\dot p>0$ on
$p=c$, $m\le d_1p$. This proves \eqref{eq:speeds}.
The reduced mean increases after the initial strip as well,
since $F_v[\bar v_\theta]>1/2$ and $F_a<0$.

\step{3}{Approach to the fold}
For $e=y-G(a,v)$, from $\theta_0/4$ onwards,
\begin{equation*}\tag{3.7a}\label{eq:transverse}
 \dot e=\Delta e+(Q-G_a\av{\cdot})\mathcal R
              (f_u(a+G,v,0)e)+O_{X^h}(\nn eh^2+\ep).
\end{equation*}
Indeed \eqref{eq:froz} cancels the motion in $a$ and
$\ep G_v[v_\theta]=O_{X^h}(\ep)$. The linear perturbation
costs less than $\mu_1/2$. From age $\theta_0/2$,
\begin{equation}\label{eq:fastclose}
 \nn eh\le C\ep,\qquad \dot a=F(a,v)+O(\ep).
\end{equation}
Set $\eta=\ep^{1/3}$. From $\theta_0/2$ until
$d=D_0\eta^2$, $D_0$ large and fixed, we claim
\begin{equation}\label{eq:barrier}
 |a-a_-(v)|\le C\ep/d,\qquad
 \nn{v-\bar v}h\le C\ep(1+|\log d|).
\end{equation}
The first error $w_1$ satisfies
$D_t^+ w_1\le-c\sqrt d\,w_1+Cw_1^2+C\ep/\sqrt d$
by \eqref{eq:root}. At $w_1=C_1\ep/d$ the right side is
negative for large $C_1$ and then large $D_0$.
This increasing barrier starts above the error by
\eqref{eq:relax}. Until the earlier of its endpoint and
$\Theta$, the difference between the roots at $v,\bar v$
is bounded by $C\nn{v-\bar v}h/\sqrt d$ by \eqref{eq:root}.
Indeed $|\sqrt d-\sqrt{d(\bar v)}|\le|d-d(\bar v)|/\sqrt d$.
Since $d^{-1/2}$ is uniformly integrable in slow time,
the second estimate follows by Gronwall in the slow equation
and integration of \eqref{eq:relax} and $\ep/d$.
At $\Theta$ we would have $d=o(\eta^2)$ if the endpoint
had not occurred. Thus it precedes $\Theta$ by $O(\eta^2)$
and there $a_*-a\asymp\eta$ by \eqref{eq:root}. Before this
endpoint $a<0$ at least through age $b_0/2$ by smallness of
$\delta$ and \eqref{eq:barrier}.

\step{4}{Time through the fold}
Once $d\le-\eta^2$,
\[
 \dot a\ \ge\ c\big((a-a_f(z))^2+\eta^2\big)
\]
by convexity, $F_b< -1/2$ and \eqref{eq:fastclose}.
The same inequality with smaller $c$ holds for the derivative
of $a-a_f(z)$ since $\dot z=O_{X^h}(\ep)$. Thus the
remaining fast time to $2\rho$ is at most $C/\eta$ by
integration. The time from the endpoint of \eqref{eq:barrier}
to $d=-\eta^2$, if needed, is also $O(1/\eta)$ by the
height derivative. Consequently $v-v_*=O_{X^h}(\eta^2)$
throughout this final part, and $\dot a\ge c_\rho$ at exit
since $|a_*|<\rho/4$. This justifies continuation in the
box and all the first hits.

For homogeneous data we need a lower bound also at $a=0$.
In $X=a/\eta$, $\tau=(\theta-b_0)/\eta^2$ the equation on
bounded sets is $X_\tau=X^2+\tau+O(\eta)$. At $\tau=-D_0$,
\eqref{eq:barrier} gives $-2\sqrt{D_0}\le X\le-\sqrt{D_0}/2$.
All limiting scalar solutions from this compact interval
remain bounded and negative through $\tau=0$. Indeed a
large negative constant is a lower barrier, at a zero for
$\tau<0$ the derivative is negative, and a zero at $\tau=0$
would give $X'=0$, $X''=1$ there. Continuous dependence thus
gives $\tau\ge c>0$ at every observation. Hence
$\dot a\ge c'(a^2+\eta^2)$ there by \eqref{eq:pde}.
This recovers the order of the planar delay
\cite[Theorem~2.1]{KS} needed here.

\step{5}{Matching the arcs}
For exact elliptic data the errors on the initial strip are
$O(\ep^{\beta_h})$ at equal times and $O(\ep)$ on its interior
by \eqref{eq:relax} and the slow equation. We match equal
fast means starting near $\theta_0$, interpolating the slow
time shift of order $\ep$ linearly from $\theta_0/2$.
The slow-time velocities are bounded on this part of the
strip. Up to the endpoint of \eqref{eq:barrier},
\[
 |b-\mathcal B(a,z)|\le C\big(\sqrt d\,|a-a_-(v)|
                        +|a-a_-(v)|^2\big)\le C\eta^2 .
\]
From there to $a_*$ this still holds by $|a-a_*|=O(\eta)$
and $\nn{v-v_*}h=O(\eta^2)$. Replacing $v$ by $\bar v$ at
equal time, extended constantly after $\Theta$, costs
$O(\eta^2)$ in the residual. For fixed $a$,
$\av{\bar v}-\mathcal B(a,Q\bar v)$ decreases at rate at
least $1/2$ up to contact and vanishes at the matched age.
Thus the shift costs $O(\eta^2)$, including any excess past
$\Theta$. For $a\ge a_*$ we compare directly to $v_*$.
In both parts \eqref{eq:fastclose} and Lipschitz continuity
of $G$ at equal mean give the claimed distance.
\end{proof}

\subsection{Variations at fixed time and at fixed mean}
For rank errors an estimate with exponential growth in time
would be insufficient. A change of the time variable in the
linearized equation gives two bounds with different uses.
One controls the response to a source at fixed time. The other
compares orbits at equal fast mean.

\begin{lemma}\label{lem:forward}
In every order $-h\le i\le h$ the fixed-time linearized evolution
with $\delta b=0$ has norm at most $C(1+\ep^{-1})$ on any
subinterval through the enlarged exit, and at most $C$ on the
initial strip. Each fixed number of input derivatives in $X^h$
has a polynomial bound in $1/\ep$, uniform on the initial strip.
At slow ages bounded away from zero the first time derivatives
of these variations have polynomial bounds in the corresponding
order. Here we differentiate in the independent initial fields.

Let $\Gamma,\Gamma'$ be two positive-parameter arcs to exit as in
Proposition~\ref{prop:pass} at ranks $N,\infty$ with initial
distance $d$ in order $i$ and the same initial slow mean.
Then
\begin{equation}\label{eq:compare}
 d_{\ord,i}(\Gamma,\Gamma')\le C(d+N^{i-h-2}).
\end{equation}
For the same rank omit the last term. At a common fast mean
from a fixed negative regular level to exit the same bound holds
for the field distance, the difference of slow times and the
difference of $\dot a$.
\end{lemma}

\begin{proof}
We interpolate the data and use \eqref{eq:interp} to interpolate
the equations. Write $\delta$ for differentiation at fixed time.
The extra sources for rank change are $\Pi_N f$ and
$\ep\Pi_N Qg$, both with zero mean. Their heat integrals on any
subinterval cost at most
\begin{equation}\label{eq:heatgain}
 C N^{i-h}\int_0^\infty
   (e^{-\mu_Nt}+\ep e^{-\ep\mu_Nt})\dd t\le C'N^{i-h-2}.
\end{equation}
This holds also with $\Delta-\gamma_b\mathcal R$ in the fast
field. On the initial strip the additional fast self-interaction
$\mathcal R(f_u+\gamma_b)$, acting by multiplication before
projection, is small enough to absorb by \eqref{eq:scale}.
Gronwall on the slow equation thus gives a uniform bound
$C D$ for the variation, where $D=d+N^{i-h-2}$ and the rank
term is omitted for fixed equations.

From $\theta_0$ onwards, or starting later, use $p,q$ of
\eqref{eq:speeds} and set
\[
 X=\delta a/p,\qquad Y=\delta y-qX,\qquad Z=\delta z,\qquad
 B=f_uY+f_v\{Z+(1-z_\theta)X\}.
\]
The slow time variation at equal mean is $-X$. Subtracting
$X$ times the differentiated fast equation for $u_\theta$
gives
\begin{equation}\label{eq:moving}
 \begin{aligned}
 \dot X&=\av B/p,\\
 \dot Y&=\Delta Y+Q\mathcal R B-(q/p)\av B+\Pi_N f,\\
 \dot Z&=\ep\{\Delta Z+\mathcal R Q[g_u(Y+(p+q)X)+g_v Z]
                                           +\Pi_N Qg\}.
 \end{aligned}
\end{equation}
We omit the two extra sources for fixed equations.
We have $\av{f_v(1-z_\theta)}\le-c$ and
$|\av{f_uY}|\le C\delta_2\nn Yi$ with $\delta_2$ small by the fluctuation
bounds. With stars for running supremum norms, scalar integration
using $\int_{t_0}^t e^{-c\int_l^t p^{-1}}\dd l/p(l)\le1/c$
and the fluctuation gap give
\[
 X^*\le C(D+Z^*)+C\delta_2 Y^*,\qquad
 Y^*\le C(D+Z^*+X^*).
\]
Here the initial norms of $X,Y$ are $O(D)$ also for a restart
with data of size $d$, since $\nn qh/p\le d_1$.
After absorption the last equation of \eqref{eq:moving} costs
an integral of $C\ep(1+p)$, uniformly bounded by the time
interval in slow units and the increase in $a$.
Thus $X^*+Y^*+Z^*\le C D$ by Gronwall. At fixed time
$\delta u=Y+(p+q)X$ costs $C(1+p)D$, giving the claimed
linear bound. On the initial strip, bounded forcing in the
fast equation and $\ep$ times bounded forcing in the slow
equation give bounded solutions by the initial argument.
Higher derivatives now follow by induction from their product
sources and variation of constants. On an interior interval
one can gain one spatial derivative twice by \eqref{eq:scale}
on successively shorter strips before applying the equation
for the time derivative.

At equal mean the fluctuation variations are $Y,Z-z_\theta X$,
of size $O(D)$. A common negative level in the initial strip
strictly after $\theta_0$ is reached there by all the solutions,
after shrinking the data. The hits are differentiable in the
interpolation parameter by transversality. Integration in that
parameter proves the equal-mean bounds, including the speed by
$\dot a=\av f$. Use equal times up to $\theta_0$ and interpolate
the slow time changes linearly up to this negative level, where
the velocities in slow time are bounded by Step~2 of the proof
of Proposition~\ref{prop:pass}.
This proves \eqref{eq:compare}.
\end{proof}

The first estimate of Lemma~\ref{lem:forward} allows a short
tracking argument. We state it for all the entrances, without a
domination assumption on their highest modes.

\begin{cor}\label{cor:tracking}
For an admissible entrance let $z(0)$ be in a smaller ball and
let $d=\nn{u(0)-H_N(z(0))}h$ be sufficiently small.
There is a solution $(\widetilde u,\widetilde v)$ from the
graph with
\[
 \nn{\widetilde z(0)-z(0)}h\le C\sqrt\ep\,d,\qquad
 \nn{(u,v)(t)-(\widetilde u,\widetilde v)(t)}h
                      \le C e^{-ct}d
\]
through the earlier exit. The two exit times in fast units
and the exit fields differ by at most $C e^{-c'/\ep}d$.
\end{cor}

\begin{proof}
We use the regular strip ending at $t_0=\theta_0/\ep$.
Let $\alpha_\ep$ be the midpoint of the gap in the full
slow spectrum containing $\gamma_b/4$, taking either gap
in case of equality with a rate. Then $\alpha_\ep\to\gamma_b/4$
and the gap has length comparable to $\sqrt\ep$. Let $P$
select the available nonconstant slow rows below $\alpha_\ep$. For the difference $r$ of the given solution
and the desired one set
\[
 Pr_v(t_0)=0,\quad (Q-P)r_v(0)=0,\qquad
 r_u(0)=u(0)-H_N(z(0)-Pr_v(0)).
\]
In supremum norm weighted by $e^{\alpha_\ep t}$ the initial
fast operator $\Delta-\gamma_b$ has integral cost $C$.
The slow integrals forward above the cut and backward below it
have norm $O(\sqrt\ep)$ including $\ep$, by the slow gaps
there. On a ball of radius $C d$ the output Lipschitz bounds
in the two components are
$C(\delta\nm{\delta r_u}+\nm{\delta r_v})$ and
$C\sqrt\ep(\nm{\delta r_u}+\nm{\delta r_v})$ respectively,
where $\delta$ can be made small by the size of the strip and
data. A large fixed relative weight on the slow component
gives contraction. The slow difference costs $C\sqrt\ep\,d$.
The inputs stay in the prescribed neighbourhood for small $d$
since the smaller ball leaves a fixed margin. At $t_0$ the error is
$O(e^{-c/\ep}d)$. The polynomial forward bound of
Lemma~\ref{lem:forward} then gives, for the running supremum
$M$ of the difference from $t_0$ to the earlier exit,
\[
 M\le C\ep^{-1} e^{-c/\ep}d+C\ep^{-2}M^2 ,
\]
by variation of constants with a quadratic remainder. Continuity
gives $M\le C e^{-c'/\ep}d$, which also yields exponential
decay in $t$ since $t\le 2b_0/\ep$.
Transversality at $\rho$ and the velocity bounds give the exit
estimates.
\end{proof}

\subsection{Positions on the reached arcs}
The gap in Theorem~\ref{thm:A} is compatible with convergence
of positions. The following consequences of
Lemma~\ref{lem:forward} concern the sets actually reached
from $\overline B_N(R)$. We include only the solution
arcs through exit. Write $\Reach_N^\ep,\Sing_N$
for the unions of $\Gamma_N,\Arc_N$ on that ball, $d_{\HH,i}$
for Hausdorff distance in order $i$, and
\[
 r_{N,i}=N^{i-h}\quad(N<\infty),\qquad r_{\infty,i}=0,\qquad
 \delta_{N,i}=\sup_{w\in\overline B_N(R)}
              \nn{H_N(w)-U_N(b_0+w)}i .
\]
Distances are understood up to closure. We also measure the
entrance difference $d_{N,i}=\sup_{w\in\overline B(R)}
\nn{H_N(P_N w)-H_\infty(w)}i$ at fixed $\ep$.

\begin{prop}\label{cor:sets}
For $-h\le i\le h$ and all admissible entrances,
\begin{align}
 d_{\HH,i}(\Reach_N^\ep,\Sing_\infty)
  &\asymp \sup_{w\in\overline B(R)}
       d_{\ord,i}(\Gamma_N(P_Nw),\Arc_\infty(w))\notag\\
  &\asymp\ep^{\lambda_h}+r_{N,i}+\delta_{N,i},\label{eq:sets}\\
 \sup_{w\in\overline B(R)}
 d_{\ord,i}(\Gamma_N(P_Nw),\Gamma_\infty(w))
  &\asymp r_{N,i}+d_{N,i}\qquad(N<\infty).\label{eq:actual}
\end{align}
At fixed finite $N$, convergence of $\Reach_N^\ep$ to $\Sing_N$
is equivalent to $\delta_{N,i}\to0$. At fixed $\ep$, for
normalized entrances and $i<h$, Hausdorff convergence to
$\Reach_\infty^\ep$ is equivalent to $d_{N,i}\to0$.
For both constructions in Theorems~\ref{thm:C}
and~\ref{thm:D}\textup{(2)} the limits in both orders
give $\Sing_\infty$ for $i<h$.
\end{prop}

\begin{proof}
Subtraction in \eqref{eq:elliptic} near entry yields
\begin{equation}\label{eq:ellrank}
 \nn{U_N(v)-U_\infty(v')}i
       \lesssim\nn{v-v'}i+N^{i-h-2}
\end{equation}
by absorption after applying $(\Delta-\gamma_b P_N)^{-1}$
on the full space. On the omitted rows $j\ge N$ this inverse
has multiplier $-1/\mu_j$, so it maps the $X^h$-bounded
source $\Pi_N f$ to a term of size $O(N^{i-h-2})$ in $X^i$.
At the same rank omit the rank error. Comparing the actual arc to the PDE arc from
exact elliptic data by \eqref{eq:compare} and then using
Proposition~\ref{prop:pass} bounds the oriented supremum
in \eqref{eq:sets} from above. This supremum dominates the
Hausdorff distance. For \eqref{eq:actual} use \eqref{eq:compare}
and the initial endpoints, taking $w=R\unit N$ for the
missing mode.

For the lower bound, the singular entrance $w=R\unit N$
tests the missing slow mode at finite rank. Any actual
entrance point close to $\Sing_\infty$ must be close to
its initial regular part by the slow mean. The elliptic
estimate then bounds $\delta_{N,i}$ by a constant times
$d_{\HH,i}+r_{N,i}$. When the distance is bounded below,
boundedness gives this conclusion as well.
For the remaining term use the homogeneous exit, where
$b\le-c\ep^{2/3}$ and $z=0$. At every singular point,
\[
 b\ge b_f(z)\ge-C\nn z0^2\ge-C\nn z{-h}\nn zh.
\]
Indeed the fold equilibrium has $\nn y0\lesssim\nn z0$
by the fluctuation equation. Averaging the Taylor expansion
about the means thus gives $|f(a_f,b_f,0)|\lesssim\nn z0^2$,
and $f(a_f,0,0)\ge0$, $f_v<-1/2$. This proves the bound
even in order $-h$.

If $\lambda_h=h<2/3$, for each small $\ep$ we use the
input $w_\ep$ of Lemma~\ref{lem:lag} below. The corresponding
exactly prepared PDE point has distance at least $c_R\ep^h$
from the singular union. By \eqref{eq:compare} and
\eqref{eq:ellrank} it is within $C(r_{N,i}+\delta_{N,i})$
of the positive rank-$N$ union. These two terms are already
bounded by a constant times the Hausdorff distance.
This proves \eqref{eq:sets}.

At fixed finite $N$ the upper bound and the argument on the
initial regular part apply to $\Sing_N$ with no rank error.
At fixed $\ep$ sufficiency follows from \eqref{eq:actual}.
For necessity, match a finite entrance point to a PDE point
at distance $o(1)$. By the clock its time is uniformly $o(1)$.
On order-$h$ balls the heat operators tend uniformly to the
identity in $X^i$, $i<h$, by finite projection. Hence the
two initial fields agree up to $o(1)$ in $X^i$. On this ball
$H_\infty$ is uniformly continuous in order $i$ by
\eqref{eq:weak} and the strong bound. Indeed for $i\ge-s_0$
interpolate the outputs, and for $i<-s_0$ interpolate the
inputs up to $-s_0$. Replacing the matched slow input by the
specified $w$ therefore costs $o(1)$ since
$\nn{\Pi_N w}i\lesssim r_{N,i}$.

For the two constructions, \eqref{eq:prepared} gives convergence
to $\Sing_N$ at each fixed rank. Passing to this limit in
\eqref{eq:sets} gives $\Sing_N\to\Sing_\infty$ for $i<h$.
In the other order use \eqref{eq:actual} with the uniform
convergence of entrances at fixed $\ep$, and then
\eqref{eq:sets} at PDE rank.
\end{proof}

The remaining lower bound in \eqref{eq:sets} comes from the
loss of a fixed fraction of the amplitude of a slow wave
in one unit of fast time. We give the argument of
\cite[Lemma~7.1]{Fold} for exact elliptic data.

\begin{lemma}\label{lem:lag}
Suppose $1/2<h<1$ and $f_{vv}(\cdot,\cdot,0)$ does not vanish
identically on any neighbourhood of $(u_b,b_0)$. For every
sufficiently small fixed $R>0$ there exist $c_R,\ep_R>0$
such that for each $0<\ep<\ep_R$ there is $w_\ep\in B(R)$
for which the PDE solution from
$(U_\infty(b_0+w_\ep),b_0+w_\ep)$ has distance at least
$c_R\ep^h$ from $\Sing_\infty$ in order $-h$ at $t=1$.
\end{lemma}

\begin{proof}
For $v^0=b_0+c_1e_1+c_2e_2$, evaluation of
$(U_\infty(v^0),v^0)$ at the left endpoint has derivative
columns $\sqrt2(f_v^b/(\mu_l+\gamma_b),1)^{\mathsf T}$,
$l=1,2$, at zero, where $f_v^b=f_v(u_b,b_0,0)$.
The columns are independent, so by the inverse function
theorem we can choose $\nn{v^0-b_0}h<R/2$ such that
$B=f_{vv}(U^0,v^0,0)\not\equiv0$, with $U^0=U_\infty(v^0)$.
Write $\mathcal L=\Delta+f_u(U^0,v^0,0)$,
$D=f_v(U^0,v^0,0)$ and $P=-\mathcal L^{-1}B/2$.
The operator $\mathcal L$ is self-adjoint strictly negative.

Fix $0<d<R/2$ and set
\[
 j=j(\ep)=\left\lceil\frac{L}{\pi\sqrt\ep}\right\rceil,\qquad
 \delta=d q_j^{-h/2},\qquad w_\ep=v^0-b_0+\delta e_j .
\]
Then $\nn{w_\ep}h<R$, $\ep\mu_j\to1$ and
$\delta^2\asymp\ep^h$. For $v(0)=b_0+w_\ep$, uniformly on $[0,1]$,
$v(t)=v^0+\delta e^{-\omega_jt}e_j+O_{X^h}(\ep)$.
For $0\le l\le1$ we have
\begin{equation}\label{eq:lagell}
 U_\infty(v^0+\delta l e_j)=U^0+\delta^2 l^2 P+o_{X^0}(\delta^2).
\end{equation}
Indeed $\nn{D e_j}{-1}=O(1/j)$ since $D$ is smooth.
Coercivity of $-\mathcal L$ from $X^1$ to $X^{-1}$ gives
an $X^1$ bound $C(\delta/j+\delta^2)$ for the change in $U$,
by absorbing the small terms containing that change. Since
$\delta/j=o(\delta^2)$, the only quadratic contribution at
order $\delta^2$ comes from
$B e_j^2/2=B(1+e_{2j}/\sqrt2)/2$. The oscillatory term is
$o(1)$ after inversion, proving \eqref{eq:lagell}.

For the actual fast equation, the spatial supremum of $u-U^0$ is
$O(\delta)$ on $[0,1]$ by the heat equation and Gronwall.
The linear forcing $D\delta e^{-\omega_jt}e_j$ costs
$O(\delta/j)$ in $X^0$ after convolution with
$e^{t\mathcal L}$, by its $Ct^{-1/2}$ bound from $X^{-1}$
to $X^0$ from form norm equivalence. The remaining forcing
costs $O(\delta^2)$, since $\ep=o(\delta^2)$.
It follows that $\nn{u-U^0}0=O(\delta^2)$, so the quadratic
products involving this fast change are $o_{X^0}(\delta^2)$.
Removing $B e_{2j}$ by the same convolution estimate yields
\[
 \delta^{-2}(u(t)-U^0)\to
 e^{t\mathcal L}P+
       \int_0^t e^{(t-l)\mathcal L}e^{-2l}B/2\dd l
       \quad\text{in }X^0 .
\]
The $O_{X^h}(\ep)$ slow error changes the current
equilibrium by $o_{X^0}(\delta^2)$ by \eqref{eq:ellrank}.
Subtracting its leading change $e^{-2t}P$ by
\eqref{eq:lagell} and using $\mathcal L P=-B/2$ leaves $2\int_0^t e^{(t-l)\mathcal L}e^{-2l}P\dd l$ in this
limit. At $t=1$ it is nonzero by the strictly positive scalar
spectral multiplier and $P\ne0$. Since every nearby singular
point is on the initial elliptic branch, \eqref{eq:ellrank}
at equal rank bounds the distance below by $c\delta^2$ in
order $-h$. This is the required bound.
\end{proof}

Theorem~\ref{thm:D}\textup{(1)} uses a single input. In
Lemma~\ref{lem:lag} the input must vary. For fixed
$w\in B(R)$, approximation
by finite sums and the heat multiplier bound give
$\theta^{1-h}\nn{e^{\theta\Delta}w}{2-h}\to0$.
The slow source convolution costs $O(\theta^h)$ in $X^{2-h}$
since the kernel costs $O(\theta^{h-1})$. Thus
$\nn{v_\theta}{-h}=o(\theta^{h-1})$ uniformly for
$0<\theta\le\ep$ as $\ep\downarrow0$. By \eqref{eq:scale} in
order $-h$ and $-h\ge h-2$, the first inequality in
\eqref{eq:duage} gives the same bound for
$\nn{DU_\infty(v)[v_\theta]}h$. With exact preparation, integrating
the lag equation up to $t=1$ therefore costs
$O(\ep)+o(1)\ep^h\int_0^1 t^{h-1}\dd t=o(\ep^h)$.
At age $\ep$ the two slow mild equations have the same initial
heat term and bounded sources, so $\nn{v(1)-\bar v(\ep)}h=O(\ep)$
in fast and slow time respectively. By \eqref{eq:ellrank}
the distance to the corresponding reduced point is $o(\ep^h)$.

\section{Tangent convergence at fixed positive parameter}\label{sec:fixed}
We now pass from positions to tangent planes. Under the
entrance convergence in Theorem~\ref{thm:C}, control of the
change of the finite planes in time characterizes convergence
at exit.

Fix a selection as in Definition~\ref{def:selection} and
$\ep>0$ small. For $w\in\overline B(R)$ and $T=T_N(\rho,P_Nw)$,
let $E_N^0(s,w)$ be the intersection with $\eB^\perp$ of the
augmented tangent along this arc at $t=sT$, $0\le s\le1$.
For the augmented plane $E$ we have $\PP_E\eB\ne0$ by
regularity at entry and $\dot b=-\ep$ at positive times.
Thus the fixed-mean plane varies continuously in gap in $s$,
since its projection is $\PP_E-\PP_{\R\PP_E\eB}$.

\begin{theorem}\label{thm:fixed}
For such a selection suppose $H_N\circ P_N\to H_\infty$ in $C^1_h$ on
$\overline B(R)$. Then $\ang_N(\rho)\to0$ if and only if
the paths $s\mapsto E_N^0(s,w)$ for finite $N$ are
equicontinuous in gap, uniformly in $N,w$. In that case
\[
 \sup_{s,w}\gap(E_N^0(s,w),E_\infty^0(s,w))\longrightarrow0,
 \qquad \ang_N\longrightarrow0 .
\]
\end{theorem}

\subsection{Coordinates along an arc}
We use the diagonalization in \cite[\S18]{Long} and give
the argument for the family of arcs needed here. In
$\eB^\perp=\HHH^h=X^h\times W^h$ consider
\begin{equation}\label{eq:fixedlin}
 V'=(-T\DD+C(s))V,\qquad \DD=\diag(-\Delta,-\ep\Delta).
\end{equation}
This is the linearized evolution with $T$ held fixed,
extended by uncoupled heat on missing rows. The reaction
derivative $C$ includes $T$ and the projections. Bounds in
this section may depend on $\ep$.

Throughout the proof we use sequences
\begin{equation}\label{eq:weakseq}
 N_l\to\infty,\qquad w_l\rightharpoonup w
               \quad\text{in }\overline B(R),
\end{equation}
allowing $N_l=\infty$. The fast entrance values and derivatives
converge in norm along these sequences. Indeed $H_\infty$
and $DH_\infty$ are uniform limits of continuous functions
of finitely many coordinates. In particular the limiting derivatives are
compact operators. The initial slow data converge weakly.
At positive times the solutions converge strongly in order
$h$ to the PDE solution from $w$, uniformly away from zero.
Indeed the initial heat terms converge there by compactness
and on the whole interval in $L^1$ in time by boundedness.
Gronwall in the mild equations gives the assertion, including
a short extension past exit. Thus velocities converge away
from zero by smoothing, and hit times converge by transversality,
also for levels tending to any given level. In particular
$T$ converges and the uniformly bounded $C(s)$ converge strongly
on each vector for $s>0$.

\begin{lemma}\label{lem:fixeddiag}
There are norm-continuous isomorphisms $S(s)$ of $\HHH^h$,
uniformly bounded with their inverses, with $S(0)$ as close to
$\id$ as desired, such that the evolution of $S(s)^{-1}V(s)$
from $a$ to $s\ge a$ is
\begin{equation}\label{eq:fixeddiag}
 \diag_i\exp\left(-T\lambda_i(s-a)+\int_a^s d_i(r)\dd r\right),
 \qquad |d_i|\le C_* .
\end{equation}
Here $i$ indexes field and frequency, with rate $\lambda_i$
in $\DD$. Along \eqref{eq:weakseq} the operators $S$ converge
in norm uniformly in $s$, and the primitives of each fixed
$d_i$ converge uniformly.
\end{lemma}

\begin{proof}
For a high rate $\lambda_i=r^2$ there is at most one other
row within $c_\ep r$, by the two quadratic spectra. It is
in the opposite field, at comparable frequency separated from
the first by at least $c_\ep r$. The two matrix entries of
$C$ between these rows are $O_\ep(r^{-h})$. Indeed the
multipliers are bounded in $X^h$, so their coefficients at
the sum and difference frequencies have this bound and the
two Sobolev weights are comparable.

After removing $e^{-T\lambda_i s}$ from a solution, prescribe
initial value one on $i$, zero on all other rows of rate at
least $\lambda_i$, and terminal zero on lower rates. On
the distant rows the two integrals have supremum norm cost
$O_\ep(1/r)$ by the rate gaps. We can solve on them by
contraction for given values on the one or two close rows.
On each close row include $C_{ii}$ or the corresponding
diagonal entry in the scalar equation. Its propagator costs
$O_\ep(1)$ in the prescribed direction. The remaining
couplings cost $O_\ep(r^{-a_h})$, including the response
through the distant rows. Thus another contraction gives an
$i$th entry $\mathfrak a_i(s)=\exp(\int_0^s C_{ii})+O_\ep(r^{-a_h})$,
and all other entries together have norm $O_\ep(r^{-a_h})$.
Divide by this positive $i$th entry to obtain column $i$ of
$S$. The row equation bounds $d_i=\mathfrak a_i'/\mathfrak a_i$ uniformly. The squared column errors
from the identity are summable since $a_h>1/2$.

Choose a sufficiently high cut with large gap $G$ in the
combined rates, possible by counting $O_\ep(\sqrt D)$ rates
up to $D$. Propagate the low coordinate space from zero.
Its high norm stays at most $C_\ep/G$ times its low norm.
Indeed at ratio $q$ of these norms the upper derivative of
the ratio is bounded by $-TGq+\nm C(1+q)^2$ by the two energy
inequalities, first on finite projections and then by passage
to the limit. Inside this cone the low norm decays at most
exponentially at a rate bounded for the fixed cut. The low
projection is therefore invertible on the propagated space.
Normalizing this projection to the identity and using the
high columns gives an operator uniformly close to the identity.
For \eqref{eq:fixeddiag} use instead the propagated low columns
times $e^{T\lambda_i s}$, so $d_i=0$ on these rows. This
finite change and its inverse are uniformly bounded and it
is the identity at zero.

On each prescribed column the integral equations converge
by applying the operators to the limiting solution. Strong
convergence at positive times and boundedness give convergence
of the integrals uniformly in $s$. For varying $T$ one can
first approximate a fixed continuous integrand by its finite
projections. The contractions or ordinary forward evolution
then give column convergence, including the normalizing
factors and hence the primitives. Uniform square summability
of the high column errors gives norm convergence of $S$
and norm continuity in $s$.
\end{proof}

\subsection{Transport of the tangent and convergence}
In the new coordinates we can recover the tangent from the
entrance variations even though the flow smooths those
variations at every positive time.

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
We establish a graph representation, then use it in both
directions of the criterion.

\step{1}{Compact slopes}
By \eqref{eq:entrytangent}, after adjoining the missing slow axes,
\[
 E_N^0(0,w)=\{(DH_N(P_Nw)P_Np,p):p\in W^h\}.
\]
The slope has finite rank for finite $N$ and is compact at
PDE rank by the assumed norm convergence. Set
$\widetilde E(s)=S(s)^{-1}E_N^0(s,w)$. Choosing $S(0)$ close
enough to $\id$ in terms of \eqref{eq:entrance} preserves
invertibility of the slow projection at zero. The transformed
slope is still compact since $S(0)-\id$ is compact by the
column construction.
Write $G(s)$ for the slope wherever the plane is a graph,
and $D_f,D_z$ for the two propagators from zero in
\eqref{eq:fixeddiag}. Then on finite slow vectors
\begin{equation}\label{eq:diagslope}
 G(s)=D_f(s)G(0)D_z(s)^{-1}.
\end{equation}
Indeed for every finitely supported $p$, $q=D_z(s)^{-1}p$
has finite support. The evolution of $(G(0)q,q)$ belongs to
$\widetilde E(s)$ by inclusion of the fixed-time variations
and the uncoupled heat evolution on missing slow axes. Its
slow component is $p$. Thus the slow projection has dense
range at every time, even before we know it is invertible.

For any fast and slow coordinate projections $P_f,P_z$, on
an interval $[a,b]$ of graphs and $s=(1-\xi)a+\xi b$,
$0<\xi<1$, we have
\begin{equation}\label{eq:threelines}
 \nm{P_fG(s)P_z}\le e^{4C_*(s-a)}
    \nm{P_fG(a)P_z}^{1-\xi}\nm{P_fG(b)P_z}^\xi .
\end{equation}
On finite matrices remove the factors from $d_i$ in the
evolution from $a$. Apply the three-lines theorem to scalar
pairings of the remaining matrix at complex times in the
strip, since the imaginary diagonal factors are unitary.
Restoring the real factors costs at most $e^{2C_*(s-a)}$
at $s$ and $(e^{2C_*(b-a)})^\xi$ from $b$. Finite
approximation gives \eqref{eq:threelines}.

Thus before any first loss of the graph property the slope
is compact, by taking $a=0$, $b>s$ and high input projections.
The projection onto a graph of compact slope differs from
the slow projection by a compact operator. Indeed for
$L=(G,\id)$ the projection is $L(\id+G^*G)^{-1}L^*$. This persists by continuity
at a first loss $s_*$, if any. For $s<s_*$ sufficiently
close, $\PP_{\widetilde E(s_*)}|_{\widetilde E(s)}$ is an
isomorphism since the gap is less than one, so both it
and its adjoint are bounded below. Composing
$(G(s),\id)$ with this isomorphism and then projecting to
the slow field gives identity plus compact, with dense range.
It is invertible. Approximation of the compact part
within $1/2$ by finite rank reduces this to the identity
plus finite rank by factoring out an isomorphism. In the
latter case dense range implies invertibility by finite
dimensionality of the perturbation range. This contradicts loss of the graph
property. Hence $G$ is norm-continuous and compact throughout
and \eqref{eq:diagslope} determines the whole plane.

\step{2}{Necessity}
Take a sequence \eqref{eq:weakseq}. The initial transformed
slopes converge in norm by the entrance assumption and
Lemma~\ref{lem:fixeddiag}. If $\ang_N(\rho)\to0$, the
full exit planes converge in gap to the limiting PDE plane,
by convergence of the PDE points and continuity of the
embedded tangent. Their intersections with $\eB^\perp$
converge too, by transversality. Thus the transformed exit
slopes converge in norm, since projection onto the slow
field is invertible on the limiting transformed plane.

All fixed entries of the slopes converge uniformly in $s$
by \eqref{eq:diagslope}. The input and output tails are
uniformly small by \eqref{eq:threelines}, using norm convergence
to compact slopes at both ends. Thus the slopes converge in
norm uniformly on $[0,1]$. Undoing $S$ gives uniform convergence
in gap along the sequence. Weak sequential compactness and
continuity at bounded ranks now give the required equicontinuity.
For sequences of PDE inputs alone this argument always
applies, since the exit planes converge by continuity.

\step{3}{Sufficiency}
Assume the finite equicontinuity and take \eqref{eq:weakseq}
with finite ranks. The transformed planes remain equicontinuous
along this sequence by Lemma~\ref{lem:fixeddiag}. The limiting
PDE path consists of graphs and has a uniform neighbourhood of
graphs with bounded slopes, by compactness in time. Starting
where norm convergence of the slopes holds, initially at zero,
we therefore have uniformly bounded slopes on a further interval
of fixed positive length, or up to one if sooner. At each time
strictly inside this interval the input and output tails are
uniformly small by \eqref{eq:threelines} from the compact
limit at the left endpoint. Entrywise convergence therefore
gives norm convergence there. Equicontinuity of the planes
extends convergence in gap to the closed interval, uniformly,
and gives convergence of slopes at the right endpoint. Finitely
many steps suffice.

Undoing $S$ and applying also the PDE assertion of Step~2
gives the fixed-mean comparison uniformly by subsequences.
The velocities at the converging normalized hit times
converge and have slow mean $-\ep$. Adjoining them gives
convergence of the full planes. This applies also to varying levels
by taking a convergent subsequence in $[0,\rho]$.
\end{proof}

\section{A variation reaching the fast mean}\label{sec:detect}
We now let $\ep$ decrease without assuming any consistency
between entrances. To prove Theorem~\ref{thm:A} we find a small input
at which two almost parallel tangent vectors span a plane
close to the plane of the two means. One vector is the
velocity. To find the other we must detect a transfer to
the fast mean irrespective of the entrance derivative.
We use the mixed frequency calculation of
\cite[\S\S25.5--25.7, Theorem~25.4 and Lemma~25.5]{Long}
for the full slow entrance. Lemma~\ref{lem:tracker} matches
the low slow modes of two orbits at the end of a short strip.
On the reference orbit we allow an artificial jump in the
fast mean variation \eqref{eq:jump}. Its size will give a
continuous fixed-time variation on the actual orbit satisfying
\eqref{eq:puremean}. With only omitted modes available to
generate the background, the first two cases in
Section~\ref{sec:information} give instead \eqref{eq:vertical},
whose large fast component need not be a mean.

\subsection{Tracking a finite set of slow modes}\label{sec:tracklow}
Write $H=H_\infty$ and use its $a_{\rm in}=H(0)$ in all
PDE reference orbits. At finite rank we use the corresponding
$H_N(0)$ for homogeneous comparisons. Write $A(t)$ for the
homogeneous orbit in the fast variable, $T_+$ for its hit of
$2\rho$, and put
\[
 p(t)=f_u(A(t),b(t),\ep),\qquad q(t)=f_v(A(t),b(t),\ep),
 \qquad p_-(\theta)=f_u(u_-(b_0-\theta),b_0-\theta,0).
\]
Along the regular branch
\begin{equation}\label{eq:pprime}
 p_-'=f_{uu}f_v/f_u-f_{uv}>0,\qquad
 p_-'(\theta)\longrightarrow+\infty\quad(\theta\uparrow b_0).
\end{equation}
By Proposition~\ref{prop:pass} and Lemma~\ref{lem:forward}, initial
perturbations $O(e^{-\eta/\ep})$ in $X^h$, for fixed $\eta>0$,
stay within $O(e^{-\eta/(2\ep)})$ of the homogeneous solution
through $T_+$. The same estimate, with a smaller exponent,
holds for velocities on interior slow ages and for differences
of the times of the observations. Indeed on the full interval the difference satisfies the
linearized equation with a quadratic remainder. The supremum
norm $d$ through any time in it thus satisfies
$d\le C(1+\ep^{-1})(e^{-\eta/\ep}+T_+d^2)$. Continuation
gives the bound even if the perturbed orbit reaches $2\rho$
first. Interior smoothing and the lower speed bound
$c\ep^{2/3}$ give the other assertions. In particular all
observations occur at $\ep t=b_0+o(1)$.

Fix $0<r_0<\gamma_b/4$, small compared with $\mu_1$.
Choose $0<\theta_b<\theta_0$ so that $p<-3r_0$ on $[0,t_b]$,
$t_b=\theta_b/\ep$. Take a midpoint $r_\ep$ between
$\omega_M,\omega_{M+1}$ tending to $r_0$, and set
$P=P_{M+1}Q$. Then $M\asymp\ep^{-1/2}$.
A reference orbit with initial state $(a_{\rm in},b_0+x)$ for $x\in PW^h$
can represent the slowly decaying part of an actual orbit even
when $Pw=0$.

\begin{lemma}\label{lem:tracker}
For an admissible PDE entrance and $\nn wh\le e^{-\eta/\ep}$,
there is a $C^1$ map $w\mapsto x(w)\in PW^h$, $x(0)=0$,
such that the actual and reference $Pz(t_b)$ agree. The orbits
differ by at most $C e^{-c_0t}\nn wh$ in order $h$ through $T_+$,
with $c_0>0$ independent of $\eta$. For $i=h$, and also for
$i=-s_0$ under \eqref{eq:weak},
\begin{equation}\label{eq:tracker}
 \nm{Dx(w)-P}_{i\to i}\le C\ep .
\end{equation}
If $V=(U,Z)$ is the actual fixed-time variation with
$Z(0)=p_0$, $U(0)=DH(w)p_0$, then
\begin{equation}\label{eq:tx}
 \nn{Dx(w)p_0}h\le C e^{r_\ep t_b}\nn{PZ(t_b)}h .
\end{equation}
\end{lemma}

\begin{proof}
On $[0,t_b]$ write the equation for the difference of the actual
orbit and the unknown reference orbit, keeping the actual orbit
fixed in the coefficients. Prescribe the initial fast difference
$H(w)-a_{\rm in}$, initial slow difference $(Q-P)w$ above the cut,
and zero terminal slow difference below the cut. In supremum
norm with weight $e^{r_\ep t}$ the fast integral including $p$
has norm at most $C$. For slow modes the two integral norms
including $\ep$ are at most $C\sqrt\ep$, since
$\min_j|r_\ep-\omega_j|\gtrsim\sqrt\ep$.
The remaining fast self-interaction is small by continuity.
Thus the integral map is a contraction on a ball of radius
$C\nn wh$, using a fixed sufficiently large relative weight on
the slow component. If the fixed point has
slow component $r_z(t)$, then $x(w)=Pw-Pr_z(0)$. From $t_b$ onward the
polynomial forward bound absorbs at most half the exponential
decay at $t_b$. Since $T_+\lesssim1/\ep$, the asserted $c_0$
exists.

Differentiating the contraction gives a bounded weighted solution
in either order. In the differentiated equation the change of the
actual orbit gives a source bounded by $C\nn wh\nn{p_0}i$ in
weighted norm, after division by $\ep$ in the slow component.
Here we used the regular-strip bound in Lemma~\ref{lem:forward}
and multiplication $X^h\times X^i\to X^i$. Thus replacing the evolution coefficients by their
homogeneous values changes the differentiated solution by
an exponentially small amount. We keep the given
$DH(w)p_0$ in the initial data. In the homogeneous problem the low slow
rows receive no contribution from the prescribed high slow data.
The part of the weighted low fast solution coming from its initial
value decays as $C e^{-ct}\nn{p_0}i$. Its slow integral costs
$C\ep\nn{p_0}i$. The part driven by the low slow solution contributes
at most $C\sqrt\ep$ times its norm to that same solution. Absorption
proves \eqref{eq:tracker}.

For the linearized reference equation take zero initial fast and
high slow data and prescribe the terminal low slow data $PZ(t_b)$.
The same contraction bounds the weighted solution by the right
side of \eqref{eq:tx}. By equality of the nonlinear terminal data
its slow initial value is $Dx(w)p_0$.
\end{proof}

\subsection{A jump in a reference variation}
We need a background $x_*$ so small that a second, much higher band
can generate it. We first describe the variational boundary problem
used to find $x_*$. For any base orbit $(u,v)$ the equations at
fixed $b$ are
\begin{equation}\label{eq:variations}
 \dot U=\Delta U+f_u U+f_v Z,\qquad
 \dot Z=\ep(\Delta Z+Q(g_u U+g_v Z)),
 \qquad \av Z=0 ,
\end{equation}
with reaction derivatives evaluated on that orbit. At finite rank
we project the reactions.

Fix a compact interval of rates with nonempty interior in
$(0,r_0/2)$. For a rate $B$ there define $\theta_B$ by
$p_-(\theta_B)=-B$. For $\omega_j$ in its interior set
\[
 b_j=(\omega_{j-1}+\omega_j)/2,\qquad p(t_j)=-b_j .
\]
For small $\ep$ the crossing is unique, $\ep t_j-\theta_{\omega_j}=o(1)$,
and $p+b_j$ changes from negative to positive there. Indeed the
scalar regular expansion holds also after one derivative in
slow time near these crossings. In
$\partial_t(A_\theta)=p A_\theta-q$, subtraction of the
solution to leading order, $-\partial_b u_-(b)$, leaves
$O(\ep)$ forcing on a slightly larger compact regular
interval by \eqref{eq:barrier}. Outside it the signs follow from tracking the
regular root, passage to the fold and $f_{uu}>0$ on exit.
These statements hold for all $a_{\rm in}$ in \eqref{eq:entrance}.

Along the reference orbit for $x\in PW^h$, $\nn xh\le e^{-\eta/\ep}$,
we solve \eqref{eq:variations} with times $t_j,T_+$ fixed
on the homogeneous orbit, independently of $x$. The data for
$m=\av U$, $Y=QU$ and $Z$ are
\begin{equation}\label{eq:jump}
 \begin{gathered}
 \Pi_j Z(0)=\unit j,\qquad P_j Z(T_+)=0,\qquad Y(0)=0,\\
 m(0)=m(T_+)=0,\qquad
 \text{only }m\text{ may jump at }t_j .
 \end{gathered}
\end{equation}
We measure the mismatch by
\begin{equation}\label{eq:jumpdef}
 \mathcal D_j(x)=e^{b_jt_j}\big(m(t_j-)-m(t_j+)\big).
\end{equation}
In the weight $e^{b_jt}$ the homogeneous mean can be integrated
forward on the left of $t_j$, backward on the right, with integral
norm at most $T_+$. The $Y$ integral is bounded by the fast
spectral gap. The two slow integrals cost $C\sqrt\ep$ including
$\ep$. At the homogeneous solution the mean is independent of
$(Y,Z)$, so the inverse boundary operator has at most polynomial
growth in $1/\ep$. Perturbation by exponentially small coefficients
gives unique solvability along the reference orbit. Differentiation
and Lemma~\ref{lem:forward} give for each fixed $k\ge0$
\begin{equation}\label{eq:jumpder}
 \sup_{\nn xh\le e^{-\eta/\ep}}\nm{D^k\mathcal D_j(x)}
       \le C_k\ep^{-C_k}.
\end{equation}

The key point is that the exponential loss in the mismatch can be
arbitrarily small. This is a statement about all smooth pairs,
including pairs for which low-order products cancel.

\begin{lemma}\label{lem:mass}
For every $\delta>0$ there exist $\eta_*>0$, $j=j(\ep)$ with
$\omega_j$ in the indicated rate interval and $x_*=x_*(\ep)\in PW^h$ with
\begin{equation}\label{eq:larged}
 \nn{x_*}h\le e^{-\eta_*/\ep},\qquad
 |\mathcal D_j(x_*)|\ge e^{-\delta/\ep}
\end{equation}
for all small $\ep$. The support of $x_*$ lies in
$[c/\sqrt\ep,C/\sqrt\ep]$.
\end{lemma}

\begin{proof}
We compute a mixed derivative at zero. Its asymptotic expansion
uses the product of the heat factors of all the input waves.
For each admissible open patch of ratios in Step~1,
Lemma~\ref{lem:poles} gives an order and a point in that
patch where the corresponding coefficient after normalization
is nonzero.

\step{1}{Frequencies and derivatives}
For $d=2m_0$, $m_0\ge4$, take a patch of ratios
\begin{equation}\label{eq:patch}
 \textstyle\sum_{i=1}^d\xi_i=0,\qquad
 \xi_1<0,\quad \xi_i>0\ (i>1),\qquad
 B=\xi_1^2,\quad W=\sum_i\xi_i^2 .
\end{equation}
Both $B,W$ are to be interior to the rate interval. At equal
positive entries $W/B=d/(d-1)$, so we can take $W-B$ as small
as desired by increasing $d$. Work on a compact subpatch with
interior. At positive $\ep$ use actual lattice points
$\xi_i=\sqrt{\ep}\,\pi k_i/L$ in this patch, $j=-k_1$.
Differentiate \eqref{eq:jumpdef} at zero in the $d-1$ directions
$\unit{k_i}$, $i>1$. Index $1$ represents the prescribed variation.
Of the signed exponentials of the cosines, just two orientations
have zero sum, and their contributions agree. This follows from
$j=\sum_{i>1}k_i$. In one orientation every proper nonempty subset
has nonzero frequency of magnitude at most $j$.
We extend the equations to periodic data, using the same
rates and cuts for both signs, and complexify their multilinear
derivatives at the homogeneous orbit. This allows the use of
single exponentials even for smooth nonanalytic reactions.
The restriction to even real data recovers the original
equations. The overall factor
is $2^{1-d/2}\prod_i q_{|k_i|}^{-h/2}$.

For a subset $S$ write
$x_S=(\sum_{i\in S}\xi_i)^2$, $W_S=\sum_{i\in S}\xi_i^2$.
Singleton responses after removing the spatial exponential and
input normalization have the form
$e^{-\xi_i^2t}l_i(\theta)(R_i(\theta),1)$.
With $\partial=\partial_\theta$ and derivatives evaluated on
$(A,b,\ep)$, they satisfy
\begin{equation}\label{eq:one}
 \begin{aligned}
 a_i^s&=\partial\log l_i=g_v+g_uR_i,\qquad l_i(0)=1,\\
 (\xi_i^2/\ep-\xi_i^2-p+\ep(\partial+a_i^s))R_i&=q,\qquad R_i(0)=0 .
 \end{aligned}
\end{equation}
The scalar Riccati equation gives $|R_i|\le C\ep$ by comparison
at $\pm C\ep$. Thus the $l_i$ are positive and bounded above
and below.

For a larger proper subset remove
$e^{-W_St}\prod_{i\in S}l_i$ and write $(U_S,V_S)$ for the
two coefficients, using $(R_i,1)$ on singletons. For $|S|\ge2$ put
\begin{equation}\label{eq:partition}
 (F_S,G_S)=
 \sum_{\substack{\mathcal A\ {\rm partition\ of}\ S\\|\mathcal A|\ge2}}
 D_{u,v}^{|\mathcal A|}(f,g)[(U_C,V_C)_{C\in\mathcal A}],
 \qquad A_S=\sum_{i\in S}a_i^s .
\end{equation}
Subsets without $1$ give derivatives of the reference orbit.
Those containing $1$ give derivatives of \eqref{eq:jump}.
The two equations for nonsingleton proper subsets are
\begin{equation}\label{eq:subsets}
 \begin{aligned}
 (x_S/\ep-W_S-p+\ep(\partial+A_S))U_S&=q V_S+F_S,\\
 (x_S-W_S+\ep(\partial+A_S-g_v))V_S&=\ep(g_u U_S+G_S).
 \end{aligned}
\end{equation}
The fast datum is zero at entry. For $1\notin S$, $x_S>W_S$
and the slow datum is zero at entry. For $1\in S$,
$x_S<B<W_S$, so the frequency is below $j$ and the slow datum
is zero at $T_+$. The two integration directions thus agree with
the signs of the divisors in \eqref{eq:subsets}. The fast integral
has norm $O(\ep)$ and the slow integral norm $O(1)$ before its
source factor $\ep$. All responses are bounded by induction.

Only the full set $\mathcal I=\{1,\ldots,d\}$ contributes a mean.
Its slow response is zero. The fast mean solves a scalar equation
with coefficient $p$ on either side of $t_j$. Subtracting the
backward solution from the forward one joins the two integrals.
Up to the cosine normalization, the mixed derivative is
\begin{equation}\label{eq:moment}
 \int_0^{T_+}
 \exp\left(b_jt_j+\int_t^{t_j}p(l)\dd l-Wt\right)
 \left(\prod_i l_i(\ep t)\right)F_{\mathcal I}(\ep t)\dd t .
\end{equation}

\step{2}{Local expansion}
Define
\[
 \Psi(W)=\max_{0\le\theta\le b_0}
       \left\{-W\theta+\int_\theta^{b_0}p_-(s)\dd s\right\}.
\]
The maximum is unique at $\theta_W$ and nondegenerate by
\eqref{eq:pprime}. By \eqref{eq:barrier} and the vanishing slow length
after $b_0$, uniformly for the ratios under consideration,
\[
 \ep\left(b_jt_j+\int_t^{t_j}p(l)\dd l-Wt\right)
 =B\theta_B+\int_\theta^{\theta_B}p_-(s)\dd s-W\theta+o(1),
\]
where we extend $p_-$ by zero beyond $b_0$. Hence $\ep$
times the logarithm of the integral of the exponential weight
alone equals $\Psi(W)-\Psi(B)+o(1)$.
Divide \eqref{eq:moment} by this weight integral and by
$\prod_i l_i(\theta_W)$. Write $c_n(\xi)$ for the coefficient
of $\ep^n$ in the resulting expansion in integer powers of
$\ep$, evaluated at the actual ratios $\xi$.

Here are details of the expansion. On compact interior subintervals
of the regular branch the scalar expansion starts with $u_-$.
Each correction is obtained by division by $p_-$. The error
is bounded by the residual divided by a fixed attraction rate
plus an exponentially decaying endpoint term. This eliminates
any dependence of the coefficients on $a_{\rm in}$.

For \eqref{eq:one} and \eqref{eq:subsets} multiply the fast
equation by $\ep$. The leading divisors are $x_S$ in the fast
equation and $x_S-W_S$ in the nonsingleton slow equation.
They are bounded away from zero, and both off-diagonal terms
are $O(\ep)$. Induct on subset size on successively smaller
compact intervals $I$ about $\theta_W$. After formal solution
through order $l$, both residuals are $O(\ep^{l+1})$. Divide
the errors by
\[
 \ep^{l+1}+\exp\big(-\nu\dist(\theta,\partial I)/\ep\big)
\]
with small fixed $\nu>0$. The boundary terms are bounded in
this norm. The diagonal integrals in the appropriate directions
have kernels bounded by $C\ep^{-a}e^{-c|\theta-s|/\ep^a}$,
$a=2$ for the fast row and $a=1$ for the slow row. The
weight ratio costs at most $e^{\nu|\theta-s|/\ep}$, so the
off-diagonal terms can be absorbed. Derivatives of each error
cost at most two powers of $\ep^{-1}$ per derivative by the
equations, covered by starting at higher order. We use
$l_i/l_i(\theta_W)$ through its local scalar equation.
All estimates are uniform on compact subpatches.

In $\theta=\theta_W+\sqrt{\ep}\,z$ the leading weight after
division by its central value is
$\exp(-p_-'(\theta_W)z^2/2)$. For each finite order the Taylor
expansion on $|z|\le\ep^{-\nu}$, $\nu>0$ sufficiently small,
has an integrable error bounded by the next power of $\sqrt\ep$
times a polynomial and a wider Gaussian. Outside this interval
the quadratic bound and strict maximum give a smaller error than
any power. Terms of odd order in $\sqrt\ep$ are odd in $z$.
At fixed $W$ the coefficients of the normalized integral are
rational in the $\xi_i$. Each uses finitely many jets at
$\theta_W$. The constant part $b_jt_j+\int_{\theta_W/\ep}^{t_j}p$
of the exponent cancels in the normalization. Thus a term of
the amplitude entering at the order being computed contributes
its value at $\theta_W$.

\step{3}{From a coefficient to a real input}
Choose $d$ large and a nonempty open patch $U$ of
\eqref{eq:patch} with $\Psi(W)-\Psi(B)>-\delta/4$ on $U$.
By Lemma~\ref{lem:poles} we can take the least $n$ with
$c_n\not\equiv0$ on $U$. All earlier coefficients vanish
identically on $U$. At some $\xi^*\in U$, $c_n(\xi^*)\ne0$, so by
continuity $|c_n|\ge c>0$ on a compact neighbourhood in $U$.
Rounding $L\xi_i^*/(\pi\sqrt\ep)$ for $i>1$ and taking
$k_1=-\sum_{i>1}k_i$ changes the ratios by $O(\sqrt\ep)$.
By the uniform expansion, the normalized integral then has
magnitude at least $c\ep^n/2$ for small $\ep$. Hence the
mixed derivative has magnitude at least
$e^{-\delta/(3\ep)}$, since all the remaining factors cost
at most powers of $\ep^{-1}$ in either direction.

Choose $\eta_*>0$ with $2(d-1)\eta_*<\delta/4$.
On the cube of coefficients of magnitude at most
$e^{-2\eta_*/\ep}$ in these $d-1$ directions, rescale to the unit
cube. The indicated Taylor coefficient now has magnitude at least
$e^{-2\delta/(3\ep)}$. A Taylor polynomial of fixed degree
$l>d$ with $2l\eta_*>\delta$ has error $o(e^{-\delta/\ep})$
by \eqref{eq:jumpder}. On the unit cube every coefficient of
this polynomial is bounded by a fixed multiple of its supremum.
This proves \eqref{eq:larged}.
\end{proof}

\subsection{Matching the reference variation to an actual entrance}
The jump problem gave a solution with one missing continuity
condition. We now match its slow rows by actual variations. The
choice of matching times allows estimates uniform in the nearby
slow rates.

\begin{prop}\label{prop:detect}
One can choose $\delta>0$ in Lemma~\ref{lem:mass}, independently of
the size exponent $\eta$ in Lemma~\ref{lem:tracker}, so that the
following holds. Suppose $\nn wh\le e^{-\eta/\ep}$ with fixed
$\eta>0$ and $x(w)=x_*$. At every observation time $T$ of this
orbit, some fixed-time variation satisfies
\begin{equation}\label{eq:puremean}
 \av{U(T)}=1,\qquad \nn{QU(T)}h+\nn{Z(T)}h\le e^{-c_*/\ep}
\end{equation}
for $c_*>0$ which may depend on $\eta$. The same background works
at every level.
\end{prop}

\begin{proof}
Choose $0<\theta_-<\theta_B<\theta_+<b_0$ with strict margins
for the rate interval, and $t_\pm=\theta_\pm/\ep$. For small
fixed $\nu>0$ take midpoints of slow gaps
$r_-=b_j+\nu+O(\sqrt\ep)$ and $r_+=b_j-\nu+O(\sqrt\ep)$.
We take $0<r_+<r_-<r_0$ with $p+r_-$ strictly negative before
$t_-$ and $p+r_+$ strictly positive after $t_+$. Let $R(t)$ be
continuous, equal to $b_j t$ on $[t_-,t_+]$ with derivative
$r_-$ to the left and $r_+$ to the right. Thus
\[
 b_jt-R(t)=(r_--b_j)(t_--t)_++(b_j-r_+)(t-t_+)_+ .
\]
This gain is at least $c_1/\ep$ at both $0$ and $T$.
Also $b_jt-R(t)+c_0t\ge c_1/\ep$ on the full
interval after decreasing $c_1>0$, with $c_0$ from
Lemma~\ref{lem:tracker}.

We have $t_+<T$ since $\ep T=b_0+o(1)$. Also $T<T_+$ by
the exponentially small time difference in
Section~\ref{sec:tracklow}, since the homogeneous orbit takes
time at least $\rho/C$ from $\rho$ to $2\rho$. We match an
actual variation to \eqref{eq:jump} on each slow row of rate
$\lambda=\omega_n$ at the maximum of $R(t)-\lambda t$,
as in \cite[(25.29), Figure~7]{Long}.
In the schematic \eqref{eq:matches} the solid line has the
three indicated slopes. The vertical arrows show the endpoint
gains. Horizontal arrows give the directions of integration
from each matching time marked by a dot.
\begingroup
\newcommand{\matchfrom}[1]{%
 \begin{tikzpicture}[x=.85cm,baseline=-.5ex,>=Latex]
  \path[use as bounding box] (-.14,-.12) rectangle (3.14,.12);
  \ifnum#1>0 \draw[ink,->,line width=.8pt] (#1,0)--(0,0);\fi
  \ifnum#1<3 \draw[ink,->,line width=.8pt] (#1,0)--(3,0);\fi
  \fill[clay] (#1,0) circle(2.1pt);
 \end{tikzpicture}}
\begin{equation}\label{eq:matches}
 \vcenter{\hbox{\begin{tikzpicture}[x=.91cm,y=1cm,>=Latex,font=\small]
  \draw[ink!70,->] (0,0)--(6.45,0) node[right] {$t$};
  \foreach \x/\y/\lab in {2/.70/t_-,4/1.40/t_+,6/1.55/T}{
   \draw[ink!70,densely dotted] (\x,0)--(\x,\y);
   \node[below] at (\x,0) {$\lab$};}
  \node[left] at (0,0) {$0$};
  \draw[ink,dashed,thick] (0,0)--(6,2.10) node[above left] {$b_jt$};
  \draw[sea,line width=1.05pt]
    (0,-.55)--(2,.70)
    --node[midway,below] {$b_j$} (4,1.40)
    --node[midway,below] {$r_+$} (6,1.55) node[right] {$R(t)$};
  \node[sea] at (1.75,.185) {$r_-$};
  \draw[clay,>={Latex[length=1.4mm]},<->,thick] (0,-.55)--(0,0);
  \draw[clay,>={Latex[length=1.4mm]},<->,thick] (6,1.55)--(6,2.10);
 \end{tikzpicture}}}
 \quad
 \begin{array}{c|c|c}
 \lambda & \text{time} & \text{integration}\\\hline
 \lambda>r_- & 0 & \matchfrom{0}\\
 b_j<\lambda<r_- & t_- & \matchfrom{1}\\
 r_+<\lambda<b_j & t_+ & \matchfrom{2}\\
 \lambda<r_+ & T & \matchfrom{3}
 \end{array}
\end{equation}
\endgroup
Only finitely many initial slow coefficients remain unknown after
matching the first group. The other groups impose as many linear
conditions. For the difference from the reference variation the
slow integrals in the weight $e^{R(t)}$ have norm at most
$C\sqrt\ep$, including $\ep$. Indeed the coefficient $R'-\lambda$
is positive to the left of the matching time and negative to the
right, with gap at least $c\sqrt\ep$ on each nonempty interval.
The four estimates apply in Hilbert norm by grouping as in
\eqref{eq:matches}.

Suppose, to the contrary, that every actual variation satisfies
\[
 |\av{U(T)}|\le F(\nn{QU(T)}h+\nn{Z(T)}h),\qquad
 F=e^{c_*/\ep}.
\]
We give estimates for the matching problem before solving the
finite system. Write $M_1,Y_1,Z_1$ for the weighted supremum norms
of the differences in the fast mean, fast fluctuation and slow
fluctuation. The weighted reference values at $0,T$ are at most
$\mathfrak e=e^{-c_2/\ep}$ for fixed $0<c_2<c_1$.
The same bound holds for the extra source in the difference
equations after removing $\ep$ from the slow equation. Indeed the
coefficient difference is $O(e^{-c_0t})$ by
Lemma~\ref{lem:tracker}, and the reference variation in the weight
$e^{b_jt}$ is polynomially bounded. We can fix $c_2$ before
applying Lemma~\ref{lem:mass}.

Throughout the interval the actual coefficients differ from the
homogeneous ones by at most $\Delta_0=e^{-\eta'/\ep}$ for some
$\eta'>0$. The initial fast cost is $C(Z_1+\mathfrak e)$ by
\eqref{eq:entrance}. Using the fast fluctuation gap, then the
slow integrals, we obtain
\begin{align*}
 Y_1&\le C(Z_1+\mathfrak e+\Delta_0M_1),\\
 Z_1&\le C\sqrt\ep(Y_1+Z_1+\Delta_0 M_1+\mathfrak e).
\end{align*}
The mean only enters these rows with a coefficient $O(\Delta_0)$,
since both rows have zero mean. Integrating the mean from both
ends to $t_j$ with $p+R'$ of the required signs gives
\[
 M_1\le C(1+F)(Y_1+Z_1+\mathfrak e)
   +C\ep^{-1}\{\Delta_0(M_1+Y_1+Z_1)+\mathfrak e\}.
\]
For $c_*<\min(c_2,\eta')/4$, substitution and absorption give
$M_1+Y_1+Z_1\le C\ep^{-1}(1+F)\mathfrak e$.
The same estimates with zero reference and $\mathfrak e=0$
prove injectivity, hence solvability of the finite square system.
Since the actual mean is continuous at $t_j$,
$|\mathcal D_j(x_*)|\le 2M_1$. This contradicts
\eqref{eq:larged} with $\delta=c_2/4$.
\end{proof}

\subsection{The two mean directions}
We first use the construction on slow modes of order
$\ep^{-1/2}$. For comparison with finite tangents we need uniform
control even when a bounded entrance derivative mixes different
frequencies.

\begin{lemma}\label{lem:smfinite}
At $\nn wh\le e^{-\eta/\ep}$ and $N\le c/\sqrt\ep$, for sufficiently
small fixed $c>0$ depending on $\eta$, every admissible finite
selection has
$\nm{\PP_{E_N(\alpha,P_Nw)}\eB}=o(1)$ uniformly in $\alpha$.
At zero input the conclusion holds for all calibrated finite and
PDE selections without a rank restriction. In the latter case
the homogeneous plane is spanned, with closure, by the velocity
and the diagonal fluctuation lines, with slopes bounded by
$C/(1+\mu_n)+C e^{-c\mu_n/\ep}$ at the observations, and by
zero on missing modes.
\end{lemma}

\begin{proof}
On a homogeneous orbit the mean from an initial fast variation
has multiplier $\exp\int_0^T p\le e^{-c_3/\ep}$. This follows
from the strictly negative integral of $p_-$ and the vanishing
slow length after the fold. For $n\ge1$ multiply both rows by
$e^{\omega_n t}$. Starting with $(0,1)$ in that mode, the ratio
$U_n/Z_n$ remains bounded by $C/\mu_n$. Indeed its equation is
\[
 \dot R=(-(1-\ep)\mu_n+p-\ep g_v)R+q-\ep g_uR^2 .
\]
Comparison at $\pm C/\mu_n$ gives the bound for small sections
and $\ep$. The scaled slow response lies between two positive
constants, by integration of $\ep(g_v+g_uR)$.
The same comparison, with a larger constant barrier for small
$n$, works for any bounded initial ratio and gives
$|R(t)|\le C/\mu_n+C e^{-c\mu_n t}$. For initial $(1,0)$ the
scaled fast transient is at most $C e^{-c\mu_n t}$ plus
$C/\mu_n$ times the supremum of the scaled slow component.
The latter is $O(\ep/\mu_n)$ by integration and Gronwall.
All these estimates apply to $X^h$ coefficients.

For a calibrated PDE entrance at zero let $E^0(t)$ be the
intersection of the tangent with $\eB^\perp$. As in
Section~\ref{sec:fixed} it varies continuously in gap, and
\eqref{eq:entrytangent} gives $E^0(0)=\operatorname{graph}DH_\infty(0)$.
Invertibility of its slow projection persists locally.
Whenever $E^0(t)$ is a graph it equals the closed span of
the propagated diagonal lines. Indeed it contains them by
the fixed-time variations, and their slow components span
all finite sequences since each scaled slow coefficient
stays positive. For $t>0$ their closed span is itself a
continuous path of graphs by the bound on $R(t)$, uniform
on tails away from zero. Thus equality is open and closed
for positive times and holds near zero. No compactness of
$DH_\infty(0)$ is needed. Adjoining the velocity recovers
the whole tangent. At finite rank the spanning assertion
follows from the dimension count after Definition~\ref{def:selection}.
The velocity is $(\dot A,-\ep)$ in the means, with
$\dot A\gtrsim\ep^{2/3}$ at observation.

For finite $N$ and general $DH_N$ at the small input, first
propagate that very operator with homogeneous coefficients.
The scaled map from the slow input directions to the slow rows
is a uniformly invertible diagonal plus $O(\ep)$, by the estimate
for $(1,0)$. For $N\ge2$ the unscaled least singular value is at least
$c_4 e^{-C N^2}$ since $\omega_{N-1} T\le C N^2$. The mean row is bounded by $C e^{-c_3/\ep}$.
Using actual coefficients and the actual time changes these
unscaled estimates by $O(e^{-\eta''/\ep})$ for some $\eta''>0$,
by Lemma~\ref{lem:forward} and positive-time smoothing. Choose
$c$ with $C c^2<\min(c_3,\eta'')/2$. The fixed-time
tangent is then a graph
over the slow rows with exponentially small fast mean operator.
For a combination of its vectors and the actual velocity with
coefficient $l$, the fast mean is $l\dot A$ up to an exponentially
small multiple of the slow fluctuation norm and $|l|$.
The slow mean is $-\ep l$. On unit vectors it is $O(\ep^{1/3})$.
The velocity alone gives this conclusion also when $N=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:A}]
Restrict $x(w)$ in Lemma~\ref{lem:tracker} to the range of $P$.
Since $x(0)=0$ and \eqref{eq:tracker} holds, $x(w)=x_*$
has a solution there with $\nn wh\le2 e^{-\eta_*/\ep}$, using
$\eta=\eta_*/2$ in the lemma. Indeed $w\mapsto x_*-x(w)+w$ contracts the indicated ball
in $PW^h$ into itself. The variation \eqref{eq:puremean}
belongs to the PDE tangent. Subtracting
$\dot a$ times that variation from the velocity and dividing by
$-\ep$ gives a vector exponentially close to $\eB$. By
Lemma~\ref{lem:smfinite} the finite projection of $\eB$ tends to
zero. Hence the gap tends to one.
\end{proof}

\section{Indistinguishable slow inputs}\label{sec:information}
At ranks sufficiently far above $\ep^{-1/2}$, the input in
the proof of Theorem~\ref{thm:A} is fully visible.
To prove Theorem~\ref{thm:B} we use interactions within a much
higher band. We show how these can prescribe the entire low
background of Proposition~\ref{prop:detect}, even when the
fast entrance field feeds back into the slow equation.

\subsection{The high band and the alternative at the observation}
We keep $P,M,x(w)$ and $x_*$ from Section~\ref{sec:detect}.
Whenever an identity is assumed near entry, we take the
initial $\theta_b$ small enough for the identity to hold
up to $t_b$, before fixing the constants of
Proposition~\ref{prop:detect}. Take $\kappa>0$ small and put
\begin{equation}\label{eq:band}
 \begin{gathered}
 k=\lceil e^{\kappa/\ep}\rceil,\quad
 \gamma=q_k^{-h/2},\qquad
 \zeta=(2h+6)\kappa,\quad A_0=e^{-\zeta/\ep},\\
 \bar p=\sum_{i=0}^M a_i' e_{k+i},\qquad p_0=\gamma\bar p,\qquad
 w=\tau p_0,\quad 0\le\tau\le A_0,\quad
 \sum_{i=0}^M |a_i'|\le2 .
 \end{gathered}
\end{equation}
Here $\tau$ denotes amplitude. We start with the first
two cases of Theorem~\ref{thm:B}, thus assuming \eqref{eq:weak}.
We require $2\zeta+(2h+4)\kappa<\eta_*$. Since $\nn{p_0}h\le3$,
we can use $\eta=\zeta/2$ in Lemma~\ref{lem:tracker}.
At a fixed level $\alpha$, suppose that for \emph{every}
input in \eqref{eq:band} all fixed-time variations from
the entrance at its hit $T$ satisfy
\begin{equation}\label{eq:boundV}
 \nn{U(T)}h\le F\nn{Z(T)}h,\qquad F=e^{c/\ep},\qquad
 0<c<\min(c_*,\kappa/8).
\end{equation}
Under this assumption we will prove the uniform expansion
\begin{equation}\label{eq:steering}
 \frac{x(A_0p_0)}{A_0^2 d_k}=C_b P\bar p^2+o_{\ell^1}(1),\qquad
 (d_K,C_b)=
 \begin{cases}
 (q_K^{-h}/\mu_K,\,g_{vv}^b/4)&\text{in the first case},\\
 (q_K^{-h}/(\ep\mu_K^2),\,-g_u^b f_{vv}^b/8)&\text{in the second}.
 \end{cases}
\end{equation}
Here $\ell^1$ uses the ordinary coefficients $1,\ldots,M$.
Control of their total error will let us prescribe all $M$
coefficients at once.

As in the exit response of \cite[\S9]{Exit}, for two modes
in the high band the slow heat factors have product
$e^{-(\omega_{k+i}+\omega_{k+j})t}$. Its integral with the slow
reaction factor $\ep$ is approximately $1/(2\mu_k)$.
For affine $g$ the low product must first enter a fast row,
accounting for the extra factor of order $(\ep\mu_k)^{-1}$
and the sign in \eqref{eq:steering}. Figure~\ref{fig:beat}
shows the frequencies involved. The entrance derivative $DH(w)$ can already convert a high
input into a lower fast mode. The Taylor error $o(\tau)$
at zero may exceed the quadratic response.
We adjust lower slow initial modes to cancel their terminal
values and use \eqref{eq:boundV} on the resulting variation.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[>=Latex,x=1cm,y=1cm,font=\small]
 \draw[ink,->] (-.45,0)--(11.8,0) node[right] {$n$};
 \draw[sea,line width=1.5pt] (.42,0)--(2.65,0);
 \draw[clay,line width=1.5pt] (6.55,0)--(9.2,0);
 \foreach \x/\lab in {0/0,.42/1,2.65/M,6.55/k,9.2/{k+M}}{
   \draw[ink] (\x,0)--(\x,-.12) node[below] {$\lab$};}
 \foreach \x in {4.12,9.95}{
  \draw[white,line width=5pt] (\x+.1,-.1)--(\x+.18,.1);
  \draw[ink] (\x,-.13)--(\x+.12,.13) (\x+.17,-.13)--(\x+.29,.13);}
 \draw[ink,densely dashed] (5.35,-.42)--(5.35,2.03)
   node[above] {$N$};
 \fill[clay] (6.55,0) circle(2pt) (8.05,0) circle(2pt);
 \draw[clay,thick] (6.55,0)--(6.55,1.18) node[above left] {$e_k$}
                  (8.05,0)--(8.05,1.18) node[above right] {$e_{k+i}$};
 \draw[clay,thick] (6.55,1.18) -- (7.30,1.9) -- (8.05,1.18);
 \draw[sea,thick,->] (7.30,1.9) .. controls (5.65,3.45)
    and (1.50,3.02) .. (1.50,.24);
 \node[sea,anchor=east] at (1.26,1.1) {$e_i$};
 \fill[sea] (1.50,0) circle(2.25pt);
 \draw[ink,dashed,->] (7.30,1.9)..controls (9,3.0) and
       (10.92,2.0)..(10.92,.2);
 \node[ink,anchor=west] at (11.01,1.01) {$e_{2k+i}$};
 \node[sea] at (1.33,-.88) {prescribed low modes};
 \node[clay] at (7.88,-.88) {unobserved input};
\end{tikzpicture}
\caption{Difference and sum frequencies in $e_k e_{k+i}$ for $1\le i\le M<N<k$ (schematic).}\label{fig:beat}
\end{figure}

\subsection{Cancellation of the terminal slow rows}
The following estimates are used successively at a fixed number
of decreasing cutoffs $K$. All of them satisfy
$\ep^{C_0} k\le K\le k$ with fixed $C_0$. Write $S$ for a
nonnegative error smaller than every fixed power of $k^{-1}$,
uniformly in the parameters in \eqref{eq:band}. It can change
between inequalities. We write $\poly$ for a factor bounded by
$C\ep^{-C}$.

\begin{lemma}\label{lem:compensate}
Under \eqref{eq:boundV}, for each such $K$ there is a rate
$\lambda\in[\ep\mu_K/8,\ep\mu_K/4]$ at distance at least
$c_1\ep K$ from all fast and slow diffusion rates.
Use subscripts $-,+$ for rates below and above $\lambda$ in the
respective fields. For every $p$ supported on $n\ge K$ with
$\nn ph\le C$, there is a unique fixed-time variation $V=(U,Z)$
with
\[
 Z(0)=p+\ell,\quad \ell=\ell_-,\qquad
 U(0)=DH(w)(p+\ell),\qquad Z_-(T)=0 .
\]
With $\nm V_\lambda=\sup_{0\le t\le T}e^{\lambda t}\nn{V(t)}h$,
\begin{equation}\label{eq:comp}
 \begin{aligned}
 \nm V_\lambda&\le C,\qquad
 \nn\ell h+\nm{Z-e^{\ep t\Delta}p}_\lambda\le C/K,\\
 e^{\lambda T}\nn{U_-(T)}h+\nn{Dx(w)(p+\ell)}h&\le S .
 \end{aligned}
\end{equation}
The estimates are homogeneous in the size of $p$.
\end{lemma}

\begin{proof}
The interval contains $O(K)$ rates, so a cut with this margin
exists by length comparison, also allowing a rightward shift by
$c_1\ep K/2$ with half the margin. In the weight $e^{\lambda t}$
integrate the low rows backward from $T$ and the high rows forward
from zero. The reaction terms in \eqref{eq:variations} have
integral costs $C/(\ep K)$ in $U$ and $C/K$ in $Z$.
Only the finitely many low slow coefficients of $\ell$
are unknown. For a solution of this linear system,
\[
 \nn\ell h\le(C/K)\nm V_\lambda,\qquad
 e^{\lambda T}\nn{Z_+(T)}h\le e^{-c_1\ep KT}\nn ph
                                  +(C/K)\nm V_\lambda .
\]
Since $Z_-(T)=0$, \eqref{eq:boundV} gives
$e^{\lambda T}\nn{U_-(T)}h\le F e^{\lambda T}\nn{Z_+(T)}h$. The initial high fast data cost at most
$C(\nn ph+\nn\ell h)$ by admissibility. Since $F/K=o(1)$,
we can absorb all terms multiplying $\nm V_\lambda$.
For $p=0$ this proves uniqueness, hence existence by the finite
square linear system for $\ell$. The first line of
\eqref{eq:comp} follows. The same solution satisfies the estimate
in the shifted weight. Returning to $\lambda$ gives a factor
$e^{-c_1\ep KT/2}\le e^{-c_2 K}$ in its terminal value.
Finally \eqref{eq:tx} gives the remaining bound since
$(\lambda-r_\ep)t_b\gtrsim K^2$.
\end{proof}

\subsection{The low coefficients of the adjustment}
We next estimate $\ell$ much more accurately on modes below
both diffusion cuts. This is where the negative-order bound on
the entrance derivative enters the proof. We retain the factor
$\tau$ since we will integrate a first derivative along a ray.

\begin{lemma}\label{lem:adjust}
Assume \eqref{eq:weak} and \eqref{eq:boundV}.
Let $B=\lfloor c_3\sqrt\ep K\rfloor$, where $c_3>0$ is sufficiently
small that both rates at $2B$ are at most $\lambda/4$.
For $1\le n\le B$ the adjustment in Lemma~\ref{lem:compensate}
satisfies
\begin{equation}\label{eq:adjust}
 |\ell_n|\le C\tau d_K+S .
\end{equation}
For $K=k$, $p=p_0$ as in \eqref{eq:band} and $1\le n\le M$,
\begin{equation}\label{eq:adjustmain}
 \left|\ell_n+2\tau d_k C_b\av{\bar p^2e_n}\right|
       \le C\ep^{s_0}\tau d_k+S .
\end{equation}
\end{lemma}

\begin{proof}
Write $D=(D_u,D_z)=(u-A,z)$ for the actual background perturbation
and $V=(U,Z)$ for the adjusted variation. For a frequency set
we use a subscript such as $>B$ on either component. The source
of interest is the difference between the actual reaction matrix
and the homogeneous one, applied to $V$. We remove $\ep$ from
the slow source throughout its estimation. The proof separates
the error in linearizing the matrix, the high-frequency products
and the final backward integrals.

\step{1}{The part that can contribute to low frequencies}
By Lemma~\ref{lem:forward}, $\sup_t\nn Dh\le\poly\tau$.
On frequencies $\le2B$ both equations for $V$ can be integrated
backward with gap at least $3\lambda/4$ in the weight of
\eqref{eq:comp}. The homogeneous matrix acts within each
frequency and its cost $C/\lambda$ can be absorbed. Thus
\[
 \nm{V_{\le2B}}_\lambda\le\poly\tau/\lambda+S .
\]
By Taylor's formula the difference source on any $n\le B$ is,
up to an error, the $n$th coefficient of
\begin{equation}\label{eq:highprod}
 D^2_{u,v}(f,g)(A,b,\ep)[D_{>B},V_{>2B}].
\end{equation}
Indeed terms with $V_{\le2B}$ have the preceding small factor
and the other products require the background frequency to
exceed $B$. In $L^1(0,T)$ with weight $e^{\lambda t/2}$ the
error per row is at most
\[
 \poly\tau^2/\lambda+S=o(\ep^l)\tau K^{-2h}/\lambda+S
 \quad\text{for every fixed }l,
\]
since $\zeta>2h\kappa$. We used the $X^h$ algebra estimate and
$\int_0^T e^{-\lambda t/2}\dd t\le2/\lambda$.

\step{2}{High frequencies in space and time}
Set $R_K=K^{-h}/\sqrt\lambda$ and write $\nm{\cdot}_2$ in
this step for $L^2(0,T;X^0)$. We claim
\begin{align}
 \nm{(D_u)_{>B}}_2&\le C\ep^{s_0/2}\tau R_K,&
 \nm{(D_z-e^{\ep t\Delta}w)_{>B}}_2
           &\le\poly\tau R_K/K,\label{eq:dhigh}\\
 \nm{e^{\lambda t/2}U_{>2B}}_2&\le C\ep^{s_0/2}R_K,&
 \nm{e^{\lambda t/2}(Z-e^{\ep t\Delta}p)_{>2B}}_2
           &\le\poly R_K/K .\label{eq:vhigh}
\end{align}
For the free fast heat in \eqref{eq:dhigh}, integration of each
squared exponential and \eqref{eq:weak} give
\begin{align*}
 \nm{(e^{t\Delta}(H(w)-a_{\rm in}))_{>B}}_2
 &\le C B^{s_0-1}\nn{H(w)-a_{\rm in}}{-s_0}\\
 &\le C B^{s_0-1} k^{-h-s_0}\tau
 \le C\ep^{s_0/2}\tau R_K .
\end{align*}
The nonlinear source on the background has norm
$\le\poly\tau$ in $X^h$. Integrating heat above $B$ costs
$C B^{-2}$ including the slow factor, and conversion to $X^0$
costs $CB^{-h}$. The time interval has polynomial length.
This proves \eqref{eq:dhigh}.

For \eqref{eq:vhigh} use free fast heat only on $\mu_n>\lambda$.
The weight $\lambda/2$ leaves at least half its own rate.
The same calculation with $DH(w)p$ uses
$\nn p{-s_0}\le C K^{-h-s_0}$. The contribution of $DH(w)\ell$
has the extra factor $1/K$ in $X^h$. All other fast terms have
weighted supremum in $X^h$ at rate $\lambda$ at most
$C/(\ep K)+S$, including the backward integrals when
$\mu_n<\lambda$. Passing to $L^2$ at half the weight costs
$C/\sqrt\lambda$, and the spatial conversion costs $CB^{-h}$.
The estimate for $Z$ follows in the same norms directly from
\eqref{eq:comp}. This proves \eqref{eq:vhigh}.

The two free slow heats in \eqref{eq:dhigh} and
\eqref{eq:vhigh}, in the respective norms there, cost
$C\tau R_K$ and $C R_K$. Each ordinary product coefficient is
bounded by $\sqrt2$ times the product of the $X^0$ norms.
Hence the weighted $L^1$ cost of \eqref{eq:highprod} per low
row is $C\tau R_K^2$. Two fast factors cost at most
$C\ep^{s_0}\tau R_K^2$. Slow heat errors cost
$\poly\tau R_K^2/K$.

For \eqref{eq:adjustmain} we also need a gain $\ep^{s_0}$ for a
product with just one fast factor. When $K=k$, $p=p_0$, both
free slow heats are supported on $[k,k+M]$. A product contributing
to $n\le B$ must then have its fast frequency at least $k/2$.
The fast forced parts already have the $1/K$ gain just proved.
For the free fast heat above $k/2$ use its $X^0$ bound
$C k^{-h} e^{-c k^2t}$ for the variation and multiply by $\tau$
for the background. The slow heat has $X^0$ bound $C k^{-h}$
with the corresponding factor $\tau$ for the background.
As $\lambda/2\le\ep\mu_k/8$, the weighted $L^1$ product
is at most $C\tau k^{-2h-2}\le C\ep\tau R_k^2$. This proves the required
gain also in the mixed terms.

\step{3}{Integration of the adjusted slow mode}
Write $(F_n,\ep G_n)$ for the difference source in row $n$.
Let $\Xi_n(t)$ be the inverse fundamental matrix from time
zero of \eqref{eq:variations} on the homogeneous orbit in this
row, for $1\le n\le B$. Then $\nm{\Xi_n(t)}\le e^{(\mu_n+C)t}$.
Since $\mu_n\le\lambda/4$, by \eqref{eq:comp} the endpoint
term $\Xi_n(t_b)V_n(t_b)$ is $O(S)$. Thus
\begin{equation}\label{eq:backlow}
 \ell_n=-\int_0^{t_b}
       \big((\Xi_n)_{21}F_n+\ep(\Xi_n)_{22}G_n\big)\dd t+O(S).
\end{equation}
For $\Xi=\Xi_n$ we have $\dot \Xi_{21}=(\mu_n-f_u)\Xi_{21}-\ep g_u \Xi_{22}$,
so $|\Xi_{21}|\le C\ep t e^{(\mu_n+C)t}$. Integrating the
equations once more, using the bounded time derivative of $g_u$,
gives, with $g_u^{\rm in}=g_u(a_{\rm in},b_0,\ep)$,
\begin{align*}
 \Xi_{21}&=-\ep g_u^{\rm in} t+
        O\big(\ep(1+\mu_n)t^2 e^{(\mu_n+C)t}\big),\\
 \Xi_{22}&=1+O\big((1+\mu_n)t e^{(\mu_n+C)t}\big).
\end{align*}
Each extra $t$ costs $C/\lambda$ in a bound from Step~2,
since $t^l e^{(\mu_n+C)t}\le C_l\lambda^{-l}e^{\lambda t/2}$.
In the first case \eqref{eq:backlow} costs $C\ep\tau R_K^2+S$.
In the second, $G_n=0$ and the cost is $C\ep\tau R_K^2/\lambda+S$.
These give \eqref{eq:adjust}.

For $K=k$ and $n\le M$, $(1+\mu_n)/\lambda$ is smaller than
any power of $\ep$. By Step~2, up to errors $O(\ep^{s_0}\tau d_k)+O(S)$
we need only the two free slow heats. We replace their reaction
coefficients by the values at $(u_b,b_0,0)$ with error $O(\ep+t)$
in the coefficients, and extend the integrals to infinity
with error $O(S)$. For $0\le i,l\le M$ let
$\Omega=\omega_{k+i}+\omega_{k+l}=2\ep\mu_k(1+O(M/k))$.
After removing $\tau\gamma^2 a_i'a_l'\av{e_{k+i}e_{k+l}e_n}$,
the leading term in $\ell_n$ from the ordered pair $i,l$ is
\[
 \begin{cases}
 -\ep g_{vv}^b\displaystyle\int_0^\infty e^{-\Omega t}\dd t
     =-\ep g_{vv}^b/\Omega &\text{in the first case},\\
 \ep g_u^b f_{vv}^b\displaystyle\int_0^\infty t e^{-\Omega t}\dd t
     =\ep g_u^b f_{vv}^b/\Omega^2 &\text{in the second}.
 \end{cases}
\]
The terms involving $\Xi_{21}$ in the first case cost
$O(\ep\tau R_k^2/\lambda)+O(S)$. As $\sum_{i,l}|a_i'a_l'|\le4$,
we obtain \eqref{eq:adjustmain} in both cases.
\end{proof}

\subsection{Recovery of the whole low background}
The adjustment in Lemma~\ref{lem:compensate} also contains modes
between the two diffusion cuts. Their $X^h$ norm alone would give
an error much larger than $d_k$. We apply the same adjustment to
these modes, moving the cut down at each application.

\begin{prop}\label{prop:steer}
Assume \eqref{eq:weak} and \eqref{eq:boundV}.
In either of the first two cases of Theorem~\ref{thm:B},
\eqref{eq:steering} holds and there is a $w$ in \eqref{eq:band}
with $x(w)=x_*$.
\end{prop}

\begin{proof}
We first estimate the derivative along the ray, then vary
the coefficients of the band to obtain the desired input.

\step{1}{Successive cuts}
For $K=k$, $p=p_0$, split $\ell=L_1+H_1$ at $B$ from
Lemma~\ref{lem:adjust}, with $L_1$ supported on $1,\ldots,B$.
At the first cut and with the corresponding subscripts at
each subsequent cut, \eqref{eq:adjust} gives
\[
 \nn{L_1}{-s_0}\le C\tau d_K+S,
\]
since $s_0>1/2$. Therefore
\begin{equation}\label{eq:negtoone}
 \nm{(Dx(w)-P)L_1}_{\ell^1}
 \le C M^{s_0+1/2}\ep\,\tau d_K+S
 =o(1)\tau d_K+S
\end{equation}
by \eqref{eq:tracker}. Also $\nn{H_1}h\le C/K$.
By \eqref{eq:comp},
$Dx(w)p=-Dx(w)L_1-Dx(w)H_1+O_{\ell^1}(S)$.
We apply this identity again to $H_1$ with new cutoff $B+1$.
After a fixed number $m$ of applications every cutoff is still
at least $\ep^{C_m}k$. At each step the norm of the high part gains a factor
$C/K$ relative to the incoming norm. Also $d_K\le\poly d_k$
at all the cuts. After the first cut the further low terms therefore cost
at most $\poly\tau d_k/k+S$ in $\ell^1$, by
\eqref{eq:adjust} and \eqref{eq:negtoone}. The final high term
costs $\poly k^{-m}$ by \eqref{eq:tracker}. We take
$m>\zeta/\kappa+2h+5$.

In the first low term of \eqref{eq:adjustmain} the total error is
$O(M\ep^{s_0})\tau d_k+S=o(1)\tau d_k+S$. It follows that
\[
 Dx(\tau p_0)p_0=
 2\tau d_k C_b P\bar p^2
     +o_{\ell^1}(\tau d_k)+o_{\ell^1}(A_0 d_k).
\]
Integration over $0\le\tau\le A_0$ gives \eqref{eq:steering}.

\step{2}{Prescription of the background}
Set $a'_0=1$ and take $\mathbf a=(a'_1,\ldots,a'_M)$ in a fixed
small closed $\ell^1$ ball of radius $r_1$. The cosine product
formula gives
\begin{equation}\label{eq:linearsteer}
 P\bar p^2=\sqrt2\sum_{i=1}^M a'_i e_i+R_1,\qquad
 \nm{R_1}_{\ell^1}\le C r_1^2 .
\end{equation}
The continuous map in \eqref{eq:steering} therefore differs
from a scalar multiple of the identity, with scalar bounded away
from zero, by $O(r_1^2)+o(1)$ in $\ell^1$. Its image contains a
ball of radius $c r_1$ for $r_1$ small. Indeed, subtracting the
error from a proposed output and dividing by the scalar gives a
self-map of the closed ball, to which Brouwer's theorem applies.
By \eqref{eq:larged} and the choice of $\kappa$,
$\nm{x_*}_{\ell^1}/(A_0^2d_k)\to0$. Hence $x(w)=x_*$ is attained.
\end{proof}

Proposition~\ref{prop:detect} at this input contradicts
\eqref{eq:boundV}. Thus at each level there exists a high input
and a true variation with
\begin{equation}\label{eq:vertical}
 \nn{U(T)}h> e^{c/\ep}\nn{Z(T)}h .
\end{equation}
This particular input can depend on the level.
The large fast component in \eqref{eq:vertical} need not be
a mean.

\subsection{A slow equation independent of the fast field near entry}
In the third case of Theorem~\ref{thm:B}, $x(w)$ is
determined by the slow equation alone. Its second derivative can
be computed without \eqref{eq:weak} or \eqref{eq:boundV}.

\begin{prop}\label{prop:autonomous}
Suppose $g=g(v,\ep)$ in a neighbourhood of $(u_b,b_0,0)$ and
some finite derivative of $g_{vv}$ at $(b_0,0)$ is nonzero.
For every admissible PDE entrance, there is an exponentially small
input supported on $[k,k+M]$ with $k\ge e^{\kappa/\ep}$ for
some $\kappa>0$, for which $x(w)=x_*$. In particular
\eqref{eq:puremean} holds at every observation on this orbit.
\end{prop}

\begin{proof}
The slow part of the contraction in Lemma~\ref{lem:tracker} is independent of the fast
field. Its first three derivatives are uniformly bounded. Indeed
the forward slow equation has bounded derivatives on a fixed
slow-time interval by its mild equation and Gronwall. Each
derivative of the difference equation has products containing at
least one weighted difference or its derivative. The weighted
integrals cost $C\sqrt\ep$.

Let
\[
 \Lambda(\theta)=\exp\int_0^\theta g_v(b_0-s,\ep)\dd s,\qquad
 G(\theta,\ep)=\Lambda(\theta)g_{vv}(b_0-\theta,\ep).
\]
The linear propagator on a slow row from the entrance is
$\Lambda(\theta)e^{-\mu_n\theta}$, hence $Dx(0)p_0=0$.
For $1\le n\le M$, differentiating the equality of low
terminal values twice yields
\begin{equation}\label{eq:kernel}
 (D^2x(0)[p_0,p_0])_n
  =\gamma^2\sum_{i,j=0}^M a_i'a_j'\av{e_{k+i}e_{k+j}e_n}
    \int_0^{\theta_b}G(\theta,\ep)
           e^{-(\mu_{k+i}+\mu_{k+j}-\mu_n)\theta}\dd\theta.
\end{equation}
The positive factor $\Lambda$ leaves a nonzero finite jet in $G$.
Thus for some $l_0,p\ge0$,
$|\partial_\theta^{l_0}G(0,\ep)|\gtrsim\ep^p$ for small $\ep$.
Taylor expansion and integration give, for $\lambda$ large,
\[
 \int_0^{\theta_b}G(\theta,\ep)e^{-\lambda\theta}\dd\theta
 =\sum_{l=0}^{l_0}\frac{\partial_\theta^l G(0,\ep)}{\lambda^{l+1}}
    +O(\lambda^{-l_0-2}).
\]
We choose $k$ between $K=\lceil e^{\kappa/\ep}\rceil$ and $2K$.
At $\lambda=2\mu_k$ denote the sum by $C_k$.
For some such $k$,
\begin{equation}\label{eq:jet}
 |C_k|\gtrsim\max_{0\le l\le l_0}
 |\partial_\theta^lG(0,\ep)|(2\mu_K)^{-l-1}
 \gtrsim\ep^p K^{-2l_0-2}.
\end{equation}
In fact $l_0+1$ distinct fixed values of $k/K$ in $(1,2)$,
rounded to the lattice, give uniformly invertible evaluation of
the powers $1,\ldots,l_0+1$ of $(K/k)^2$. Each $\lambda$ in
\eqref{eq:kernel} differs from $2\mu_k$ by a relative $O(M/k)$.
By \eqref{eq:jet} the integral there equals $C_k+o(|C_k|)$
uniformly.

In \eqref{eq:band}, use this $k$ and reset $\zeta>(2h+2l_0+3)\kappa$ with
$2\zeta+(2h+2l_0+2)\kappa<\eta_*$, decreasing $\kappa$ as needed.
Now $A_0=e^{-\zeta/\ep}=o(\gamma^2|C_k|)$.
The uniform third derivative and the bounded embedding
$X^h\hookrightarrow\ell^1$ give
\[
 x(A_0 p_0)=\tfrac12 A_0^2\gamma^2 C_k
                     (P\bar p^2+o_{\ell^1}(1)).
\]
Here the products in \eqref{eq:kernel} have bounded total absolute
sum over $i,j,n$ on the coefficient ball. Now
\eqref{eq:linearsteer} and the same Brouwer argument give the
assertion since $\nm{x_*}_{\ell^1}=o(A_0^2\gamma^2|C_k|)$.
\end{proof}

\subsection{From a large slope to maximal gap}
A fast vector can have appreciable projection on a homogeneous
fluctuation line. To compare the planes we remove finitely many
such projections using vectors of the actual tangent.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
In the first two cases use \eqref{eq:vertical}, and in
the third use \eqref{eq:puremean} from
Proposition~\ref{prop:autonomous}. In all cases, for some
fixed $0<c'<\kappa$ we have $\nn wh\le e^{-c'/\ep}$ and
$P_Nw=0$ for every $N\le e^{c'/\ep}$.
Let $E$ be the PDE tangent at this input and $F$ a comparison
tangent at zero from a calibrated selection of any rank,
including the PDE. We use the full description of $F$ in
Lemma~\ref{lem:smfinite}, which at PDE rank uses
\eqref{eq:entrytangent}. In $E$ we need only the velocity
and fixed-time variations.
Normalize the fixed-time variation by $\nn Uh=1$. Its slow part
is exponentially small. Subtract the multiple of the velocity
which cancels the fast mean. The slow fluctuation remains
exponentially small since the velocity has exponentially small
fluctuations and $\dot a\gtrsim\ep^{2/3}$. If
$|\av U|\ge1/2$, the resulting slow mean has magnitude
$\gtrsim\ep$ since $\dot a$ is bounded above. Otherwise the fast
fluctuation is bounded below in norm. After normalization we have
a unit vector $v\in E$ with fast mean zero and exponentially
small slow fluctuation.

By Lemma~\ref{lem:smfinite}, $\dist(v,F)\ge c_4>0$ uniformly.
Indeed the normalized velocity in $F$ is $o(1)$ from $\eA$, and the fluctuation slopes are bounded.
Fix $m$. For every $1\le n\le m$ present in the comparison rank,
$E$ contains a vector within $o(1)$ of the corresponding unit
fluctuation line vector of $F$, uniformly over the ranks. To see
this, vary the initial slow datum by $\unit n$. Its initial fast
component has bounded norm even if $DH(w)$ is far from $DH(0)$.
By the homogeneous estimates in Lemma~\ref{lem:smfinite} the
terminal contribution from this fast component is $O(\ep)$
in the fluctuations and exponentially small in the mean.
The initial slow component alone has terminal slow norm bounded
below for fixed $n$. Replacing the coefficients and hit time by
the homogeneous ones costs an exponentially small error by
Lemma~\ref{lem:forward}. Two allowed homogeneous starts have
exponentially close trajectories and observation times after
the initial strip, by contraction there and polynomial
propagation thereafter.
Their bounded ratios in the scalar Riccati equation of
Lemma~\ref{lem:smfinite} differ by $o(1)$ at the observations,
by contraction at rate at least $\mu_n/2$ on that strip and
the remaining regular and exit intervals, for small sections
and $\ep$. This proves the approximation.

Subtract from $v$ its projection coefficients on the first $m$
present fluctuation lines times these approximants in $E$.
The resulting vector has norm at least $c_4-o(1)$, and its
projection onto $F$ has norm at most $C/(1+\mu_m)+o(1)$.
Indeed the remaining fluctuation lines have slopes bounded
by $C/(1+\mu_m)+o(1)$, and the projections on the line
spanned by the velocity and on the missing slow axes are negligible.
Taking $\ep\downarrow0$ and then $m\to\infty$ proves
$\gap(E,F)=1-o(1)$ uniformly. This proves both
\eqref{eq:diameter} and the assertion for Galerkin planes.

The two inputs $0,w$ give the same observed vector. The triangle
inequality gives the error bound $1/2-o(1)$. For orthogonal projection
predictions let the worst gap be $d<1$. Each unit vector in $E$
has angular distance at most $\arcsin d$ from its normalized
projection on the predicted subspace. That projection in turn
has angular distance at most $\arcsin d$ from a unit vector in
the plane at zero. Since some unit vectors in $E$ have distance
$1-o(1)$ from the latter plane, $2\arcsin d\ge\pi/2-o(1)$.
Thus $d\ge 1/\sqrt2-o(1)$.
\end{proof}

\section{A lower bound with a single slow harmonic at entry}\label{sec:purelower}
For $g=0$, $f=u^2-v$ each slow fluctuation depends only
on its own initial coefficient. We prove
Theorem~\ref{thm:D}\textup{(1)} by testing an omitted slow
direction at a slow input supported on the first harmonic.
Every rank $N\ge2$ resolves this input exactly. The fast
entrance field may contain other harmonics.

\subsection{Lifting an omitted slow direction}
Write $w=-d\cos\chi$ with $d>0$ small, let $T$ be an observation
time of its PDE orbit, and put $L_N=\max(1,N-1)$. This
argument allows any competing $N$-dimensional plane in
$(P_NX^h)^2$ augmented by the missing slow axes.

\begin{lemma}\label{lem:lift}
If such a plane $F$ has gap at most $1-\delta$ from the full
PDE tangent $E$ at the observation, then for each $j>L_N$ the
actual fixed-time variations include one with
\begin{equation}\label{eq:lifted}
 Z(T)=\unit j+z_L,\quad z_L\in P_{L_N+1}W^h,\quad
 \nn{z_L}h+\ep\nn{U(T)}h\le C_\delta .
\end{equation}
\end{lemma}

\begin{proof}
By the two one-sided gap estimates, both $\PP_F|_E$ and
its adjoint $\PP_E|_F$ are bounded below by
$\sqrt{1-(1-\delta)^2}$. Thus $\PP_F|_E$ is invertible.
Write $\pi_s$ for projection onto the slow field, identifying
$X^h=\R\oplus W^h$.
The operator $\pi_s(\PP_F|_E)^{-1}$ has the form
\[
 \begin{pmatrix}A&B\\0&\id\end{pmatrix}
\]
for the decompositions into the $N$ retained dimensions and
the missing slow axes. Indeed $\PP_F$ preserves every omitted
slow coefficient. The range contains all finitely supported
slow fluctuations, by differentiation in their finitely
supported inverse heat images. The velocity has slow mean
$-\ep$ and slow fluctuation supported at frequency one.
Hence the range contains $P_NX^h$, so $A$ is an invertible
$N$ by $N$ matrix. In particular $\pi_s|_E$ is injective.

Lift $(0,\unit j)$ by $(\PP_F|_E)^{-1}$. Its omitted slow
coordinates agree with those of $\unit j$. Subtract a multiple
of the velocity to remove the slow mean. The multiplier costs
at most $C_\delta/\ep$, $\nn{\dot z}h=O(\ep)$ and
$\nn{\dot u}h\le C$ by \eqref{eq:speeds}. The change in slow
fluctuations is confined to frequency one, which explains
the choice $L_N\ge1$ even for $N=1$. This gives
\eqref{eq:lifted} in $E$.
By injectivity of $\pi_s|_E$ the vector is exactly the variation
from
\[
 p=e^{\omega_j T}\unit j+e^{-\ep T\Delta}z_L,\qquad
 (U(0),Z(0))=(DH(w)p,p).
\]
Only the finite support of $z_L$ is used in this inverse heat
operation.
\end{proof}

\subsection{An adjoint equation in one fast mode}
We next choose a fast frequency $k$ below $j$ such that
$\omega_j-\mu_k$ is positive and bounded. The choice will give
a large forcing in a fast row in which the low correction $z_L$
has bounded effect. For this purpose use the ordinary $X^0$
pairing and solve
\begin{equation}\label{eq:adj}
 \begin{gathered}
 \dot\psi=(-\Delta-\mu_k)\psi-f_u\psi+\lambda\psi,
 \qquad \psi_k=1,\qquad \lambda=\av{e_k f_u\psi},\\
 \psi_n(0)=0\ (n<k),\qquad \psi_n(T)=0\ (n>k).
 \end{gathered}
\end{equation}
For all sufficiently large $k$ the integral map off row $k$ is
a contraction in a unit ball about $e_k$ in $C([0,T];X^0)$.
The two integral norms cost $C/k$ by the neighbouring fast gaps,
and $\nm{f_u}_\infty$ is bounded. In particular
$\sup_t\nn{\psi-e_k}0\le C/k$.
Set
\[
 \delta_j=\omega_j-\mu_k,\qquad I(t)=\int_t^T(\delta_j+\lambda(s))\dd s .
\]
If $\omega_{L_N}\le\mu_k/2$, the variation in
Lemma~\ref{lem:lift} satisfies
\begin{equation}\label{eq:adtest}
 \begin{aligned}
 \av{\psi(T)U(T)}
 &=e^{I(0)}\av{\psi(0)e^{-\omega_j T}U(0)}\\
 &\quad+q_j^{-h/2}\int_0^T e^{I(t)}\av{\psi(t) f_v(t)e_j}\dd t
       +R_L,\\
 |R_L|+\nn{e^{-\omega_j T}U(0)}h&\le C_\delta .
 \end{aligned}
\end{equation}
Indeed the derivative of the pairing is
$(-\mu_k+\lambda)\av{\psi U}+\av{\psi f_v Z}$, justified also
by differentiating finite sums and passing to the limit
after cancellation of the two diffusion terms. We have
$Z(t)=e^{\omega_j(T-t)}\unit j+e^{-\ep(T-t)\Delta}z_L$.
For the low input the remaining kernel is bounded by
$C e^{-(\mu_k/2-C)(T-t)}$. The entrance bound in
\eqref{eq:adtest} follows from \eqref{eq:entrance}.

For the comparison of exponents set
\begin{equation}\label{eq:J}
 \delta_*=\sqrt{b_0},\quad \theta_*=\tfrac34 b_0,\qquad
 J_*(\theta)=\int_\theta^{b_0}
            \big(\delta_*-2\sqrt{b_0-s}\big)\dd s
       \quad(0\le\theta\le b_0).
\end{equation}
Extend $J_*$ by zero to the right.
Its strict maximum is at $\theta_*$, and
$J_*(\theta_*)=b_0^{3/2}/12>0>J_*(0)=-b_0^{3/2}/3$. For every $c_0>0$,
\begin{equation}\label{eq:margin}
 J_*(\theta_*)>\max\{0,J_*(0),\sup_{\theta\ge0}
                         (J_*(\theta)-c_0\theta)\}.
\end{equation}
The last term controls a fast initial transient, regardless of
its sign. In fact for the quadratic reaction, given any tolerance,
\begin{equation}\label{eq:Japprox}
 |\ep T-b_0|+\sup_{0\le t\le T}|\ep I(t)-J_*(\ep t)|
\end{equation}
is below that tolerance if $|\delta_j-\delta_*|$, $d$ and
$\ep$ are sufficiently small and $k$ sufficiently large. This
holds uniformly over the admissible bounds and observation levels.
By \eqref{eq:adj},
$\lambda=2a+O(\nn yh+1/k)$. The fluctuation is $O(d+\ep)$
by the fast gap. On every compact age interval strictly before
$b_0$, $\dot a=a^2-b+\av{y^2}$ and regular attraction give
$a=-\sqrt{b_0-\theta}+O(d+\ep)$ by \eqref{eq:entrance}.
At equal mean the slow times differ from the homogeneous ones
by $O(d)$ by Lemma~\ref{lem:forward}. Thus
$\ep T=b_0+O(d+\ep^{2/3})$ by Proposition~\ref{prop:pass}.
The contribution from the remaining age interval can be made
arbitrarily small since the integrands are bounded.

\subsection{Positive harmonics in the auxiliary adjoint}
To exploit \eqref{eq:margin} we need a lower bound on the
adjoint response far from row $k$. At our input the slow forcing in the fast fluctuation has
a positive first harmonic. Lower bounds on the generated
harmonics for passage times
appear in \cite[Theorem~11.18, Step~4]{Early} and
\cite[\S17, (17.3)]{Middle}.
Here we need the sign also in the adjoint equation, which
is integrated in opposite directions on the two sides of $k$.
An exponential lower bound in the frequency difference
will suffice for testing frequencies of order $1/\ep$.

\begin{lemma}\label{lem:cascade}
Let $f=u^2-v$, $w=-d\cos\chi$ for fixed small $d>0$.
There are $t_0,c_0>0$ and $d_0\in(0,1)$ such that for each
large $k$ there is a function $\widetilde\psi$ satisfying
\begin{align*}
 \nn{\psi(t)-\widetilde\psi(t)}0&\le C k^{-1}e^{-c_0 t},\\
 \widetilde\psi_j(t)&\ge0\quad(j>k),\\
 \widetilde\psi_j(t)&\ge c j^{-2}d_0^{j-k}
       \quad(j>k,\ t_0\le t\le T-j^{-2}).
\end{align*}
The rate $c_0$ can be fixed before choosing $d$.
\end{lemma}

\begin{proof}
We first control the harmonics of an auxiliary solution and
then estimate their contribution to the adjoint.

\step{1}{The fast fluctuation}
Keep the actual mean $a(t)$ and solve for an auxiliary fluctuation
$y_*$ with zero initial data,
\[
 \dot y_*=\Delta y_*+Q(2a y_*+y_*^2-z),\qquad
 z=-d e^{-\mu_1\ep t}\cos\chi .
\]
By the fast gap and smallness,
$\nn{y_*}h\le Cd$ and $\nn{y-y_*}h\le C e^{-c_0t}$.
Let $Y_n$ be the complex Fourier coefficients of $y_*$ at
$\pm n$, $n\ge1$. They solve
\begin{equation}\label{eq:positive}
 \dot Y_n=(-\mu_n+2a)Y_n+
 \tfrac12d e^{-\mu_1\ep t}\mathbf 1_{n=1}
 +\sum_{l=1}^{n-1}Y_lY_{n-l}+2\sum_{l\ge1}Y_lY_{n+l}.
\end{equation}
They are nonnegative and $Y_{n+1}\le r Y_n$ with $r=1/2$.
For the latter inequality, on its equality face the quadratic
sums at $n+1$ are bounded by $r$ times those at $n$ plus
$Y_1Y_n$. The term $r(\mu_{n+1}-\mu_n)Y_n$ dominates this
excess for small $d$. These inward inequalities first apply
to the finite truncations with zero remaining coefficients,
and pass to the solution by convergence of the mild equations.

There is also a lower bound $Y_n\ge C_0 n d_0^n$ for
$t\ge t_n=1+\sum_{l=2}^n l^{-2}$. First $Y_1\ge cd$ for
$t\ge1$ since $\ep T$ is bounded. For $n\ge2$ integrate the
first sum in \eqref{eq:positive} over the last $n^{-2}$ units
of time. The lower bound is
\[
 c n^{-2} C_0^2 d_0^n\sum_{l=1}^{n-1}l(n-l)
   =c n^{-2} C_0^2 d_0^n n(n^2-1)/6 .
\]
Choose $C_0$ sufficiently large, then $d_0$ small enough for
the first mode. This proves the induction with
$t_0=\sup_n t_n$.

\step{2}{The rows above $k$}
Now keep the actual scalar $\lambda$ in \eqref{eq:adj} and solve
the equations off $k$ with $f_u$ replaced by $2(a+y_*)$, still
taking $\widetilde\psi_k=1$. For the difference, the extra weight $e^{c_0t}$ changes
the gaps by at most $c_0$. The weighted source is bounded
by Step~1, so the same contraction gives the first bound.
For $n>k$,
\[
 \widetilde\psi_n(t)=\int_t^T
 e^{-\int_t^s(\mu_n-\mu_k-2a+\lambda)\dd l}
 \,\av{e_n\,2y_*(s)\widetilde\psi(s)}\dd s .
\] The contribution of row $k$ to its source is
$2(Y_{n-k}+Y_{n+k})$. The absolute contribution from rows
$l<k$ is bounded by $C k^{-1}Y_{n-k}$, since
$Y_{n-l}\le r^{k-l}Y_{n-k}$ and the off-row norm is $O(1/k)$.
This also covers the constant row with its different
normalization. The remaining high matrix has nonnegative entries.
With the lower rows fixed, iteration on the upper rows
starting at zero gives nonnegativity. On $[t,t+n^{-2}]$
the scalar kernel is bounded below by a positive constant.
Integrating $Y_{n-k}$ alone on this interval gives the
claimed lower bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:D}\textup{(1)}]
With $c_0$ from Lemma~\ref{lem:cascade} take $\tau>0$
smaller than a tenth of the margin in \eqref{eq:margin}.
We choose $d$ in the physical ball and the tolerance
on $\delta_j$ so that \eqref{eq:Japprox} is at most $\tau$ for
small $\ep$ and large $k$. We may also take a fixed interval
about $\theta_*$ before every observation on which
$J_*\ge J_*(\theta_*)-\tau$. Now take
\[
 k=\lfloor\eta/\sqrt\ep\rfloor,\qquad
 j=\left\lceil\sqrt{(\mu_k+\delta_*)/(\ep\mu_1)}\right\rceil .
\]
Then $\ep j\to\eta$ and $0\le\delta_j-\delta_*\le C\eta+o(1)$.
We fix $\eta>0$ sufficiently small for the tolerance and for
$\eta\log(1/d_0)<\tau$. For $N\le\eta/(3\ep)$,
$\omega_{L_N}\le\mu_k/2$ and $j>L_N$.

If the gap stayed below $1-\delta$ on a sequence of such
ranks, levels and comparison planes, we could use
\eqref{eq:adtest} with $f_v=-1$. The integral with
$\widetilde\psi_j$ has one sign and its magnitude after the
factor $q_j^{-h/2}$ is bounded below by
$\exp((J_*(\theta_*)-4\tau)/\ep)$ by integration on the
chosen interval. The error from $\psi-\widetilde\psi$ costs at
most
\[
 C\ep^{-1}\exp\left(
  (\tau+\sup_\theta(J_*(\theta)-c_0\theta))/\ep\right).
\]
The initial term costs at most $C_\delta e^{(J_*(0)+\tau)/\ep}$.
All these errors and $R_L$ are negligible by \eqref{eq:margin},
whereas the left side of \eqref{eq:adtest} is $O_\delta(1/\ep)$.
This contradiction proves the assertion.
\end{proof}

\section{Construction by groups of slow rates}\label{sec:groups}
We now turn to the two upper bounds. Our coordinates below
a frequency $J$ will specify some data at entry. From $J$
onwards we will prescribe a component at the current time,
as in \cite[\S\S5--6]{Fold}. Indeed the
positive-time solution map in all the initial coordinates has
compact derivative by smoothing, so these coordinates alone
cannot give an embedded chart for the PDE.

For Theorem~\ref{thm:C} we construct the finite family below
$J$ by grouping slow modes by rate of decay. The method
extends the groups used for $g=0$ in \cite[\S26]{Long}.
With feedback we must control how each new group changes
the slow entrance itself. Section~\ref{sec:pureupper} will
modify this construction for Theorem~\ref{thm:D}.

\subsection{Extending the reactions}
When we specify a high mode at a positive time, its earlier
values can be large. We extend the reactions so that even
then variations in a high mode have little effect on the
lowest frequencies. Write $\HHH^i=X^i\times W^i$,
$\mathbf u=(u,z)$ and $\DD=\diag(-\Delta,-\ep\Delta)$.
For a single field $v$ define
\begin{equation}\label{eq:prefix}
 (\mathcal K_d v)_k=v_k\chi_0(\nn{P_{k+1}v}h^2/d^2)
\end{equation}
with a fixed smooth function $\chi_0$ equal to one up to $1$,
zero from $4$ onwards and taking values in $[0,1]$. Write
$\hat y=\mathcal K_d y$, $\hat z=\mathcal K_d z$.
Use a smooth scalar function $m(a)$ equal to $a$ throughout
the passage up to $2\rho$ and near $u_b$, constant past
$3\rho$ on the right and below a negative cutoff on the left.
Take it nondecreasing with bounded first derivative and small
range. Put
\begin{equation}\label{eq:extended}
 \begin{aligned}
 \FF(t,\mathbf u)&=(f(m(a)+\hat y,b(t)+\hat z,\ep),
       \ep Qg(m(a)+\hat y,b(t)+\hat z,\ep)),\\
 \dot{\mathbf u}&=-\DD\mathbf u+\FF_N(t,\mathbf u),\qquad \FF_N=P_N\FF,\\
 -1&\le t\le\Tend=3b_0/\ep,\qquad
 0\le\tau\le\Tobs=5b_0/(2\ep).
 \end{aligned}
\end{equation}
At rank $N$ the equation acts on $P_N\HHH^h$, with
$\tau$ the time of chart evaluation. We choose the cutoff radius
$d$ small, then the sections, and then the data. On solutions
of \eqref{eq:extended} from the initial neighbourhood at $t=0$,
the two fluctuation cutoffs remain inactive up to $\Tend$.
Indeed the argument of Step~1 of Proposition~\ref{prop:pass} bounds the
fluctuations independently of the mean as long as $m(a)$ is
small. After the enlarged exit, $\dot a\ge c_\rho$ until
$a=3\rho$. Indeed $b$ is decreasing and its magnitude at
exit is small compared with $\rho^2$ by comparison with the
homogeneous orbit in Lemma~\ref{lem:forward}. The initial
neighbourhoods can be chosen to keep the fluctuations small
compared with $\rho^2$ as well.
Hence this part has bounded length in fast time. Where $m$ is constant,
the mean no longer affects the other rows. The fluctuation gap
and Gronwall in slow time then bound the variations of the
fluctuations, and integration of the fast mean costs at most
$C/\ep$. In particular the polynomial forward bounds of
Lemma~\ref{lem:forward}, with possibly larger powers, extend
to $\Tend$, also for \eqref{eq:interp} in place of $P_N$.

The following cutoff estimates apply both to the initial
family and to the high slow modes in
Construction~\ref{con:extension}.

\begin{lemma}\label{lem:remote}
The source $\FF$ is smooth with bounded field derivatives at
every fixed order in $\HHH^h$. For $-h\le i\le h$ its derivatives
of orders one through three, with one argument in order $i$ and
the others in order $h$, are bounded into $\HHH^i$. If an
argument is supported on frequencies at least $j$ and $n\le j/2$,
then for $1\le l\le3$,
\begin{equation}\label{eq:remote}
 q_n^{i/2}|(\FF^{(l)}[v_1,\ldots,v_l])_n|
 \le C j^{-h-i}q_n^{i/2}\nn{v_1}i\prod_{m=2}^l\nn{v_m}h .
\end{equation}
The corresponding estimates for the slow row gain $\ep$,
and the bounds persist after one partial time derivative.
The fast row's first derivative in $u$ is arbitrarily small
in these orders for sufficiently small cutoffs and sections.
\end{lemma}

\begin{proof}
Only nested projections with norm at most $2d$ contribute to
\eqref{eq:prefix} or its derivatives. Thus the sum of
$q_k^h v_k^2$ over the active indices is at most $4d^2$.
In a differentiated cutoff a weak input $p$ inside an inner
product at $k$ costs at most $C q_k^{(h-i)/2}\nn pi$ by
Cauchy--Schwarz on $P_{k+1}$. The output weight at order $i$
then gives an order-$h$ sum on the outside coefficient.
If $p$ occurs outside, sum $q_k^i p_k^2$ directly. Bounds on
the next derivative give the Fr\'echet remainders by Taylor's
formula. A differentiated cutoff with a tail argument vanishes
below $j$.

Apply \eqref{eq:scale} and group the factor containing the
tail argument separately from all the remaining factors in
each product. At output $n\le j/2$ the two frequencies are
comparable and at least $j/2$ in absolute value. Their norms
are bounded in orders $h,i$ in some order. Cauchy--Schwarz
gives the ordinary coefficient bound $Cj^{-h-i}$ times the
input norms. This proves \eqref{eq:remote}. Partial time
differentiation acts only on $b$. The small derivative in $u$
uses $f_u(0,0,0)=0$ and the first derivative bounds of the
cutoffs, which are independent of their radii.
\end{proof}

\subsection{The finite family}
Fix $1/2<s_0<\min(h,1)$ for the construction. We use
\begin{equation}\label{eq:switch}
 J=\lceil e^{B/\ep}\rceil,\qquad p_N=\min(N,J),\qquad
 \mathcal I_h=\{h,h-1,-s_0\},\qquad \delta_h=a_h-1/2>0 .
\end{equation}
In estimates $\EE$ denotes $e^{C/\ep}$ independently of
$B,N$, with $C$ allowed to increase a fixed number of times.
We will choose $B$ large after fixing these constants. The parameters in the next definition will specify
a family of solutions to which we can add the remaining
slow modes. Estimates on parameter balls are understood on
slightly smaller closed balls.

\begin{definition}\label{def:initial}
A \emph{reference family} $B^N(t,c)$ consists of solutions
of \eqref{eq:extended} in $P_N\HHH^h$ on $[0,\Tend]$ with
$c\in B_{p_N}(4r)$,
$r>0$ fixed, starting in the small neighbourhood of
Proposition~\ref{prop:pass}. The paths are jointly $C^1$
in $t,c$ in order $h$. At zero input $B^N(0,0)=(a_{\rm in},0)$
as in \eqref{eq:entrance} and $D_cB^N(0,0)$ preserves
individual frequencies. We require
\begin{equation}\label{eq:initial}
 \begin{aligned}
 \nm{D_c B^N(0,c)}_{i\to i}&\le C,\quad
 \nm{D_c (B^N)^z(0,c)-\id}_{i\to i}=o(1)
                                  \qquad(i\in\mathcal I_h),\\
 \Pi_{p_N}(B^N)^z(0,c)&=0,\qquad
 \nn{\partial_t B^N(0,c)}h\le\EE(1+J^2).
 \end{aligned}
\end{equation}
Superscripts $u,z$ denote components. The identity in
\eqref{eq:initial} is inclusion of the parameter space.
For fixed $\ep$ we require $B^N\to B^\infty$ uniformly in
$C^1$ in $t,c$ as $N\to\infty$, when $p_N=J$ eventually.
\end{definition}

To construct $B^N$, choose cuts between groups of rates.
Write $P(\lambda)$ for projection onto all rows of $\DD$
of rate below $\lambda$ and $Q(\lambda)=\id-P(\lambda)$.
For integers $m\ge0$ let $\sigma_m=\mu_1 m$ and
$d_m=\min(1,\sqrt{\ep(m+1)})$. Choose, independently of rank,
\begin{equation}\label{eq:cuts}
 \vartheta_m/\mu_1\in [m+2/5,m+3/5],\qquad
 \dist(\vartheta_m,\{\omega_j:j\ge1\})\ge c_* d_m .
\end{equation}
The distance to the fast rates is at least $2\mu_1/5$.
Counting square roots, at most $C/d_m$ slow rates occur in
the interval enlarged by a fixed small fraction. Thus $c_*>0$
can be fixed sufficiently small. Let $I_m$ consist of the
indices $1\le j<p_N$ with $\vartheta_{m-1}<\omega_j<\vartheta_m$,
taking $\vartheta_{-1}<0$. Write $c_m$ for the corresponding
block of $c$. For $m\ge1$ every $j\in I_m$ is comparable to
$j_m=\sqrt{m/\ep}$. Among any $D\ge1$ consecutive intervals
at most $C(1+\sqrt{D/\ep})$ contain any rates, even counting
both fields and all frequencies.

\begin{construction}\label{con:groups}
Start with the solution of \eqref{eq:extended} on $[0,\Tend]$
from
\begin{equation}\label{eq:q0}
 Q_0=(U_N(b_0+c_0),c_0).
\end{equation}
For each successive $m\ge1$ with $I_m\ne\varnothing$, let $B_-$ be the path
already constructed and replace it by $B_-+Y_m$. Write
$P_-=P(\vartheta_{m-1})$ for projection onto \emph{all} rows below
the cut, $P_+=\id-P_-$. The increment solves
\begin{equation}\label{eq:group}
 \begin{aligned}
 \dot Y_m&=-\DD Y_m+\FF_N(t,B_-+Y_m)-\FF_N(t,B_-),\\
 P_-Y_m(\Tend)&=0,\qquad P_+Y_m(0)=(0,c_m).
 \end{aligned}
\end{equation}
The final path, or the one from \eqref{eq:q0} if there
are no later groups, is $B^N(t,c)$.
For rank comparisons use the same construction on the full
space with \eqref{eq:interp} in place of the projection in
both the evolution and the elliptic equation, keeping the
sets $I_m$ fixed.
\end{construction}

Figure~\ref{fig:groups} shows which data are specified in
\eqref{eq:group}. For example the slow mean is already fixed
and absent from the rows, while the fast mean belongs to
$P_-$ at every step with $m\ge1$. Each new difference
preserves the earlier terminal conditions.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[>=Latex,x=1cm,y=1cm,font=\small]
 \fill[ink!6] (0,0.1) rectangle (9.2,1.57);
 \fill[sea!7] (0,1.57) rectangle (9.2,2.96);
 \draw[ink,->] (0,0)--(9.75,0) node[right] {$t$};
 \draw[ink,->] (0,0)--(0,4.05) node[left] {rate};
 \draw[ink!80] (9.2,0)--(9.2,3.77);
 \node[below] at (0,0) {$0$};
 \node[below] at (9.2,0) {$T_{\Box}$};
 \foreach \y/\ll in {1.57/{\vartheta_{m-1}},2.96/{\vartheta_m}}{
  \draw[ink,dashed] (-.1,\y) --(9.45,\y);
  \node[left] at (-.1,\y) {$\ll$};}
 \foreach \y in {.44,1.07}{
  \draw[clay,line width=1pt,->] (9.2,\y)--(.1,\y);
  \fill[clay] (9.2,\y) circle(2pt);}
 \foreach \y in {1.95,2.65}{
  \draw[sea,line width=1.1pt,->] (0,\y)--(9.12,\y);
  \fill[sea] (0,\y) circle(2pt);}
 \foreach \y in {2.27,3.48}{
  \draw[violetblue,densely dotted,line width=1.2pt,->] (0,\y)--(9.12,\y);
  \draw[violetblue,fill=white] (0,\y) circle(2.3pt);}
 \node[clay,fill=white] at (4.60,.75) {zero at the terminal time};
 \node[sea,fill=white] at (4.60,1.95) {slow data $c_m$};
 \node[violetblue,fill=white] at (4.60,3.48) {zero at entry};
 \node[right,sea] at (9.55,2.65) {$j\in I_m$ (slow)};
 \node[right,violetblue] at (9.55,2.27) {fast};
 \node[right,ink] at (9.55,.75) {$P_-$};
\end{tikzpicture}
\caption{Integration of $Y_m$ from the marked endpoints.
Dotted rows, including higher slow modes, start at zero (schematic).}
\label{fig:groups}
\end{figure}

For $m\ge1$ and $0\le l\le3$ set
\begin{equation}\label{eq:groupweight}
 \eta_m=c_1\min(d_{m-1},d_m),\quad
 \nm Y_{l,i}=\sup_{0\le t\le\Tend}
      e^{(\vartheta_{m-1}+l\eta_m)t}\nn{Y(t)}i .
\end{equation}
Choose $c_1$ small so that these four rates keep half the
gaps in \eqref{eq:cuts}. The fast integrals in
\eqref{eq:group} then cost $C$ and the slow integrals cost
$C\ep/d_m\le C\sqrt\ep$ including $\ep$. By
Lemma~\ref{lem:remote} the fast self-interaction is small.
With a fixed large relative weight on the slow component we
obtain a contraction, valid for any preceding path. In
particular $\nm{Y_m}_{3,h}\le C\nn{c_m}h$.
At each $\ep$ only finitely many groups are occupied
($I_m\ne\varnothing$). Smooth dependence on all the data now
follows by differentiation of the contractions.

\subsection{Uniform estimates at entry}
The prescribed slow blocks are orthogonal. To sum the rest
we need small factors on the changes at entry. For $m\ge1$,
$j=j_m$ define
\begin{equation}\label{eq:weights}
 \begin{aligned}
 b_m(h)&=j^{-2}+j^{-2a_h}
 \left(\sum_{n\ge0}\frac{(1+n)^{2a_h}}{(1+|n^2-m|)^2}\right)^{1/2},\\
 b_m(i)&=j^{-2}+j^{-h+s_i}
 \left(\sum_{n\ge0}\frac{(1+n)^{-2s_i}}{(1+|n^2-m|)^2}\right)^{1/2},
 \quad i<h,\quad s_i=\max(0,-i).
 \end{aligned}
\end{equation}
Over occupied $m\ge1$, for $i<h$ in $\mathcal I_h$,
\begin{equation}\label{eq:sumgroups}
 \begin{gathered}
 \sum b_m(h)^2\lesssim\ep^{2a_h},\qquad
 \sum b_m(i)^2\lesssim\ep^2+\ep^{h-s_i},\qquad
 \sum j_m^{-2}\lesssim\ep\log(2/\ep).
 \end{gathered}
\end{equation}
For the last bound sum the harmonic series to $m=1/\ep$
and count occupied groups on dyadic intervals thereafter.
The first two bounds hold even over all $m\ge1$.
Indeed, for $n\asymp\sqrt m$ sum $(1+|n^2-m|)^{-2}$ in
$m$ first. Apart from the powers of $\ep$ this leaves
$\sum n^{-2a_h}$ and $\sum n^{-2h}$, respectively.
Outside this range the two inner sums in \eqref{eq:weights}
are $O(m^{a_h-3/2})$ and $O(m^{-3/2})$ by comparison of
$1+|n^2-m|$ with $m+n^2$. This proves \eqref{eq:sumgroups}
since $\sum j_m^{-4}=O(\ep^2)$.

Write $c_>=\sum_{m\ge1}c_m$ and $\Delta_0=B^N(0,c)-Q_0-(0,c_>)$.
For partial constructions restrict both sums to the groups
already used. In the next result $C^k_h$ uses order $h$
in all directions and in the range.

\begin{lemma}\label{lem:sumgroup}
Construction~\ref{con:groups} gives a reference family with
\begin{equation}\label{eq:prepB}
 \nn{(B^N)^u(0,\cdot)-U_N(b_0+(B^N)^z(0,\cdot))}{C^1_h}
           \le C\ep^{\beta_h}.
\end{equation}
For every partial construction, including the interpolation,
$\nn{B^N(0,\cdot)}{C^2_h}\le C$ and
\begin{equation}\label{eq:initialsum}
 \begin{aligned}
 \sup\nm{D\Delta_0}_{i\to i}&=o(1)\quad(i\in\mathcal I_h),\\
 \nn{\Delta_0^u}{C^1_h}
     +\nn{\Delta_0^z}{C^1(X^h\,;\,X^{h-2a_h})}&\le C\ep^{a_h}.
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
We estimate one group and its first two variations, summing
at entry in each case. We then compare to the elliptic
solution at the actual slow field.

\step{1}{One group}
Write $Y=Y_m$, $j=j_m$ and $a=\nn{c_m}h$. In the weight
$l=3$ of \eqref{eq:groupweight}, the slow part off $I_m$
has order-$h$ norm at most $Ca/j$. In this estimate we use the
entire slow group between the cuts if the range of parameters
has been truncated inside it. For $j\le C_0/\ep$ this follows
from $\ep/d_m\lesssim1/j$. For larger $j$ the slow spacing
near the group is at least $c\ep j$, and since the group is
occupied and has rate width $O(1)$, all other slow rows are
at least $c'\ep j$ from the weight, for large $C_0$.
For slow indices below $j/4$ the bound improves to $Ca/j^2$
by the rate distance $\gtrsim m$.

We claim that $\nm{Y^u}_{3,h}\le C b_m(h)a$. In the integral equation with averaged Jacobian, we can
absorb the fast self-interaction.
The slow part below $j/4$ costs $Ca/j^2$.
Fast outputs $n\ge j/16$ have gap $\gtrsim j^2$ for small
$\ep$, giving the same bound on the remaining source.
For $n<j/16$, a slow input above $j/4$ gives a source bounded
on this row by
\[
 C a j^{-2h}(1+n)^h\le C a j^{-2a_h}(1+n)^{a_h}
\]
by \eqref{eq:remote}. Its heat integral costs
$C/(1+|n^2-m|)$. Squaring the row bounds and summing proves
the claim. This last argument also applies with one weak
direction in order $i<h$, even when the high factor is
measured in order $h$. Use
$j^{-h-i}(1+n)^i\le Cj^{-h+s_i}(1+n)^{-s_i}$
on these rows. The resulting factor is $b_m(i)$.

At entry the data on all rows above the cut are prescribed. These estimates give
\begin{equation}\label{eq:incr0}
 \nn{Y(0)-(0,c_m)}h\le C(b_m(h)+j^{-1})a .
\end{equation}
The total error over any partial sum is $o(1)\nn{c_>}h$ by
Cauchy--Schwarz and \eqref{eq:sumgroups}. This keeps every
initial state in the small-data domain of the forward estimates.
All the preceding estimates on a single group used only the
global derivative bounds on the extended reactions.

\step{2}{First derivatives}
For an input direction let $L$ be the largest norm of an
initial variation over the preceding partial constructions in
order $i$. The variation $V_-$ of $B_-$ satisfies
\begin{equation}\label{eq:spare}
 \nn{V_-(t)}i\le C L e^{\eta_m t}.
\end{equation}
Indeed on the initial strip use Lemma~\ref{lem:forward}.
At later times $\eta_m\gtrsim\sqrt\ep$ and this exponential
dominates any fixed polynomial in $1/\ep$. Differentiating
\eqref{eq:group} gives a linear problem for $\delta Y$
with prescribed $\delta c_m$, coefficient $D\FF_N(B_-+Y)$
and additional source
\begin{equation}\label{eq:gbdiff}
 \big(D\FF_N(B_-+Y)-D\FF_N(B_-)\big)V_-
    =\int_0^1 D^2\FF_N(B_-+sY)[Y,V_-]\dd s ,
\end{equation}
suppressing the common time argument. In weight $l=2$ we
obtain $\nm{\delta Y}_{2,i}\le C A_m$ with
$A_m=\nn{\delta c_m}i+L a$ by \eqref{eq:spare}.
The same slow bounds as in Step~1 hold with $A_m$ in place
of $a$. For the fast row the additional term
\eqref{eq:gbdiff} contains either $Y^u$, costing $Cb_m(h)a$,
a low slow part costing $Ca/j^2$, or a slow factor above
$j/4$ to which the weak estimate in Step~1 applies.
Consequently
\begin{equation}\label{eq:gincr}
 \nm{\delta Y^u}_{2,i}\le C(b_m(i)+b_m(h))A_m,\qquad
 \nn{\delta Y^z(0)-\delta c_m}i\le C j^{-1} A_m .
\end{equation}
For $i=h$ and $r'=a_h$ or $1$, measuring the latter
difference in $h-2r'$ costs at most $C(j^{-2}+j^{-2r'})A_m$
by separating the slow indices below $j/4$. This needs no
multiplication in order $h-2$.

Now take $L$ to be the maximum over all partial sums.
The sum of the errors in \eqref{eq:gincr} at entry is at most
\[
 o(1)(\nn{\delta c_>}i+L\nn{c_>}h)
\]
using \eqref{eq:sumgroups}. Since the directly prescribed
directions add orthogonally, absorption yields
$L\le C(\nn{\delta Q_0}i+\nn{\delta c_>}i)\le C'\nn{\delta c}i$ by
elliptic inversion at order $i$.
The fast and weaker slow bounds follow by the first sum in
\eqref{eq:sumgroups} and
$\sum_{m\ge1}j_m^{-4r}\le C\ep^{2r}$ for $r>1/2$.
The same estimates for values follow from Step~1 or integration
from $c_>=0$. This gives the first derivative bounds in
\eqref{eq:initialsum}.

\step{3}{Second derivatives}
Let $L_2$ be the maximum of the norms of the mixed initial
variations over all partial sums for two unit directions
in order $h$. Write $a_1,a_2$ for their norms in group $m$.
The second variation of $B_-$ costs $C(1+L_2)e^{2\eta_m t}$
as in \eqref{eq:spare}. Put $B_+=B_-+Y$,
$F_\pm^{(r)}=D^r\FF_N(t,B_\pm)$, $V_s=\delta_s B_-$ and
$W_s=\delta_s Y$ for $s=1,2$. In the mixed variation of \eqref{eq:group}
the boundary data vanish. After separating $F'_+\delta_{12}Y$,
the reaction terms are
\[
 \begin{aligned}
 &(F'_+-F'_-)\delta_{12}B_-+(F''_+-F''_-)[V_1,V_2]\\
 &\quad{}+F''_+[W_1,V_2]+F''_+[V_1,W_2]+F''_+[W_1,W_2].
 \end{aligned}
\]
Both differences contain $Y$ by integration as in
\eqref{eq:gbdiff}. The other terms contain $W_1$ or $W_2$. With
$l=1$ we can afford two factors $e^{\eta_m t}$ in terms
with $Y$ and one in terms with $\delta Y$. Applying
Steps~1--2 to these factors, and \eqref{eq:remote} through
order three for high slow inputs, gives
\[
 \nn{\delta_{12}Y(0)}h
       \le C(b_m(h)+j^{-1})((1+L_2)a+a_1+a_2).
\]
Here $(a+a_1)(a+a_2)\lesssim a+a_1+a_2$. Summation and
absorption as in Step~2 give $L_2\le C$, since the first
group has bounded second derivative by \eqref{eq:elliptic}.

\step{4}{The affine case for $h<1$}
Suppose $h<1$ and $f_{vv}(u,v,0)=0$ near $(u_b,b_0)$.
Use a short enough initial strip for this identity and for
inactivity of all cutoffs, also between consecutive paths.
At entry the fast component of each partial sum and its
first variations in unit directions are sums of bounded
$X^{h+1}$ terms from \eqref{eq:q0} and errors
$O_{X^h}(\ep^h)$. They have the same decomposition throughout
the initial strip. Indeed the forced fluctuation heat integrals
gain one derivative uniformly by the gap and
\eqref{eq:scale}. The mean is bounded there. The decompositions
hold also on the line segments in \eqref{eq:gbdiff}.

On this strip the coefficient $f_v(u,v,0)$ depends only on $u$.
It and its first variations therefore have $X^h$ tails above
$j/8$ of size at most $C(j^{-1}+\ep^h)$ by composition on the
smoother part and the Lipschitz bound on the rest. Using $\ep$
instead of zero adds $C\ep$ to the estimate.
In the fast equation this improves the contribution of a slow
factor above $j/4$ to outputs $n<j/16$ by the factor
$C(j^{-1}+\ep^h+\ep)$, since the complementary product must
have frequency above $j/8$. The same improvement applies to
\eqref{eq:gbdiff} with high slow $Y$, by differentiating
$f_v$ along $V_-$. To discard the later strip, repeat the
value estimate in weight $l=2$ and the first derivative estimate
in weight $l=0$. The unused $\eta_m$ gives
$e^{-c/\sqrt\ep}$ there by the preceding stronger weights
and the polynomial forward bounds. In the derivative estimate
the term with $Y^u$ uses the improved value estimate.
Thus in the fast sums we retain $j^{-2}$ and can multiply the
rest of $b_m(h)$ by $C\sqrt\ep$, since $j^{-1}\lesssim\sqrt\ep$.
The new square sum has square root $O(\ep+\ep^{h+1/2})=O(\ep)$.
Thus $\nn{\Delta_0^u}{C^1_h}\le C\ep^{\beta_h}$ in all cases.

\step{5}{Preparation and regularity}
Set $z_*=(B^N)^z(0,c)$. Since $c_>$ is supported on
$j\gtrsim1/\sqrt\ep$, Step~2 with $r'=\beta_h$ gives
$\nn{z_*-c_0}{C^1(X^h\,;\,X^{h-2\beta_h})}\lesssim\ep^{\beta_h}$.
We have
\[
 \nn{D^lU_N(v)[p_1,\ldots,p_l]}h
      \lesssim\nn{p_1}{h-2\beta_h}\prod_{k=2}^l\nn{p_k}h
           \qquad(l=1,2).
\]
Indeed the inverse linearized elliptic operator maps $X^{h-2}$
to $X^h$ by small perturbation on these spaces. If $h-2\beta_h\ge-h$
then \eqref{eq:scale} applies to the differentiated products.
Otherwise $f_{vv}=0$ at $\ep=0$ near entry, so the weak input
$p_1$ occurs directly only with multipliers $f_v$ or
$f_{vu}DU_N(v)p_2$ bounded in $X^{h+2}$. All terms containing
$DU_N(v)p_1$ are estimated in $X^h$. Integrating $DU_N$ on
the segment from $b_0+c_0$ to $b_0+z_*$ and differentiating
this integral proves \eqref{eq:prepB} by the fast bound.

At entry the changes beyond the prescribed data are below
the successive cuts. Hence $z_*$ has no modes $\ge p_N$
and all fast changes have $\mu_n\le\omega_{J-1}$.
The initial generator therefore costs $C(1+J^2)$, since
the original fast field is bounded in $X^{h+2}$.
At zero input all increments vanish and the linearizations
preserve frequencies. This gives \eqref{eq:initial}.
At fixed $\ep$ there are finitely many steps on a fixed
finite-dimensional ball for $N\ge J$. Projection of the
limiting paths and their parameter derivatives gives uniform
convergence by compactness and the contractions. At entry
the changes lie in a fixed finite-dimensional space and the
elliptic data converge in $X^{h+2}$ by inversion. Thus the
initial velocities converge in order $h$, and the same holds
on the whole interval by the time-differentiated equation.
\end{proof}

\section{Continuation with all slow modes}\label{sec:extension}
A reference family only accounts for finitely many parameters
at a given $\ep$. We now add the remaining modes and verify
that the resulting chart is invariant. In estimating its
derivative we must preserve the precision of even a very
small tangent vector of the reference family. We adapt
\cite[\S\S5--6, Lemma~9.1]{Fold}, using a reflection at
entry so that we can prescribe the reference data there.

\subsection{Separation of the reference solutions}
Let $B^N$ be any reference family as in
Definition~\ref{def:initial}. The forward bounds after
\eqref{eq:extended} and the time-differentiated equation give
\begin{equation}\label{eq:Bbounds}
 \sup_t\nm{D_c B^N}_{i\to i}
    +\sup_{t\ge1/2}\nn{\partial_tB^N}h\le\EE,\qquad
 \sup_t\nn{\partial_tB^N}h\le\EE(1+J^2)
\end{equation}
for $i\in\mathcal I_h$. For the interior bound one gains
two spatial derivatives on successive intervals using
\eqref{eq:scale}. For $-1\le t<0$ we extend by
$B^N(t,c)=2B^N(0,c)-B^N(-t,c)$. This $C^1$ extension
only supplies coefficients on the negative time interval.

For every $j\ge J$ choose $\upsilon_j$ between $\omega_{j-1}$
and $\omega_j$ at distance $\ge c\ep j$ from both rate lists.
At $J$ choose also a lower such cut $\sigma$ separated from
$\upsilon_J$ by at least $c\ep J$. This is possible since
the slow gap contains a bounded number of fast rates by
the spacings. The following estimate recovers the reference
parameters from a projection at any later time.

\begin{lemma}\label{lem:cone}
For a difference $V$ of two reference solutions, or a reference
variation $V=D_c B^N[v]$, and $0\le s\le t\le\Tend$,
\begin{equation}\label{eq:cone}
 \nn{V(s)}h\le C e^{(\sigma+C)(t-s)}\nn{P(\sigma)V(t)}h .
\end{equation}
Also $\nn{V(0)}h$ bounds below a fixed multiple of the initial
parameter distance or $\nn vh$, respectively.
\end{lemma}

\begin{proof}
The slow rows below the cut at zero have the lower bound by
\eqref{eq:initial} and the mean value formula. Thus
$\nn{Q(\sigma)V}h\le L_0\nn{P(\sigma)V}h$ initially for fixed
$L_0>1$. At equality the upper derivative of
$\nn{Q(\sigma)V}h^2-L_0^2\nn{P(\sigma)V}h^2$ is at most
\[
 (-4c\ep J L_0^2+2C(L_0+L_0^2)(1+L_0))\nn{P(\sigma)V}h^2
\]
by the two energy inequalities and boundedness of the averaged
Jacobian. Since $\ep J\to\infty$, this is strictly negative
for small $\ep$ when the low norm is positive. Inside the cone the
derivative of the low norm is at least $-(\sigma+C(1+L_0))$
times that norm while positive. Thus a nonzero initial low
norm cannot reach zero and the cone inequality persists.
Integration proves \eqref{eq:cone}. The estimates apply to mild solutions by
projection or by positive-time regularity.
\end{proof}

\subsection{Prescribing one slow component at the current time}
The cut $\sigma$ will also separate the terminal conditions
for all the corrections from the part of the reference
solution needed to recover $c$. For a slow row $j\ge1$ write $s_j=(0,\unit j)$,
also using $s_j$ as its row index. Subscript $s_j$ denotes
the coefficient in these $X^h$ units.

\begin{construction}\label{con:extension}
Take $0\le\tau\le\Tobs$, $c=P_{p_N}c$ and
$x=\sum_{J\le j<N}x_j\unit j$ with $\nn{(c,x)}h\le3r$.
Starting from $B_{J-1}=B^N(\cdot,c)$, define
$B_j=B_{j-1}+Y_j$ on $[-1,\Tend]$ for $J\le j<N$.
For row $l$ of $\DD$ write $\lambda_l$ for its rate.
The conditions on the increment are
\begin{equation}\label{eq:tail}
 \begin{aligned}
 \dot Y_j&=-\DD Y_j+\FF_N(t,B_{j-1}+Y_j)-\FF_N(t,B_{j-1}),\\
 (Y_j)_{s_j}(\tau)&=x_j,\\
 (Y_j)_l(-1)&=0 &&(\lambda_l\ge\omega_j,\ l\ne s_j),\\
 (Y_j)_l(\Tend)&=0 &&(\lambda_l<\omega_j).
 \end{aligned}
\end{equation}
We use the evaluation
\begin{equation}\label{eq:chart}
 \begin{aligned}
 \Bfull_N(t,c)&=B^N(t,c)+(0,b(t)),\\
 \Psi_N(\tau,c,x)&=\Bfull_N(\tau,c)+(0,x)+\Rem_N(\tau,c,x),\\
 \Rem_N(\tau,c,x)&=\sum_{J\le j<N}\big(Y_j(\tau)-x_j s_j\big).
 \end{aligned}
\end{equation}
For $N\le J$ only the reference family is used. At finite
rank the \emph{lifted chart} on all $\xi\in W^h$ with
$\nn\xi h\le 3r$ is
\[
 \Psi_N(\tau,P_{p_N}\xi,P_N\Pi_{p_N}\xi)+(0,\Pi_N\xi).
\]
We use the lift for comparison of maps and ranges. The
manifold itself uses only the retained variables.
\end{construction}

Here $N$ counts equation modes and $J$ starts the current
data. In Construction~\ref{con:groups} the blocks $c_m$ below
$p_N=\min(N,J)$ prescribe the initial slow data in
\eqref{eq:q0} and the increments in \eqref{eq:group}.
For $J\le j<N$, $x_j$ specifies just the current $s_j$ row
of $Y_j$ in \eqref{eq:tail}. Later increments can change
earlier rows. In Step~2 of Proposition~\ref{prop:open}
we invert the slow part of \eqref{eq:chart} at entry to
match the prescribed physical field. Equation~\eqref{eq:labels}
compares the recovered initial data at different ranks.

Write $\epsilon_m^*=\EE m^{-\delta_h}\log(2m)$ for $m\ge J$.
The main estimate uses this small factor relative to the
\emph{transported} variation of the reference solution.

\begin{lemma}\label{lem:tail}
For large $B$, \eqref{eq:tail} has a unique mild solution
at each step and the sum converges forward on $[\tau,\Tend]$
for each input. For $\nn{(c,x)}h\le 3r$ the chart is $C^1$.
Let $\Rem_{N,m}$ denote the sum in \eqref{eq:chart} from
$j=m$ onward. For $i\in\mathcal I_h$,
\begin{equation}\label{eq:tailnorm}
 \begin{aligned}
 \nn{\Rem_{N,m}}i&\le\EE m^{i-h-\delta_h}\nn xh,\qquad
 \nm{D_{c,x}\Rem_{N,m}}_{i\to i}\le\epsilon_m^*,\\
 \nn{\partial_\tau\Rem_{N,m}}h&\le
     \epsilon_m^*(1+J^2\mathbf1_{\tau<1}) .
 \end{aligned}
\end{equation}
For $\tau\ge1$ we also have
\begin{equation}\label{eq:relative}
 \nn{D_c\Rem_N(\tau,c,x)v}h\le
       \epsilon_J^*\nn{D_cB^N(\tau,c)v}h .
\end{equation}
At fixed $\ep$ the lifted charts converge uniformly in $C^1$
to the PDE chart and its derivatives are uniformly continuous.
\end{lemma}

\begin{proof}
We estimate one increment and then differentiate at fixed
$t-\tau$. Although an individual increment may grow like
$e^{\omega_j(\tau-t)}$ in the past, in the derivative of
the next increment we gain the larger rate $\omega_{j+1}$.

\step{1}{A single slow mode}
For $j\ge J$ the interval of radius $c\ep j$ about $\omega_j$
contains no other slow rate and at most one fast rate, by
the gaps in the two spectra. Write $f_j$ for this exceptional
fast row if present, $O_j$ for the remaining rows off $s_j,f_j$
and the projection onto them, and $|\cdot|_i$ for scalar magnitude in order $i$.
The index of $f_j$ lies between $\sqrt\ep\,j/2$ and $j/2$.
For $l\ne s_j$ put
\[
 K_{lj}=\frac1{j+|\lambda_l-\omega_j|}
                 +j^{-a_h}\mathbf1_{l=f_j},\qquad
 P_j^Y(t)=e^{\omega_j(t-\tau)}Y_j(t).
\]
An absent $f_j$ contributes zero. The following estimates
hold for arbitrary $x_j$ and any continuous preceding path,
regardless of its past norm.
Here $D_j=q_j^{(i-h)/2}|x_j|$.
\begin{equation}\label{eq:single}
 \begin{aligned}
 \sup_t\nn{P_j^Y(t)}i &\le C D_j,\qquad
 \sup_t\nn{P_j^Y(t)-(P_j^Y(t))_{s_j}s_j}i
                      \le\EE j^{-a_h}D_j,\\
 \sup_t|(P_j^Y(t))_l|_i&\le\EE K_{lj}D_j\qquad(l\ne s_j).
 \end{aligned}
\end{equation}
In particular the first constant is independent of $\ep$.

Indeed the weighted unknown has diagonal entries
$-(\lambda_l-\omega_j)$. Its nonlinear source has the same
Lipschitz bounds as $D_{\mathbf u}\FF_N$, since the scalar rescalings
cancel in differentiation. From $s_j$ to $f_j$ use the better
bound $\EE j^{-h}$ from \eqref{eq:remote}, including for
negative $i$ by the location of $f_j$. On each of $s_j,f_j$
solve the scalar equation with its own unknown and trial
values elsewhere. In the prescribed directions of integration
the diagonal propagator has modulus at most one. The scalar
Gronwall bound for a source is $\EE$ times its integral norm.
Use the trial source on $O_j$, integrating from the appropriate
ends with combined norm at most $C/(\ep j)$ in supremum norm.
Thus the three output differences, measured by the
supremum of the order-$i$ norms on $s_j,f_j,O_j$, are
bounded by the matrix
\begin{equation}\label{eq:3blocks}
 \EE
 \begin{pmatrix}
 0&1&1\\ j^{-a_h}&0&1\\ j^{-1}&j^{-1}&j^{-1}
 \end{pmatrix}
\end{equation}
times the vector of trial differences. In a maximum norm with
weights $1,H,H^2$, $H=16\EE$, the row sums are below $1/2$
for $B$ sufficiently large. This proves unique solvability
in order $h$. Estimating the same solution in order $i$ gives
first an $\EE D_j$ bound, then $\EE D_j/j$ on $O_j$ and
$\EE j^{-a_h}D_j$ on $f_j$. Each nonexceptional row off $s_j$
costs at most $1/|\lambda_l-\omega_j|$ in its own integral.
On $s_j$ the coefficient and coupling have the further factor
$\ep$, with $\ep(\Tend+1)$ bounded. Scalar integration and
$\EE J^{-a_h}\le1$ give the constant in \eqref{eq:single}.

At the evaluation $t=\tau$ the first bound in
\eqref{eq:tailnorm} follows by Cauchy--Schwarz on the rows
other than $s_j$, using $\sum_{j\ge m}j^{-2a_h}\lesssim
m^{-2\delta_h}$. For $t\ge\tau$ the terms in rows $s_j$
are orthogonal as $j$ varies and each costs at most
$C e^{-\omega_j(t-\tau)}|x_j|$ in order $h$. Hence the forward
sum is uniform in time for every input, and adding it to
$B^N$ gives a solution by passage to the limit in the mild
equation. We will need a stronger summation estimate for the
derivatives,
\begin{equation}\label{eq:rowsum}
 \left(\sum_l\left(\sum_{\substack{j\ge m\\s_j\ne l}}
           K_{lj}\right)^2\right)^{1/2}
       \le\EE m^{-\delta_h}\log(2m).
\end{equation}
For $c$ sufficiently small the exceptional rows are distinct
by the slow gaps. Their squared contribution is bounded by
$\sum_{j\ge m} j^{-2a_h}\lesssim m^{-2\delta_h}$.
For the first term put $r_l=\sqrt{\lambda_l/(\ep\mu_1)}$.
There is bounded multiplicity per unit interval of $r_l$.
For $r_l<m/2$ the inner sum is $\le\EE/m$. Otherwise
$j<r_l/2$ and $j>2r_l$ together cost $\EE/r_l$, and in
the middle range the summand is at most
$\EE/[r_l(1+|j-r_l|)]$. Squaring the sums and adding proves
\eqref{eq:rowsum}.

\step{2}{Differentiation at fixed $t-\tau$}
We work first at finite rank. In a direction $(l_0,c',x')$
we use order $i\in\mathcal I_h$, requiring $i=h$ if
$l_0\ne0$. Define
\[
 \begin{aligned}
 \partial&=D_{\tau,c,x}[l_0,c',x']+l_0\partial_t,\qquad
 Z_j=e^{\omega_j(t-\tau)}\partial Y_j,\\
 L_k&=|l_0|+\nn{x'}i+
     \sup_t e^{-\upsilon_{k+1}(\tau-t)_+}\nn{\partial B_k(t)}i .
 \end{aligned}
\]
At $t=\tau$, $Z_j$ is the derivative of the evaluation.
Locally writing $B=B_{j-1}$ and $F=\FF_N$, the equation for $Z_j$ has
diagonal $-\DD+\omega_j$ and coefficient $F_{\mathbf u}(t,B+Y_j)$.
The additional source, with $F_t$ denoting the partial time
derivative at fixed field, is
\begin{equation}\label{eq:source}
 S=e^{\omega_j(t-\tau)}
 \left\{(F_{\mathbf u}(t,B+Y_j)-F_{\mathbf u}(t,B))\partial B+
             (F_t(t,B+Y_j)-F_t(t,B))l_0\right\}.
\end{equation}
The datum on row $s_j$ is $x'_j$. At a fixed boundary time
$t_e=-1$ or $\Tend$ the prescribed zero components have
derivative data equal to the corresponding components of
\[
 l_0 e^{\omega_j(t_e-\tau)}
             (F(t_e,B+Y_j)-F(t_e,B)).
\]
The diagonal term there vanishes in those components. These
formulas follow by differentiating the contraction with fixed
time interval and the moving endpoint in the scalar integral
at $s_j$. In particular no time derivative of the reference
family beyond the first is used.

With $L=L_{j-1}$ and $d_j^-=|l_0|e^{-\omega_j(1+\tau)}$,
\begin{equation}\label{eq:shiftcost}
 \nn Si\le C L
 \begin{cases}
 e^{-(\omega_j-\upsilon_j)(\tau-t)},&t\le\tau,\\
 |x_j|,&t\ge\tau.
 \end{cases}
\end{equation}
Before $\tau$ use separate bounds on the two Jacobians.
After $\tau$ use the mean value formula with $\partial B$ in
order $i$ and $P_j^Y$ in order $h$. By \eqref{eq:remote} on
the component in $s_j$ and \eqref{eq:single} on its
complement, the future bound on $f_j$ improves to
$\EE L |x_j|j^{-a_h}$. All slow estimates gain $\ep$.
The initial and terminal boundary norms are bounded by $Cd_j^-$
and $C|l_0||x_j|$, with the latter improving by a factor
$\EE j^{-a_h}$ at $f_j$. For the initial bound we used
boundedness of $F$ even for large past arguments.

Write $H_O$ for diagonal propagation of the boundary data on
$O_j$, and $A_Z=\sup_t\nn{Z_j}i$. Then
\begin{equation}\label{eq:edge}
 \begin{aligned}
 \nn{H_O(t)}i&\le C d_j^- e^{-c\ep j(t+1)}
          +C|l_0| |x_j|e^{-c\ep j(\Tend-t)},\\
 \sup_t\nn{O_jZ_j-H_O}i&\le(\EE/j)(A_Z+L).
 \end{aligned}
\end{equation}
On individual rows $\EE K_{lj}$ replaces $\EE/j$ in the
second bound. For the two suprema $a_s,a_f$ of the scalar
components of $Z_j$ in order $i$, the integral of the past source in \eqref{eq:shiftcost}
costs at most $\EE L/j$. Scalar integration gives
\begin{align*}
 a_f&\le\EE\left(d_j^-+j^{-a_h}(a_s+L)+
                      \int\nn{O_j Z_j}i\dd t\right),\\
 a_s&\le C\big(q_j^{(i-h)/2}|x'_j|+|x_j|L+a_f\big)
                 +\EE L/j+C\ep\int\nn{O_jZ_j}i\dd t .
\end{align*}
The constant multiplying $|x_j|L$ is independent of $\ep$
because the slow source has the factor $\ep$.
From \eqref{eq:edge} the integral of $\nn{H_O}i$ is at most
$\EE(d_j^-+|l_0||x_j|)/j$. Substitution and absorption give
$A_Z\le\EE L$, then $\int\nn{O_j Z_j}i\dd t\le\EE L/j$.
Consequently
\begin{equation}\label{eq:jetrows}
 \begin{aligned}
 a_s&\le C(q_j^{(i-h)/2}|x'_j|+|x_j|L)
                 +\EE(j^{-a_h}L+d_j^-),\\
 \sup_t|(Z_j-H_O)_l|_i&\le\EE K_{lj}L+
                         \EE\mathbf1_{l=f_j}d_j^-
                  \qquad (l\ne s_j).
 \end{aligned}
\end{equation}

In recovering $e^{-\upsilon_{k+1}(\tau-t)_+}\partial Y_j$ for
$k\ge j$ the additional factor on $Z_j$ is
\[
 e^{-(\upsilon_{k+1}-\omega_j)(\tau-t)_+-\omega_j(t-\tau)_+}\le1 .
\]
Thus the terminal part in \eqref{eq:edge} costs at most
$C |l_0||x_j| e^{-c\ep j(\Tend-\Tobs)}$.

The initial part is bounded by $Cd_j^-$. Both bounds have
exponentially summable tails since $\Tend-\Tobs=b_0/(2\ep)$.

\step{3}{Summation and relative error}
Let $L_k^*=\max_{J-1\le l\le k}L_l$. The $s_j$ rows in
\eqref{eq:jetrows} are orthogonal. Summing the other rows by
\eqref{eq:rowsum} gives
\[
 L_k^*\le C L_{J-1}+\epsilon_J^*L_k^*
       +C\left(\sum_{j=J}^k |x_j|^2(L_{j-1}^*)^2\right)^{1/2}.
\]
Absorbing the middle term, squaring and iterating gives
$(L_k^*)^2\le C L_{J-1}^2\exp(C\nn xh^2)$, with $C$
independent of $\ep$. For unit directions, \eqref{eq:Bbounds}
gives $L_{J-1}\le\EE$ when $l_0=0$ or $\tau\ge1$, since
$J^2 e^{-\upsilon_J/2}\le1$. Otherwise $L_{J-1}\le\EE(1+J^2)$.
At $t=\tau$ the $s_j$ derivative is exactly $x'_j$ and
is subtracted in $\Rem_{N,m}$. This proves \eqref{eq:tailnorm}.

For \eqref{eq:relative} take $(l_0,c',x')=(0,v,0)$ and
$A_0=\nn{D_c B^N(\tau,c)v}h$. For $0\le t\le\tau$,
\eqref{eq:cone} gives
\[
 \nn{\partial B_{J-1}(t)}h\le
     C e^{(\sigma+C)(\tau-t)}A_0.
\]
On $[-1,0]$ reflection and bounded evolution up to time
one give the same estimate with a larger $C$. For $t\ge\tau$
use the forward bound. Thus $L_{J-1}\le\EE A_0$ since
$\upsilon_J-\sigma\ge c\ep J$. Repeating the summation gives
\eqref{eq:relative} without any loss from dividing by the
size of a reference column.

\step{4}{Infinite rank}
For a fixed finite number of steps the parameters on closed
balls belong to compact finite-dimensional sets. Given the
infinite-rank solution at one step, insert its projections in
the finite equations. By continuity of the contraction the
tails of the solution and its sources tend uniformly to zero
on this compact set. The scalar Gronwall estimates and
\eqref{eq:3blocks} give convergence of the full step.
Starting with the $C^1$ convergence of the reference families,
we solve also the shifted linear equations successively with
\eqref{eq:source} and the indicated boundary data at infinite
rank. Here the quantity $\partial B_{j-1}$ is defined recursively as
$\partial B^N+\sum_{J\le l<j}e^{-\omega_l(t-\tau)} Z_l$.
The same contraction gives continuous solutions. Projecting
them into the finite equations gives convergence of
the derivatives, since for fixed $j,\ep$ all exponential factors
are bounded and the directions involved at finitely many steps
have a compact unit sphere. Thus we obtain the derivatives of
the evaluation without differentiating an infinite sum of paths
in the past. Uniform summation by \eqref{eq:tailnorm}, after
adjoining the missing slow identity, gives the claimed $C^1$
convergence. The limiting derivatives are uniformly continuous
as uniform limits of functions of finitely many coordinates
on the bounded domains. The weak estimates pass first on strong
directions, then by density.

\end{proof}

\subsection{Embedding and invariance}
In comparing the differentials of the lifted charts at
different ranks we use the common space $\R\times W^h$,
with $\xi=(l,v+y)$, $v=P_{p_N}(v+y)$, $y=\Pi_{p_N}y$.
Write $D_N$ for the lifted differential, and
\begin{equation}\label{eq:D0}
 D_N^0(\tau,c)\xi=l\,\partial_t\Bfull_N(\tau,c)+
                  D_cB^N(\tau,c)v+(0,y),\quad y=\Pi_{p_N}y .
\end{equation}
This is the differential before the high corrections. If
$W=D_N^0\xi$, its slow mean gives $|l|\le\nn Wh/\ep$.
For $N>J$ we have $P(\sigma)(0,y)=0$, so we may apply
\eqref{eq:cone} at $s=t$ after subtracting the time column.
For $N\le J$ the summand $(0,y)$ is already orthogonal to the
other columns. In both cases \eqref{eq:Bbounds} gives, for
$\tau\ge1$,
\begin{equation*}\tag{9.14a}\label{eq:components}
 |l|+\nn{D_cB^N v}h+\nn yh\le\EE\nn Wh .
\end{equation*}
Thus for the lifted differential $D_N$ of \eqref{eq:chart},
Lemma~\ref{lem:tail} gives
\begin{equation}\label{eq:tailrel}
 \nn{(D_N-D_N^0)\xi}h\le\epsilon_J^*\nn{D_N^0\xi}h
 \qquad(\tau\ge1).
\end{equation}
Here and below products by fixed powers of $\EE$ are included
in $\epsilon_J^*$ by increasing its exponential constant.
In particular, \eqref{eq:tailrel} is unaffected by common
rescalings of the input columns.

The use of all slow modes in the chart allows the initial
graph to cover a fixed ball independently of $J$.

\begin{prop}\label{prop:open}
For any reference family and sufficiently large $B$ in
\eqref{eq:switch}, \eqref{eq:chart} gives a selection with
normalized entrances. Under \eqref{eq:prepB} these
entrances satisfy \eqref{eq:prepared}. At fixed small $\ep$ we have
the two convergences of Theorem~\ref{thm:C}, as well as
uniform operator convergence of the lifted differentials
at the hits with a common positive lower bound.
\end{prop}

\begin{proof}
Use $0\le\tau<\Tobs$ and $\nn{(c,x)}h<2r$, retaining
the relatively open part where the cutoffs in
\eqref{eq:extended} agree with the identity on a neighbourhood
of the current fields. This includes the passage through $\rho$. We check the embedding on the full parameter
domain before imposing this last restriction.

We first recover the parameters from a chart value, then
check the entrance, propagation and convergence.

\step{1}{Recovery}
At fixed $\tau$ evolve any two chart points to $\Tend$
by \eqref{eq:extended}. There the $P(\sigma)$ projections
in $(u,z)$ agree with the projections of the respective
reference solutions by \eqref{eq:tail} and forward convergence.
Thus the forward Lipschitz bound and \eqref{eq:cone} control
$\nn{c-c'}h$ by a fixed-$\ep$ multiple of the distance of the
chart points. Projecting their slow components to $\Pi_J$
then controls $\nn{x-x'}h$, since
$\nm{D_x\Rem_N}_{h\to h}<1/2$. For unequal times first
recover $\tau$ from the slow mean, using the time derivative
bound at fixed $\ep$ to reduce to equal times. These estimates
hold uniformly in $N$ and pass to the lifted charts by
orthogonality of missing slow modes. The lower Lipschitz
bound implies a lower bound on the differential and hence
closed complemented range. After projection onto this range,
the inverse function theorem gives a local graph in the
subspace topology. At $\tau=0$ we use a $C^1$ extension by
reflection in the value there.

\step{2}{Entrance}
In the unlifted chart write $\xi=c+x\in P_NW^h$,
$\Phi(\tau,\xi)=\Psi_N(\tau,c,x)$ and let $Z(\xi)$ be
the slow fluctuation of $\Phi(0,\xi)$. We have
$DZ=\id+o(1)$ in each order of
$\mathcal I_h$ by \eqref{eq:initial} and \eqref{eq:tailnorm}.
The map $Z$ fixes zero and has a unique inverse on $B_N(r)$ by
contraction, with bounded inverse derivative in all three
orders. For $w=Z(\xi)$ in this ball,
$\Phi(0,\xi)=(H_N(w),b_0+w)$ defines the entrance.
Since $b\circ\Phi=b_0-\ep\tau$, its level $b=b_0$ is
precisely the local boundary. On the extended chart at entry,
\[
 db\,D\Phi(0,\xi)[l,\eta]=-\ep l,\qquad
 D\Phi(0,\xi)[0,\eta]=(DH_N(w)DZ(\xi)\eta,DZ(\xi)\eta).
\]
Thus \eqref{eq:entrytangent} holds since $DZ(\xi)$ maps
onto $P_NW^h$, also for $N=\infty$.

The entrance is normalized. Indeed it has
\eqref{eq:weak} by these estimates, and the reference and all
linearized increments preserve individual frequencies at
zero input. For preparation use
\[
 \nn{DU_N(v)p}h+\nn{D^2 U_N(v)[p,q]}h
       \lesssim\nn p{h-1}(1+\nn qh)
\]
from \eqref{eq:elliptic} and \eqref{eq:scale}. Adding $x$ to
the slow argument in \eqref{eq:prepB} costs $C/J$ even for
first derivatives since $\Pi_J x=x$. The remainder costs
$\epsilon_J^*$. Composition with the inverse gives
\eqref{eq:prepared}.

\step{3}{Propagation}
For $\tau'\ge\tau$ up to $\Tobs$ take
$x_j(\tau')=(Y_j(\tau'))_{s_j}$ as data at $\tau'$.
For each finite sequence of steps, induction and uniqueness
in \eqref{eq:tail} give the same difference paths with these
new data. We can therefore estimate each new coefficient
before summing. At the new evaluation
$\nn{Y_j(\tau')}h\le C|x_j(\tau')|$ by \eqref{eq:single}.
The slow equation gives
\begin{equation}\label{eq:propagate}
 |x'_j+\omega_j x_j|\le C\ep |x_j|,\qquad
 |x_j(\tau')|\le e^{-\omega_j(\tau'-\tau)/2}|x_j(\tau)|.
\end{equation}
Thus $x(\tau')$ is continuous in $W^h$ by dominated convergence
and the parameter ball is preserved with $c$ fixed.
Summation gives precisely the evolved point
$\Psi_N(\tau',c,x(\tau'))$. This proves local forward
invariance in the open region of the original equations.
All entrance trajectories in Step~2 stay there through exit
by Proposition~\ref{prop:pass}. For $g=0$ the coordinate law
is exactly $x'_j=-\omega_j x_j$.

\step{4}{Convergence for fixed $\ep$}
By Lemma~\ref{lem:tail} the lifted charts converge uniformly
in $C^1$. Their slow maps at entry have uniformly convergent
inverses and derivatives on the physical ball by the uniform
inverse bound and uniform continuity of the limiting derivative.
The finite inverse on the lifted space acts on $P_Nw$ by
the inverse from Step~2 and leaves $\Pi_Nw$ unchanged.
The fast entrance maps therefore converge in $C^1_h$ after
precomposition with $P_N$. At the prescribed hits the
actual fields and times converge uniformly for $w,P_Nw$ by
\eqref{eq:compare} and the equal-mean estimate in order $h-1$,
followed by interpolation with the uniform interior bounds.
Hence the corresponding coordinates converge in order $h$ by
Step~1 and uniform convergence of the lifted charts, extending
the finite coordinates by zero. Uniform continuity now gives
operator norm convergence of the lifted differentials. The
common lower bound implies convergence of the ranges in gap
by testing unit vectors in each range.
\end{proof}

\section{Resolving tangent spaces and inverse differentials}\label{sec:comparison}
To complete Theorem~\ref{thm:C} we must compare derivatives
at their actual observation times. A column corresponding to
an initial slow mode $j$ can have size comparable to
$e^{-\omega_j T_N}$. Estimating the whole matrix first
and then dividing by the smallest such factor would give
a loss of order $e^{c J^2}$. We estimate the columns
after rescaling, exploiting their terminal conditions.

\subsection{Two inverse differentials}
Let $D$ be a chart differential before substitution of the
observation time, with the missing slow identity adjoined as
in Construction~\ref{con:extension}. We compare inverses on
the range, extended by zero on its orthogonal complement,
at each pair of actual hits as in \eqref{eq:gap}. The domain
of $D$ is $\R\times W^h$, with the Hilbert product norm.
We use
\begin{equation}\label{eq:inverse}
 D^\dagger=(D^*D)^{-1}D^*,\qquad
 \rel(A,B)=\frac{\nm{A-B}}{\max(\nm A,\nm B)} .
\end{equation}
The mixed coordinates of \eqref{eq:chart} give the differential
$D_N$. Alternatively, the time and current slow fluctuation
$(t,z)$ are coordinates wherever $\pi_s|_E$ is an isomorphism,
where $\pi_s(u,v)=(\av v,Qv)$ and $E$ is the augmented tangent.
In these coordinates
\begin{equation}\label{eq:current}
 D^\dagger=\diag(-1/\ep,\id)\pi_s\PP_E .
\end{equation}
Thus the absolute error is at most the gap divided by $\ep$.
Lifting slow data into $E$ uses the opposite map. In fact
\eqref{eq:puremean} gives $\nm{(\pi_s|_E)^{-1}}\ge e^{c_*/\ep}$
for the PDE wherever this inverse exists at those inputs.

At the inputs and ranks in the proof of Theorem~\ref{thm:A},
whenever both current inverse differentials exist, their
relative error tends to one.
Indeed $\nm{\PP_E\eB}$ tends to one for the PDE and to zero
for the finite rank. The norm of the time row of
\eqref{eq:current} is $\nm{\PP_E\eB}/\ep$, and the other
block has norm at most one.

Under the hypothesis of Theorem~\ref{thm:fixed}, suppose
current coordinates exist at all reached PDE observations.
At fixed $\ep$, $\ang_N\to0$ is then equivalent to uniform
relative convergence in \eqref{eq:current}, including existence
at all sufficiently large finite ranks. Indeed the PDE planes
form a compact family by \eqref{eq:weakseq}, smoothing and
continuity of the tangent. Hence the inverses of $\pi_s|_E$
are uniformly bounded. Gap convergence gives the finite
isomorphisms by perturbation, and \eqref{eq:current} gives
inverse convergence. Conversely, relative convergence gives
absolute convergence since the norms are at most $1/\ep$.
Writing $E,F$ for the PDE and finite planes, we obtain
$\nm{\PP_E(\id-\PP_F)}=o(1)$ by applying $(\pi_s|_E)^{-1}$.
Thus $\PP_F|_E$ is bounded below by $1-o(1)$. It is onto,
since $(\pi_s|_F)\PP_F|_E$ differs from $\pi_s|_E$ by finite
rank. Indeed the omitted slow components are preserved.
Lifting unit vectors of $F$ by this uniformly bounded inverse
gives the opposite one-sided gap bound.

We will also use a relative comparison on input vectors.
For two operators bounded below on the same space, if
$\nn{(D'-D)v}h\le\eta\nn{Dv}h$ for all $v$, with $\eta<1/2$, then
\begin{equation}\label{eq:pseudo}
 \gap(\ran D',\ran D)+\rel((D')^\dagger,D^\dagger)
                   \le C\eta .
\end{equation}
Indeed the two one-sided gaps are at most $\eta$ and
$\eta/(1-\eta)$. The identity
\[
 D^\dagger-(D')^\dagger
   = D^\dagger(\id-D'(D')^\dagger)
         +D^\dagger(D'-D)(D')^\dagger
\]
gives the second bound since
$D^\dagger=D^\dagger\PP_{\ran D}$ and
$\nm{(D'-D)(D')^\dagger}\le\eta/(1-\eta)$.
In particular the mixed inverse errors tend to zero, even
absolutely, for fixed $\ep$ by Proposition~\ref{prop:open}.

We will prove the following additional assertion with
Theorem~\ref{thm:C}. It distinguishes resolution of the
plane from recovery of all the initial coordinates below $J$.

\begin{prop}\label{prop:mixed}
For Construction~\ref{con:groups} with \eqref{eq:chart},
one can take $D<B$ in Theorem~\ref{thm:C} and
\begin{equation}\label{eq:mixed}
 \rel(D_N^\dagger,D_\infty^\dagger)=\mathbf1_{N<J}+o(1)
\end{equation}
uniformly in $N$, input and observation as $\ep\downarrow0$.
\end{prop}

\subsection{A lower bound from the adjoint equation}\label{sec:dual}
For the reference family in Construction~\ref{con:groups},
let $V_m(t)=D_{c_m}B^N(t,c)$. For $m\ge1$ it satisfies
\begin{equation}\label{eq:tri}
 P(\vartheta_{m-1})V_m(\Tend)=0 .
\end{equation}
Indeed at its own step the preceding path is independent of
$c_m$, and every later difference vanishes on these rows at
$\Tend$. Put
\begin{equation}\label{eq:scaled}
 C_m(t)=e^{\sigma_m t} V_m(t),\qquad
 C(t)v=\sum_m C_m(t)v_m .
\end{equation}
Here the sum includes group zero if present. This rescaling
is only for estimating the original differential.

\begin{lemma}\label{lem:dual}
For $0\le t\le\Tend$,
\begin{equation}\label{eq:boundsdual}
 \sup_m\nm{C_m(t)}_{h\to h}\le\EE,\qquad
 \nn{C(t)v}h\ge\EE^{-1}\nn vh .
\end{equation}
For $1\le t\le\Tobs$ replacing $D_cB^N$ in \eqref{eq:D0}
by $C(t)$ gives a differential bounded below by $\EE^{-1}$
in the full product norm. These lower bounds do not depend on
the number of groups.
\end{lemma}

\begin{proof}
For $m\ge1$, integrate $V_m$ with weight
$e^{\vartheta_{m-1}t}$ and the data in \eqref{eq:tri} and
$P_+V_m(0)$. The same contraction as for \eqref{eq:group}
bounds this solution uniformly using \eqref{eq:initial}.
Since $0<\sigma_m-\vartheta_{m-1}<\mu_1$, the first bound follows.
For $m=0$ use the forward estimate.

For the lower bound, write $A(t)=D_{\mathbf u}\FF_N(t,B^N(t,c))$
and solve in the order-$h$ inner product the adjoint problem
\begin{equation}\label{eq:dual}
 \begin{gathered}
 \dot W_l=\DD W_l-A(t)^*W_l,\qquad
 P(\vartheta_l)W_l(0)u_l=(0,u_l),\\
 Q(\vartheta_l)W_l(\Tend)u_l=0,\qquad
                 u_l\ \text{in slow group } I_l .
 \end{gathered}
\end{equation}
The unknown $W_l$ is an operator on the group. In the weight
$e^{-\vartheta_l t}$ the fast and slow norms $X,Z$ for a unit
input satisfy
\[
 X\le C\delta X+C\ep Z,\qquad
 Z\le1+(C/d_l)(X+\ep Z),
\]
where $\delta$ is the fast self-interaction bound. These
inequalities for the integral operators also prove solvability.
After inversion of the fast part the remaining cost in the
slow equation is $O(\ep/d_l)=O(\sqrt\ep)$. Hence $X\le C\ep$,
$Z\le C$. Both reaction sources in the weighted adjoint
problem are now $O(\ep)$.

We group \emph{all} rows by the intervals of \eqref{eq:cuts},
including the fast mean in interval zero. Let $\mathcal Q_m$
project to the rows in interval $m$. Subtract the free diagonal
solution $W_l^0(t)u_l=(0,e^{-\ep t\Delta}u_l)$.
Integration on each interval gives
\begin{equation}\label{eq:dual_kernel}
 \nm{\mathcal Q_m e^{-\vartheta_l t}(W_l-W_l^0)(t)}_{h\to h}
  \le\frac{C\ep}{d_l+(|l-m|-1)_+}.
\end{equation}
Indeed all rows on either side of the cut have the same
integration direction there, with gap bounded below by a
constant times the denominator. The row and column sums of
this scalar bound are $O(\sqrt\ep)$ over nonempty intervals.
For neighbouring terms use $d_l\gtrsim\sqrt\ep$. At
distance comparable to $D=2^p\ge2$ use
$C\ep(1+\sqrt{D/\ep})/D$ by the count after \eqref{eq:cuts},
and sum over $p$. The Schur bound on block operators gives
\begin{equation}\label{eq:dualnorm}
 \nm{W(0)-\iota}\lesssim\sqrt\ep,\qquad
 \nm{\widetilde W(t)}\le\EE,\qquad
 \widetilde W_l(t)=e^{-\sigma_l t}W_l(t),
\end{equation}
where $W,\widetilde W$ act by summing their group columns and
$\iota v=(0,v)$. We used
$|\vartheta_l-\sigma_l|\le\mu_1$ for the second bound.

The pairing $W_l(t)^* V_m(t)$ is conserved, by
\eqref{eq:dual} or by finite approximation in the mixed
integrals. It is zero for $l<m$ by the terminal data.
The matrix $A_0=W(0)^*D_cB^N(0,c)$ satisfies
$\nm{A_0-\id}=o(1)$ by \eqref{eq:dualnorm} and
\eqref{eq:initial}. Hence
\begin{equation}\label{eq:gram}
 \big(\widetilde W(t)^* C(t)\big)_{lm}
     =e^{-|\sigma_l-\sigma_m|t}(A_0)_{lm}.
\end{equation}
The scalar multipliers are a Gram matrix of unit vectors,
for example of $\sqrt2 e^{-(x-\sigma_l t)}\mathbf1_{x\ge\sigma_l t}$
in $L^2(\R)$. Entrywise multiplication by this matrix contracts
the operator norm, since it is compression of the tensor product
with the identity by the isometry tensoring each group with its
unit vector. It fixes the identity matrix. Thus
$\nm{\widetilde W^*C-\id}=o(1)$, proving the second bound of
\eqref{eq:boundsdual}. To include time and the slow tail,
apply \eqref{eq:components} with $v_m$ replaced by
$e^{\sigma_m t}v_m$ in \eqref{eq:D0}. The resulting middle
term is $\nn{C(t)v}h$, which controls $\EE^{-1}\nn vh$ by
\eqref{eq:boundsdual}.
\end{proof}

\subsection{Rank comparison at common time}
We use the negative order $-s_0$ to estimate the hit times,
and the strong order to compare the tangent vectors. Recall
that $\poly$ denotes a bound $C\ep^{-C}$ independent of rank.
For finite $N$ let $n=p_N$ and write $B^{\infty,n}$
for $B^\infty$ restricted to $c=P_nc$. All later groups have
zero increments, so the two families $B^N,B^{\infty,n}$
use the same groups. Use superscripts $N$ and $\infty,n$
also on their scaled columns in \eqref{eq:scaled}.

\begin{lemma}\label{lem:columncompare}
Let $N\ge\ep^{-3}$. At common times on $[0,\Tend]$ and
$i=h,-s_0$ we have
\begin{align}
 \nn{B^N(t,c)-B^{\infty,n}(t,c')}i
 &\le\poly(\nn{c-c'}i+N^{i-h-1}),\label{eq:Bcompare}\\
 \nm{C_m^N(t,c)-C_m^{\infty,n}(t,c')}_{h\to h}
 &\le\EE(N^{-1/2}+\nn{c-c'}h).\label{eq:Ccompare}
\end{align}
The second bound holds also with the columns scaled by
$e^{\omega_j t}$ in place of $e^{\sigma_m t}$. On $[1,\Tobs]$
each column scaled either way is $1/2$-H\"older in time
with constant $\EE(1+j)^p$ for a fixed $p$.
\end{lemma}

\begin{proof}
For fixed inputs use the interpolation \eqref{eq:interp}
throughout Construction~\ref{con:groups}. In \eqref{eq:q0}
the $\lambda$ derivative costs $C N^{i-h-2}$ by inversion
in \eqref{eq:elliptic} with source $\Pi_N f$.
Let $L$ be the largest order-$i$ norm of
the $\lambda$ derivative at entry over the partial constructions.
Along any preceding solution $B_-$ the forward variation is
bounded by
\[
 C e^{\eta_m t}(L+\poly N^{i-h-2}).
\]
In fact the explicit source $\Pi_N\FF$ has heat integral
$O(N^{i-h-2})$ by \eqref{eq:heatgain}. Subtract this integral
from the variation and use Lemma~\ref{lem:forward} and its
extension after \eqref{eq:extended} on the remaining equation
with the extra source given by the coefficient times this
integral. This gives a polynomial bound times $N^{i-h-2}$.
For the initial-data response use \eqref{eq:spare}.

Let $j(m)=\max I_m$ in an occupied group $m\ge1$.
In its difference problem the extra source
$\Pi_N(\FF(B_-+Y_m)-\FF(B_-))$ has integrated norm in
weight $l=2$ of \eqref{eq:groupweight} bounded by
\begin{equation}\label{eq:rankone}
 C\frac{N^{i-h}\nn{c_m}h}{N^2-j(m)^2}.
\end{equation}
Indeed each omitted rate exceeds the weight, which is below
$\omega_{j(m)}$. The cost of a slow integral includes $\ep$.
The estimate on the source uses the order-$h$ bound on $Y_m$
and projection of the output. Linear response to this term
costs the same order. For the source from the preceding path
use \eqref{eq:gbdiff}--\eqref{eq:gincr} with $\delta c_m=0$
and $L+\poly N^{i-h-2}$ in place of $L$. Since the $j(m)$
are distinct,
\[
 \sum_m(N^2-j(m)^2)^{-2}\le N^{-2}\sum_{l\ge1}l^{-2}.
\]
Consequently
\[
 L\le C N^{i-h-2}+o(1)(L+\poly N^{i-h-2})+C N^{i-h-1}.
\]
Integrating and using the input derivative bound in
Lemma~\ref{lem:sumgroup} gives \eqref{eq:Bcompare} at zero.
The forward estimate gives it at all times. At zero,
first differences on scale $N^{-1/2}$ and the bounded second
derivatives of that lemma give
\[
 \nm{D_c B^N(0,c)-D_c B^{\infty,n}(0,c')}_{h\to h}
      \le\poly(N^{-1/2}+\nn{c-c'}h).
\]
For group zero this estimate propagates with polynomial
losses by \eqref{eq:Bcompare} on the coefficients and
\eqref{eq:heatgain} on omitted terms.
For $m\ge1$ compare the two linear problems with terminal
data \eqref{eq:tri} in weight $\vartheta_{m-1}$. The high initial
data have the bound just obtained. The coefficient difference
costs $C\nn{B^N-B^{\infty,n}}h$ on the bounded weighted
solution, and the omitted terms cost $C/(N^2-j(m)^2)$ as
in \eqref{eq:rankone}. The contraction and the change of
weight by at most $2\mu_1$ give \eqref{eq:Ccompare},
including the stated alternative scaling.

For the time estimate the scaled column solves the
variational equation with the extra scalar coefficient
$\sigma_m$ or $\omega_j$, of order $1+j^2$. On a preceding
interval of length $1/2$ use \eqref{eq:boundsdual} and the
ordinary heat integral to gain one derivative at cost
$\EE(1+j)^p$. The heat increment from $X^{h+1}$ to $X^h$
costs $C|t-t'|^{1/2}$ by its multipliers. The integrated
source on the short time interval costs
$\EE(1+j)^p|t-t'|$. This proves the time estimate.
\end{proof}

\subsection{Matching at fixed physical input}
Write $c^N,x_N(0)$ for the inverse entrance coordinates
at $P_Nw$ and $c^\infty,x_\infty(0)$ for those at $w$.
For $n=\min(N,J)$ we have $P_nP_Nw=P_nw$. The earlier
rows in \eqref{eq:group} and \eqref{eq:tail} can receive
different contributions at the two ranks, so $c^N$ need
not equal $P_n c^\infty$. We estimate this difference also
in a weak norm to compare the hit times. Matching all omitted
data in the strong norm at entry would be impossible on the
fixed ball.

\begin{lemma}\label{lem:times}
Let $n=\min(N,J)\ge\ep^{-3}$.
For $i=h,-s_0$ and at all the observations we have
\begin{align}
 \nn{c^N-P_n c^\infty}i&\le \poly n^{i-h-1}\log(2n),
                                    \label{eq:labels}\\
 |T_N-T_\infty|&\le \poly n^{-1-h-s_0}\log(2n).
                                    \label{eq:timecompare}
\end{align}
The velocities $\partial_t\Bfull_N,\partial_t\Bfull_\infty$
of the reference families at their respective parameters and
observation times differ by at most
$\poly(n^{-1}\log(2n))^{1/2}$ in order $h$.
\end{lemma}

\begin{proof}
Every group containing some $j\ge n$ is a singleton by the
slow gaps. In the PDE construction the additions to the slow
rows below $n$ come from these groups for $j<J$ and from
\eqref{eq:tail} for $j\ge J$. At finite rank there can also
be additions of the latter kind if $n=J$. In either case
write $v_j$ for the coefficient along $\unit j$ of the
corresponding chart input $c^\infty$, $x_\infty(0)$ or $x_N(0)$.
For $\ell<n$ the contribution to slow row $\ell$ at zero
in order-$i$ units is bounded by
\begin{equation}\label{eq:schur}
 \frac{C j^{i-h}|v_j|}{j^2-\ell^2}.
\end{equation}
Indeed in \eqref{eq:group} use the weighted order-$i$
estimate $C j^{i-h}|v_j|$ from the contraction for one
group. Its weight differs from $\omega_j$ by at most $2\mu_1$,
and the slow gap to $\omega_\ell$ is at least $c\ep j$,
which dominates one for $j\ge\ep^{-3}$.
For \eqref{eq:tail} use \eqref{eq:single} at $\tau=0$ in
weight $\omega_j$. Backward integration with the factor
$\ep$ gives \eqref{eq:schur}. Both row and column sums of
$(j^2-\ell^2)^{-1}$ on $\ell<n\le j$ are at most
$C\log(2n)/n$. For $j\le2n$ use $1/(n(j-\ell))$ and
on the rest use $C/j^2$. Thus the projected additions have
order-$i$ norm at most $C n^{i-h-1}\log(2n)$ by the Schur
bound. The two projected physical slow inputs agree. In
particular, writing $S_N(c)=(B^N)^z(0,c)$ and similarly
for $S_{\infty,n}$, we have
\[
 \nn{S_N(c^N)-S_{\infty,n}(P_nc^\infty)}i
           \le C n^{i-h-1}\log(2n).
\]
By \eqref{eq:Bcompare} at common data we may replace
$S_{\infty,n}$ by $S_N$ at polynomial cost. Since
$DS_N=\id+o(1)$ by \eqref{eq:initial}, this gives \eqref{eq:labels}.

At positive slow ages bounded away from zero all differences
added from $j\ge n$ are $O(e^{-c n^2})$ in order $h$.
For the grouped differences this follows from their weights
and Cauchy--Schwarz. For the others use \eqref{eq:propagate}
and \eqref{eq:tailnorm}. In particular, by
\eqref{eq:Bcompare} and \eqref{eq:labels} in order $-s_0$
the means at the earlier hit differ by at most
$\poly n^{-1-h-s_0}\log(2n)+O(e^{-cn^2})$.
The lower speed $c\ep$ gives \eqref{eq:timecompare}.
Using order $h$ in the same estimates, the reference solutions
at the two times differ by at most $\poly n^{-1}\log(2n)$.
They remain within the enlarged passage at these times,
since the actual orbits through exit differ from their
reference solutions at positive slow ages by $O(e^{-cJ^2})$
when there are additional coordinates. Interpolation with
the interior bounds of order $h+4$ and the equations give
the asserted velocity bound. The omitted reaction at these
ages costs $C N^{-2}$ in order $h$.
\end{proof}

\subsection{The high columns as an operator}
Write $\widehat c^N_j$ for the coefficient of $c^N$ along
$\unit j$. For $1\le j<p_N$ put
\[
 A_j^N(t)=e^{\omega_jt}\partial_j B^N(t,c^N),\qquad
 d_j^N(t)=\exp\left(\ep\int_0^t
   \av{g_v((B^N)^u,b+(B^N)^z,\ep)e_j^2}\dd l\right).
\]
Here $\partial_j$ is differentiation along $\unit j$, and the
integrand is evaluated at $l$. We only need $d_j^N$ through
the actual observations, where the cutoffs on the reference
solution are inactive by Lemma~\ref{lem:times} and its proof. These factors are bounded above and
away from zero. They give a diagonal approximation in the
high columns. The bound for a single exceptional fast row per
input will only be $O(\EE j^{-\delta_h})$. Since
$\delta_h\le1/2$, we will use orthogonality across those rows.

\begin{lemma}\label{lem:axis}
For $m_0\ge\ep^{-3}$ and at the observation times $t=T_N$,
\begin{equation}\label{eq:axis}
 \left\|\sum_{m_0\le j<p_N}
        (A_j^N(t)-d_j^N(t)s_j)v_j\right\|_h
 \le\EE m_0^{-\delta_h}
                 \left(\sum_{m_0\le j<p_N}|v_j|^2\right)^{1/2}.
\end{equation}
For $n=\min(N,J)\ge\ep^{-3}$ the corresponding factors satisfy
\begin{equation}\label{eq:axisfactor}
 \sup_{1\le j<n}|d_j^N(T_N)-d_j^\infty(T_\infty)|
       \le\poly n^{-1}\log(2n).
\end{equation}
\end{lemma}

\begin{proof}
Fix $j\ge m_0$ and write $m$ for its singleton group.
By \eqref{eq:boundsdual}, $\sup_t\nn{A_j^N(t)}h\le\EE$.
On rows above $\vartheta_{m-1}$ the initial data differ from
$s_j$ by at most $C j^{-\delta_h}$. Indeed at its own step
these are the prescribed data. Each later step $l>j$ contributes,
by \eqref{eq:gincr}, at most
$C(l^{-a_h}+l^{-1})|\widehat c^N_l|$ on all rows. If $m(l)$ is the group containing $l$, the
bound on $b_{m(l)}(h)$ follows by splitting
the sum in \eqref{eq:weights} at twice $\sqrt{m(l)}\asymp\sqrt\ep\, l$.
Below this frequency the numerator is at most
$C l^{2a_h}$ and the denominator inverses are summable
uniformly, since the $n^2$ are distinct integers.
Above it use the summable sequence $C(1+n)^{2a_h-4}$.
Cauchy--Schwarz in $l$ gives the initial bound.
All rows below $\vartheta_{m-1}$ have zero terminal data by
\eqref{eq:tri}.

As in the proof of Lemma~\ref{lem:tail}, denote by $f_j$ the possible
fast row within $c\ep j$ of $\omega_j$ and by $O_j$ the
remaining rows other than $s_j,f_j$. For sufficiently small
$c$ the exceptional rows for different $j$ are distinct.
On $O_j$ the signs of the gaps to $\omega_j$ agree with those
at the cut. Hence in the scaled equation
\[
 \nn{O_j A_j^N(t)}h\le C e^{-c\ep jt}+\EE/j,\qquad
       \int_0^{\Tend}\nn{O_j A_j^N(t)}h\dd t\le\EE/j .
\]
On $f_j$ the scalar propagator in the prescribed direction
costs at most $\EE$, since even in a forward row with rate
below $\omega_j$ the difference is bounded by $2\mu_1$.
The direct coefficient from $s_j$ has size
$\le\EE j^{-h}$ by \eqref{eq:remote}. The initial error
and the integral on $O_j$ thus bound the exceptional component
by $\EE j^{-\delta_h}$. In row $s_j$ the diagonal transport
factor up to $T_N$ is exactly $d_j^N$, and the other
components contribute at most $\EE j^{-\delta_h}$.
At the observation we can sum these two scalar errors by
orthogonality over $j$ and the $O_j$ errors by the square
sum of $\EE/j$. This proves \eqref{eq:axis}.

For \eqref{eq:axisfactor} use \eqref{eq:Bcompare} and
\eqref{eq:labels} on the reference solutions with parameters
truncated at $n$. The later grouped differences on the PDE
side have total integral in slow time bounded by
$C\sum_{j\ge n}j^{-2}|\widehat c^\infty_j|\le C n^{-3/2}$ by their weights.
The functions $\av{g_v e_j^2}$ are uniformly Lipschitz in
the fields in order $h$. The time adjustment is covered by
\eqref{eq:timecompare}. These estimates prove
\eqref{eq:axisfactor}.
\end{proof}

\subsection{The exponential rank bound}
We can now choose how many columns to compare directly.
We use separate rescalings for the two planes, then justify
a common rescaling for the inverse comparison.

\begin{proof}[Proof of Theorem~\ref{thm:C} and Proposition~\ref{prop:mixed}]
Lemma~\ref{lem:sumgroup} supplies the reference family for
Proposition~\ref{prop:open}, including when the tail is empty.
This gives the selection with \eqref{eq:entrytangent}, the
entrance estimates and the fixed-$\ep$ assertions. At an observation
we rescale the initial columns of $D_N^0$ in \eqref{eq:D0} by
$e^{\omega_j T_N}$ and leave time and supplementary slow
columns unchanged. Denote the result by $\widehat D_N^0$
also for $N=\infty$.
The lower bound is $\EE^{-1}$ by Lemma~\ref{lem:dual} since
$|\omega_j-\sigma_m|\le\mu_1$. We compare the low and high
columns separately for the gap, then consider the mixed
inverse on the two sides of $J$.

\step{1}{A finite set of low columns}
Take $m_0=\lceil e^{b_*/\ep}\rceil$ and $n=\min(N,J)\ge
e^{D/\ep}$, with $D>b_*>0$. On the time column and
$j<m_0$ the difference of $\widehat D_N^0,\widehat D_\infty^0$
costs in operator norm at most
\begin{equation}\label{eq:combined}
 \EE m_0^p n^{-1/2}\log(2n)
\end{equation}
for a fixed $p$. Indeed use \eqref{eq:Ccompare} with
$c=c^N$, $c'=P_n c^\infty$ and Lemma~\ref{lem:times}.
The H\"older constants and the cost of summing at most
$m_0$ columns are covered by $m_0^p$. If $n<J$ the remaining
PDE groups change these scaled columns at the observations
by $O(e^{-c n^2})$. For each such step $l\ge n$ use
the weighted derivative estimate in Step~2 of
Lemma~\ref{lem:sumgroup}. The input variation at frequency $l$
is zero, and after scaling by $e^{\omega_jt}$ the unused
time weight is at least $c\ep l^2$ since $j<m_0$. The
sum is exponentially small in $n^2$ by Cauchy--Schwarz.

\step{2}{The rest of the plane}
On $m_0\le j<n$ use \eqref{eq:axis} and \eqref{eq:axisfactor}.
Their contribution to the operator difference is at most
$\EE m_0^{-\delta_h}+\poly n^{-1}\log(2n)$.
If $n<J$, rescale the missing slow axes at finite rank by
$d_j^\infty(T_\infty)$ for $n\le j<J$ to compare the ranges.
This leaves the lower bound valid up to a constant. The
difference on these columns costs $\EE m_0^{-\delta_h}$
by \eqref{eq:axis}. Columns from $J$ onwards are identical
in the two operators.

After division by the lower bound, we choose $b_*$ large
enough for the terms with $m_0^{-\delta_h}$ to be exponentially
small, then $D$ large enough for \eqref{eq:combined} to give
the same accuracy. All constants here are independent of $B$.
For sufficiently large $B>D$, \eqref{eq:tailrel} adds only an
exponentially small relative error. Thus \eqref{eq:pseudo}
gives the gap estimate, since the changes of columns are
invertible and preserve the ranges.

\step{3}{Mixed inverse when $N\ge J$}
There are no missing initial columns. Use the PDE scaling on
both operators. At finite rank the change from its individual
scaling is diagonal with multipliers
$e^{\omega_j(T_\infty-T_N)}$. By \eqref{eq:timecompare}
the exponents cost at most
\[
 \poly J^{1-h-s_0}\log(2J).
\]
Here $h+s_0>1$. The norm of the individually scaled operator
is at most $\EE(1+\sqrt{m_0})$ by \eqref{eq:boundsdual},
\eqref{eq:axis} and the velocity bound. Thus, increasing $B$
after all the other constants, the change is exponentially
small even after division by the lower bound. We again use
\eqref{eq:tailrel}. The resulting relative estimate on
every vector holds before scaling because the scaling was
common. Equation \eqref{eq:pseudo} gives the required relative
estimate for the original mixed inverses.

\step{4}{Mixed inverse when $N<J$}
For $N<J$ the lower bound on the scaled finite differential
and the last \emph{initial} PDE column, $j=J-1$, give
\[
 \nm{D_N^\dagger}\le\EE e^{\omega_{N-1}T_N},\qquad
 \nm{D_\infty^\dagger}\ge\EE^{-1}e^{\omega_{J-1}T_\infty}.
\]
The second bound uses \eqref{eq:boundsdual} and
\eqref{eq:tailrel}. For $N\le J/4$ the exponent difference
is at least $cJ^2$ in favour of the PDE, by the common
bounds $b_0/2\le\ep T\le5b_0/2$.
For $J/4<N<J$ the time displacement in these exponents is
$o(1)$ by \eqref{eq:timecompare}, while the last rate gap
times $T_\infty$ is at least $cJ$. Thus the norm ratio tends
uniformly to zero, proving convergence of the relative
error to one.
\end{proof}

\subsection{Why the sufficient rank depends on the selection}
The rank bound in Theorem~\ref{thm:C} applies to the
constructed family. Even an extremely small change of the
entrance can destroy any proposed joint rate.

\begin{prop}\label{prop:norate}
For every smooth pair and function $K(\ep)$ one can change the
selection of Theorem~\ref{thm:C} at one finite rank $N(\ep)\ge
K(\ep)$ per parameter, preserving normalization,
\eqref{eq:prepared} and the fixed-$\ep$ conclusions, so that
$\ang_{N(\ep)}(\rho)\to1$. The change of entrance has
$C^1_h$ norm $O(\ep e^{-\varsigma\mu_{N(\ep)-1}})$ for a
fixed $\varsigma>0$. Alternatively one can make changes of
this size at all sufficiently large $N$, preserving normalization,
\eqref{eq:prepared} and the $C^1_h$ convergence of the entrances,
with $\ang_N(\rho)\to1$ at each fixed small $\ep$.
\end{prop}

\begin{proof}
Fix $\ep$, take $j=N-1$ large, and write $\widehat w_j$
for the coefficient along $\unit j$. Add to the finite fast
entrance the constant field
\[
 \ep e^{-\varsigma\mu_j}d\,\psi(\widehat w_j/d),\qquad
 0<\varsigma<b_0/4,
\]
where $\psi$ is smooth, supported in $(1/2,2)$, with
$\psi(1)=0$ and $\psi'(1)=1$. This changes no derivative
at zero and preserves \eqref{eq:weak} since the cost
$q_j^{(h+s_0)/2}$ is polynomial. Use the finite flow from
each changed graph with time as the extra coordinate.
The clock recovers time and the inverse flow recovers the
input, giving an embedded continuation through exit. At entry
the kernel of $db$ consists of the input directions since
$\dot b=-\ep$, proving \eqref{eq:entrytangent} for the new
graph. The PDE chart is unchanged.
At $w=d\unit j$ the orbit is unchanged.
As $d\downarrow0$ the fixed-time variation in direction
$\unit j$ at exit tends to the homogeneous response from
the original diagonal data plus
\[
 \ep e^{-\varsigma\mu_j}
  \exp\left(\int_0^{T_N(\rho,0)} f_u(A,b,\ep)\dd t\right)\eA ,
\]
where $A$ is the homogeneous fast orbit. The first response
is $O(e^{-b_0\mu_j/2})$ by Lemma~\ref{lem:smfinite}, and
the added coefficient is at least
$\ep e^{-\varsigma\mu_j-C/\ep}$.

At fixed $\ep$ the ratio of the first response to this added
coefficient tends to zero as $N\to\infty$. By continuity we
can choose $0<d<R$ at each such rank so the normalized
variation tends to $\eA$, the velocity differs by $o(1)$
from its homogeneous value and the PDE plane differs by
$o(1)$ from its plane at zero. The velocity has bounded fast
mean and slow mean $-\ep$. Thus the span of the two finite
vectors converges to the whole mean plane. At zero the PDE
plane contains just one line there and its fluctuation lines
are orthogonal to both means by Lemma~\ref{lem:smfinite}.
Testing the perpendicular mean direction gives
$\ang_N(\rho)\to1$ at this fixed $\ep$. The changes tend to
zero in $C^1_h$ by their stated size.
To preserve both fixed-parameter limits, retain just one
such change per $\ep$ with $N\ge K(\ep)$ and
$\ang_N(\rho)>1-\ep$.
\end{proof}

\section{The quadratic fold with pure slow diffusion}\label{sec:pureupper}
For $f=u^2-v$, $g=0$ each slow coefficient is known at
every time. For an initial slow mode $j$, division of its
column by $e^{-\omega_jt}$ gives the derivative with respect
to the current coefficient. The two difficulties are the
growth of a small rank error after division and the effect
of fast modes near $\sqrt\ep\,j$ on the high columns. We first compare
the low modes to a common solution of a smaller equation.
For the higher modes we can shift the cut for terminal data
past the nearby fast rates, using spatial analyticity at
positive times.

\subsection{Ranks and spatial weights}
We keep \eqref{eq:switch} and
Construction~\ref{con:extension}. We now write $c_j$ for the single
coefficient of $\unit j$ and $c_{I_m}$ for the block previously
denoted by $c_m$. In the reference family $B^N$ constructed
here at rank $N$, the slow rows decouple and start at
$c$, so $(B^N)^z(t,c)=e^{\ep t\Delta}c$. At the evaluation
time $\tau=t$, \eqref{eq:tail} gives $Y_j^z(t)=x_j\unit j$.
Thus the slow fluctuation in \eqref{eq:chart} at $(t,c,x)$ is
$e^{\ep t\Delta}c+x$. Along the orbit from
$P_Nw$ we have
\[
 c=P_{p_N}w,\qquad x(t)=e^{\ep t\Delta}\Pi_JP_Nw,\qquad
 z(t)=e^{\ep t\Delta}c+x(t)=e^{\ep t\Delta}P_Nw .
\]
Here $p_N=\min(N,J)$, so $x(t)=0$ for $N\le J$. At
$N=J+1$ with $w=d\unit J$, $0<d<R$, we have $c=0$ but
$z(t)=x(t)=d e^{-\omega_Jt}\unit J$.

Fix $0<\kappa<\mu_1/8$, $\theta_{\rm lo}=b_0/4$. We will choose
$B$ large, then $\Lambda=\mu_1 l_0$ with $l_0$ a sufficiently
large positive integer which is not a square, then $K\ge2$
large. We use
\begin{equation}\label{eq:PN}
 P=\lceil K/\ep\rceil,\qquad N_*=4(P+1)<J,\qquad
 \kappa\ep P/2\ge 2\Lambda+10\mu_1+1.
\end{equation}
Here $P$ is an index, the last common low input, and $N_*$
is an auxiliary equation rank. The actual rank is $N$ and
$J$ still starts the current increment data. In
$\EE=e^{C/\ep}$ the constant $C$ will be independent
of these choices. In particular any fixed power of $P$
is at most $e^{1/\ep}$ for sufficiently small $\ep$.

For $N<N_*$ we keep Construction~\ref{con:groups}. For
$N\ge N_*$ we use that construction at rank $N_*$ with
only the slow inputs $1\le j\le P$. Write $B_m=(u_m,z_m)$
for the successive solutions, including $B_0$. Subscript $-$
will refer to the preceding step, so $Y_m=B_m-B_-$ and
$B_-=(u_{\rm prev},z_{\rm prev})$. Write
$B_{\rm ref}$ for the last solution with these inputs
at $N_*$. A group crossing $P$ is truncated at $P$. We will
correct each $B_m$ at rank $N$ and then add the inputs
$P<j<p_N$. Thus the computation uses only ranks at most $N$.

Write $F(t,u,z)$ for the unprojected fast source of
\eqref{eq:extended}. On the solutions from small initial
data this is
\[
 F(t,u,z)=\mathcal A(u)-b(t)-z,\qquad
 \mathcal A(u)=(m(a)+y)^2 .
\]
Let $W(t)$ be diagonal with entries $e^{\kappa\ep tn}$,
$n\ge0$. We will apply this weight also to coefficients
in linear equations.

\begin{lemma}\label{lem:positive}
For solutions from the small initial neighbourhood of
Proposition~\ref{prop:pass}, the fields $W(t)y,W(t)z$ stay
small in order $h$ on $[0,\Tend]$, and $\nn{W(t)F(t,u,z)}h$ is bounded. In order
$i\in\mathcal I_h$ the first variations from unit initial
data in order $i$ are bounded after application of $W(t)$
by $\poly$, and by $C$ on the initial strip.

For exponents $p_n$ satisfying
\begin{equation}\label{eq:ratio}
 |p_n-p_l|\le\kappa\ep|n-l|,
\end{equation}
$D\mathcal A$ acts with arbitrarily small norm in order
$i$ with row weights $e^{p_n t}$ for small sections and data.
For $D^2\mathcal A$ we have a uniform bound with $e^{p_n t}$
on one argument and $W(t)$ on the other, with one argument
in order $i$ and one in order $h$. These bounds hold also
on segments between solutions.
\end{lemma}

\begin{proof}
In the convolution, the ratio of the output weight to the
weight on one input is at most the positive weight $W$
on the other input by \eqref{eq:ratio}, also for reflected
frequencies. Thus \eqref{eq:scale} applies with absolute
coefficients. Mean projections commute with the weights.
The slow estimate follows from
$\kappa n-\mu_n\le0$. The weighted fast fluctuation has
rates $\mu_n-\kappa\ep n\ge\mu_n/2$, $n\ge1$, with source
\[
 P_N Q\big(2m(a) W y+ W(y^2)-W z\big).
\]
Consequently its running supremum $Y$ satisfies
$Y\le C(\nn{y(0)}h+\nn{z(0)}h+\sup|m|Y+Y^2)$.
By continuity it stays small. This proves the coefficient
claims by differentiation. Indeed with $A=m(a)+y$,
$R p=m'(a)\av p+Qp$,
\[
 D\mathcal A(u)p=2A\,R p,\qquad
 D^2\mathcal A(u)[p,q]=2(R p)(R q)+2A\,m''(a)\av p\av q .
\]
The bounds on $m'$ are independent of the small sections.
The ordinary forward estimates control the mean variation.
The same absorption in the fluctuation equation now gives
the weighted variation bounds. These arguments may be
applied first with truncated exponents
$\kappa\ep\min(n,M)$ and then with $M\to\infty$.
\end{proof}

\subsection{A correction of the low columns at the actual rank}
For a fast source $G$ and $\lambda$ away from the fast
spectrum, denote by $\mathcal T_\lambda G$ the solution of
$\dot E=\Delta E+G$ with zero terminal data at $\Tend$ for
$\mu_n<\lambda$, zero initial data for $\mu_n>\lambda$.
For the norm
\[
 |E|_{\lambda,i}=\sup_{0\le t\le\Tend} e^{\lambda t}\nn{E(t)}i
\]
the operator norm is at most $2/\dist(\lambda,\{\mu_n\})$,
by separate integration on the two sides. The same bound
up to a constant holds for a shift of the weight less than
half this distance. More generally, for a diagonal weight
$e^{p_nt}$ the two integrals are bounded by the reciprocals
of their respective minimum gaps $|\mu_n-p_n|$, provided the
signs of $\mu_n-p_n$ agree with those of $\mu_n-\lambda$.
For the paths at rank $N_*$ set
\[
 G_m(E)=P_N(F(t,u_m+E,z_m)-F(t,B_m))
                   +(P_N-P_{N_*})F(t,B_m).
\]
We suppress the time argument of $F$ below.

\begin{construction}\label{con:low}
For $N\ge N_*$ first solve $E_0=\mathcal T_\Lambda G_0(E_0)$.
For each occupied $m\ge1$ meeting $1\le j\le P$, set
\begin{equation}\label{eq:Em}
 \lambda_m=\Lambda+\vartheta_{m-1},\qquad
 D_m=\mathcal T_{\lambda_m}
       (G_m(E_-+D_m)-G_-(E_-)),\qquad E_m=E_-+D_m .
\end{equation}
Use the last $(u_m+E_m,z_m)$ as the solution with all inputs
through $P$ at rank $N$.
\end{construction}

All cuts are at distance at least $2\mu_1/5$ from the fast
spectrum, by the choice of $l_0$ and \eqref{eq:cuts}.
Thus the equations are contractions by Lemma~\ref{lem:remote},
including the effect of the cutoff on the mean. We have
$\dot E_m=\Delta E_m+G_m(E_m)$ by induction, so the
corrected solutions satisfy exactly the equation at rank
$N$. For a low input $j$ in group $m$, only corrections
starting with this group can have a nonzero derivative in
that input. This triangular dependence explains the shift
in \eqref{eq:Em}.

\begin{lemma}\label{lem:low}
At every step of Construction~\ref{con:low},
\begin{equation}\label{eq:lowbound}
 |E_m|_{\Lambda,h}
   +\sup_{\nn pi\le1}|D_c E_m[p]|_{\Lambda,i}
               \le C\sqrt{P+1}\, N_*^{-2}
                   \qquad(i\in\mathcal I_h).
\end{equation}
For $1\le j\le P$, writing $\partial_j$ for differentiation
along $\unit j$, we also have
\begin{equation}\label{eq:lowcolumn}
 e^{\omega_jt}\nn{\partial_j E_m(t)}h
   \le C\sqrt{P+1}\, N_*^{-2}e^{-(\Lambda-2\mu_1)t}.
\end{equation}
\end{lemma}

\begin{proof}
We isolate the omitted source, estimate the interaction with
the preceding correction, then sum over the occupied groups.
Write $a_m=\nn{c_{I_m}}h$, $a_m'=\nn{p_{I_m}}i$ for a unit
direction $p$ in order $i$.

\step{1}{The omitted source}
For $m\ge1$ let $L_m$ be the last slow index of the part of
$I_m$ used here. In each row use the weight
\begin{equation}\label{eq:lefttilt}
 \exp((\vartheta_{m-1}+l\eta_m+\kappa\ep(n-L_m)_+)t)
\end{equation}
for $l=3$ on $Y_m$ and $l=2$ on its variation. The slow
part is exactly free heat on the new block. It is bounded by
$a_m$ or $a_m'$ in the respective weighted orders. In the
fast integral for $Y_m^u$ the sign of the gap and a fixed
positive distance to zero are preserved. Indeed the weight
up to $L_m$ is that of \eqref{eq:groupweight}, and above
$L_m\asymp\sqrt{m/\ep}$ the fast gap is at least $c n^2$.
The fast self-interaction is small by
Lemma~\ref{lem:positive}. On the support of the slow forcing
$-Y_m^z$ the fast integral costs $C j_m^{-2}$. Thus the
weighted order-$h$ bound on $Y_m^u$ is $C j_m^{-2}a_m$.
Differentiating gives the bound $C j_m^{-2}(a_m+a_m')$
in order $i$. Indeed \eqref{eq:gbdiff} contains only
$Y_m^u$ in its increment argument since $F_z=-\id$.
The factor $\delta B_-$ with $W(t)$ costs $C e^{\eta_m t}$
by Lemma~\ref{lem:positive} and \eqref{eq:initial}, as in
\eqref{eq:spare}. This accounts for the change of $l$.

The same product estimates therefore bound
$F(B_m)-F(B_-)$ and its variation with \eqref{eq:lefttilt}
by $C a_m$ and $C(a_m+a_m')$, respectively. On $n\ge N_*$
the spatial term in the exponent is at least
$\Lambda+10\mu_1$ by \eqref{eq:PN}. Hence the same bounds
hold on the omitted source with scalar rate $\lambda_m+2\eta_m$.
Integration by $\mathcal T_{\lambda_m}$ on these rows
gains $C N_*^{-2}$, since $\lambda_m\le\Lambda+C\ep P^2$.

For group zero the weight $W(t)$ alone on $F(B_0)$ and
its derivative supplies the needed decay on omitted rows.
It absorbs the polynomial bound beyond the initial strip.
Thus
\[
 |E_0|_{\Lambda+\mu_1/4,h}
      +|\delta E_0|_{\Lambda+\mu_1/8,i}\le C N_*^{-2}
\]
by contraction, since the additional differentiated term
costs $C\nn{E_0}h\nn{\delta B_0}i$ at each time.

\step{2}{Interaction with earlier corrections}
Let $L_v,L_d$ be the maxima of $|E_m|_{\Lambda,h}$,
$|\delta E_m|_{\Lambda,i}$, respectively. Apart from the
omitted source and the term with the small averaged derivative
on $D_m$, the remaining source in \eqref{eq:Em} is
\[
 P_N\int_0^1\!\!\int_0^1
 F_{uu}(t,u_{\rm prev}+rY_m^u+sE_-,z_{\rm prev})[Y_m^u,E_-]\dd r\dd s .
\]
Here $F_{uu}$ is independent of $z$ even with the cutoffs.
The product of the weights on $Y_m^u,E_-$ supplies
$\lambda_m+3\eta_m$. By Step~1 and absorption,
\begin{equation}\label{eq:onecorrection}
 |D_m|_{\lambda_m+2\eta_m,h}
       \le C\big(N_*^{-2}+j_m^{-2} L_v\big)a_m .
\end{equation}
Since $\sum j_m^{-4}\lesssim\ep^2$, summing over at most
$P$ groups and absorbing gives $L_v\le C\sqrt{P+1}\,N_*^{-2}$.

After differentiation the double integral costs at most
$C j_m^{-2}(L_v+L_d)(a_m+a_m')$ in rate $\lambda_m$
and order $i$. In fact each term contains $Y_m^u$ or its
variation and $E_-$ or its variation. The coefficient
derivative is bounded by Lemma~\ref{lem:remote} with
$\delta B_-$ costing one $\eta_m$ and $L_v\le1$.
In the term with $D_m$ the differentiated source, apart from
the absorbed $\delta D_m$, costs
$C\nn{D_m}h(\nn{\delta B_m}i+\nn{\delta E_-}i)$.
Using \eqref{eq:onecorrection} we obtain
\[
 |\delta D_m|_{\lambda_m,i}
 \le C\big(N_*^{-2}(1+L_d)+j_m^{-2}(L_v+L_d)\big)(a_m+a_m').
\]
For a common $p$ with $\nn pi\le1$, $\sum_m(a_m+a_m')^2\le C$.
By Cauchy--Schwarz and $\sum j_m^{-4}\lesssim\ep^2$,
\[
 \sum_{m\ge1}|\delta D_m|_{\lambda_m,i}
 \le C\sqrt P\,N_*^{-2}(1+L_d)+C\ep(L_v+L_d).
\]
This sum over occupied groups plus $|\delta E_0|_{\Lambda,i}$
bounds $L_d$. Using Step~1 for $\delta E_0$ and absorbing
the terms in $L_d$ gives \eqref{eq:lowbound} and
\[
 \sup_{\nn pi\le1}\sum_{m\ge1}|D_cD_m[p]|_{\lambda_m,i}
       \le C\sqrt{P+1}\,N_*^{-2}.
\]
For $p=\unit j$
only the group containing $j$ and subsequent groups can
contribute. Their weights are at least $\Lambda+\omega_j-2\mu_1$,
including for $j$ in group zero. This proves
\eqref{eq:lowcolumn}.
\end{proof}

At entry the corrections cost $O(P^{-3/2})$ in $C^1_h$.
Switching from $U_{N_*}$ to $U_N$ on the same low inputs
costs $O(N_*^{-2})$ in that norm. Indeed the omitted
elliptic source and its first variation are of this order
in $X^{h-2}$. Subtract the equations, invert from $X^{h-2}$
to $X^h$, then do the same for the linearizations using
the value estimate. By Lemma~\ref{lem:sumgroup} with
$\beta_h=1$, the corrected solution on inputs through $P$
therefore satisfies \eqref{eq:prepB} with $C\ep$ on the right.

\subsection{High modes and nearby fast rates}
For $P<j<p_N$ we now choose the cut \emph{above} $\omega_j$
by at least $\Lambda$. Define
\[
 \tau_j=\Lambda+\mu_1(\lceil\omega_j/\mu_1\rceil+1/2),
 \qquad r_j=\tau_j-\omega_j .
\]

\begin{construction}\label{con:high}
Starting from the corrected low solution, successively
replace $B_-$ by $B_-+(V_j,Z_j)$, where
\begin{equation}\label{eq:highstep}
 Z_j=e^{-\omega_jt}c_j\unit j,\qquad
 V_j=\mathcal T_{\tau_j}P_N
       \big(F(B_-+(V_j,Z_j))-F(B_-)\big).
\end{equation}
Use the last solution as the reference family $B^N$.
\end{construction}

The scalar time weight $\tau_j$ gives a contraction by
Lemma~\ref{lem:remote} since the distance to the fast
spectrum is at least $\mu_1/2$. For fixed $\ep,j$ the
prescribed $Z_j$ has finite norm in this weight. For uniform
estimates we use the row rates
\begin{equation}\label{eq:righttilt}
 \lambda_{jn}=\omega_j+r_j\min(1,2(j-n)_+/j).
\end{equation}
They equal $\tau_j$ up to $j/2$ and $\omega_j$ at $j$.
By \eqref{eq:PN} they satisfy \eqref{eq:ratio}.
We denote by $|V|_{j,i}^{(s)}$ the supremum norm in order $i$
with weights $e^{(\lambda_{jn}-s)t}$, for $s=0$ or
$s=\eta=\mu_1/16$.

\begin{lemma}\label{lem:high}
Construction~\ref{con:high} gives a reference family with
preparation \eqref{eq:prepB} of order $\ep$. For unit initial
directions in order $i\in\mathcal I_h$,
\begin{equation}\label{eq:highbd}
 |V_j|_{j,h}^{(0)}\le C j^{-2}|c_j|,\qquad
 |\delta V_j|_{j,i}^{(\eta)}
      \le C j^{-2}(\nn{\delta c_j\unit j}i+|c_j|).
\end{equation}
For $P<j<p_N$ the full reference columns satisfy
\begin{equation}\label{eq:highcol}
 e^{\omega_jt}\nn{\partial_j(B^N)^u(t)}h
     \le C j^{-2}
       \qquad(\theta_{\rm lo}/\ep\le t\le\Tend).
\end{equation}
\end{lemma}

\begin{proof}
We estimate first the response to the new coefficient,
then the dependence on earlier inputs. We finish by
summing the changes to a fixed column at all later steps.

\step{1}{The new coefficient}
For $n\le j/2$ the signed gaps $\mu_n-\lambda_{jn}+s$
have the prescribed sign and modulus at least $7\mu_1/16$.
For $n>j/2$ they are at least $c n^2$ for small $\ep$.
By Lemma~\ref{lem:positive} we can absorb the linearized
fast term in either weight along solutions with small
initial fields. The norms at fixed $j,\ep$ are equivalent
to the scalar time norm, so these estimates apply to the
solution of \eqref{eq:highstep}.

Varying $c_j$ alone gives the source
$-e^{-\omega_j t}\delta c_j\unit j$. Integration on this
single row costs $C j^{-2}$, even with $s=0$. Thus the fast
variation is bounded by $C j^{-2}\nn{\delta c_j\unit j}i$
in this weight. Integration in $c_j$ gives the first bound
in \eqref{eq:highbd}. These estimates persist throughout the
construction by continuity. Indeed over any partial sum,
including a fraction of the last amplitude, the fast
change at entry is bounded by $C P^{-3/2}\nn ch$, by
Cauchy--Schwarz, and the new slow fields are orthogonal.
On a smaller fixed ball this precludes a first departure
from the neighbourhood of Lemma~\ref{lem:positive}.

\step{2}{Dependence on earlier inputs}
Varying earlier inputs gives the additional source
\[
 P_N\int_0^1 D^2\mathcal A(u_{\rm prev}+rV_j)[V_j,\delta u_{\rm prev}]\dd r .
\]
If $L$ bounds the variations of all partial solutions at
entry in order $i$, then $\nn{W(t)\delta u_{\rm prev}}i\le C L e^{\eta t}$
by Lemma~\ref{lem:positive}. With $s=\eta$ the new term
thus costs $C j^{-2}|c_j|L$. Summation at entry gives
$L\le C+C P^{-3/2}(1+L)$ and proves \eqref{eq:highbd}.
The total fast change at entry is $O(P^{-3/2})$ in $C^1_h$,
and the added slow inputs cost $O(P^{-2})$ in order $h-2$.
The preparation bound follows from the estimates for
$DU_N,D^2U_N$ in Step~5 of Lemma~\ref{lem:sumgroup}
with $\beta_h=1$.

At zero input the rank corrections vanish by spatial
constancy. Every first variation there preserves its
frequency. The initial fast fields are supported below $J$,
since the nonzero changes at entry have
$\mu_n\le\Lambda+\omega_{J-1}+2\mu_1<\mu_J$.
Thus the initial velocity costs at most $C(1+J^2)$.
For fixed $\ep$ the finitely many steps before
Construction~\ref{con:extension} use compact parameter sets. Projecting
the limiting solutions and their first variations gives
convergence by the scalar-weight contractions. The common
finite support at entry gives velocity convergence, which
persists by the time-differentiated equation. This verifies
Definition~\ref{def:initial}.

\step{3}{A column of the final family}
The contribution at its own step to the column
in \eqref{eq:highcol} is bounded by $C j^{-2}$ using $s=0$.
After scaling by $e^{\omega_j t}$ all later steps together
cost at most
\[
 C\sum_{l>j} l^{-2}|c_l|e^{-(\omega_l-\omega_j-\eta)t}
       \lesssim j^{-2}\qquad(t\ge \theta_{\rm lo}/\ep)
\]
by \eqref{eq:highbd}, since $\omega_{k+1}-\omega_k\ge4\mu_1$
for $k\ge P$. This proves \eqref{eq:highcol}.
\end{proof}

\subsection{Comparison in current slow coordinates}
At positive times the slow part of the chart differential at
fixed $t$ is diagonal with multipliers $e^{-\omega_jt}$ for
$j<p_N$, and the identity on the rest. For each fixed $\ep$
the first part is finite. Thus the chart is a graph over
$(b,z)$, including the supplementary slow axes for finite
rank. Along positive-time solution arcs from the entrance
its differential to the fast field is
\begin{equation}\label{eq:currentgraph}
 G_N=(S_N,L_N),\qquad L_N=D_z u,\qquad
 S_N=(-\dot u+L_N\dot z)/\ep .
\end{equation}
Indeed $\dot b=-\ep$ and the physical velocity, defined along
these arcs by smoothing, belongs to the tangent.
We compare to a common operator constructed at $B_{\rm ref}$
from the same input through $P$. Write $T_{\rm ref}$ for
its time of observation, and use \eqref{eq:currentgraph}
at this reference with
\[
 L_{\rm ref}(t)\unit j=
 \begin{cases}
 e^{\omega_jt}\partial_j B_{\rm ref}^u(t)&1\le j\le P,\\
 0&j>P .
 \end{cases}
\]
This operator is used for the estimate only.

\begin{prop}\label{prop:current}
With $B,\Lambda,K$ chosen sufficiently large in that order,
uniformly at the hits for $N_*\le N<\infty$,
\begin{equation}\label{eq:currentdirect}
 \nm{G_N-G_\infty}\le C N^{-3/2}+e^{-c/\ep}.
\end{equation}
For every rank from $N_*$ to infinity,
\begin{equation}\label{eq:reftime}
 |T_N-T_{\rm ref}|\le\poly e^{-\Lambda \theta_{\rm lo}/\ep}.
\end{equation}
The corresponding velocity difference in order $h$ is at
most $\poly e^{-\Lambda \theta_{\rm lo}/(2\ep)}$.
\end{prop}

\begin{proof}
We compare the low columns through the common solution and
the high columns directly. The time adjustment requires
the spatial weight on the reaction itself.
\step{1}{Bounds independent of the spatial weight}
On the interval $[\theta_{\rm lo}/\ep,\Tobs]$ we have
\begin{equation}\label{eq:Lref}
 \nm{L_{\rm ref}(t)}\le\EE,\qquad
 \nm{L_{\rm ref}(t)-L_{\rm ref}(t')}\le\EE |t-t'|^{1/2}.
\end{equation}
For the first bound use \eqref{eq:tri} at rank $N_*$,
the group weight $\vartheta_{m-1}$ and
$\omega_j-\vartheta_{m-1}\le2\mu_1$ in group $m\ge1$.
Group zero uses the forward estimate.
Summing over at most $P$ columns costs at most $\sqrt P$.
For the time estimate use the proof of
Lemma~\ref{lem:columncompare} with the extra scalar
$\omega_j$ in the column equation.
All powers of $P$ are covered by $\EE$ by \eqref{eq:PN}.

For the reference family let $L_B$ have columns
$e^{\omega_jt}\partial_j(B^N)^u(t)$ for $j<p_N$ and zero
elsewhere. At a common time, \eqref{eq:lowcolumn} and summation
over $j\le P$ show that the rank correction changes the
reference columns by at most
$C P N_*^{-2}e^{-(\Lambda-2\mu_1)t}$ in operator norm.
For the effects of \eqref{eq:highstep} on the same columns use
\eqref{eq:highbd} on the input direction multiplied by the
diagonal $e^{\omega_jt}$ for $j\le P$. Summing the bounds
over the later steps costs at most
\[
 C e^{-(\omega_{P+1}-\omega_P-\eta)t}
\]
by Cauchy--Schwarz and $\sum_{j>P} j^{-4}<\infty$. Here
$\omega_{P+1}-\omega_P\ge4\mu_1$.
On the remaining columns sum the squares in
\eqref{eq:highcol}. We conclude
\begin{equation}\label{eq:LB}
 \nm{L_B(t)-L_{\rm ref}(t)}
          \le C(P^{-3/2}+e^{-ct}),\qquad \nm{L_B(t)}\le\EE .
\end{equation}
In \eqref{eq:chart} the part on $j<p_N$ changes by at
most $\epsilon_J^*(1+\nm{L_B})$ by \eqref{eq:relative}
applied after division by slow decay. The part on $j\ge J$
costs at most $\epsilon_J^*$ by \eqref{eq:tailnorm}.
We first take $B$ so large that both bounds are exponentially
small. This choice uses only the bound \eqref{eq:Lref} and
the ordinary initial bounds, uniform as $\ep$ decreases with
$\kappa$ fixed. In particular it precedes the choice of
$\Lambda$.

\step{2}{The hit times}
On $[\theta_{\rm lo}/(2\ep),\Tobs]$ the actual fields at the same time
differ by at most $C e^{-\Lambda t}$ from the reference
fields, using the extended equation if needed. Indeed use
\eqref{eq:lowbound}, the sum of \eqref{eq:highbd} in value
and the exact slow decay. The later steps have
$\omega_{P+1}>\Lambda$ for small $\ep$, and the additional
tail in \eqref{eq:chart} costs at most
$C e^{-\omega_Jt}$ by the coefficient law. The estimate
holds in particular up to the earlier hit. By
\eqref{eq:speeds} the other mean reaches the prescribed level
within $C\ep^{-1} e^{-\Lambda \theta_{\rm lo}/\ep}$, proving
\eqref{eq:reftime}. The estimates are valid just beyond the
levels as well. On the interior strip up to these observations
the fields are uniformly bounded in order $h+4$ by
Proposition~\ref{prop:pass}. At the two observation times, the order-$h$ difference is
at most $\poly e^{-\Lambda \theta_{\rm lo}/\ep}$ by
\eqref{eq:reftime} and the interior bounds on time derivatives.
Interpolation to order $h+2$ gives the velocity estimate
from the equations once we bound the omitted reaction. By Lemma~\ref{lem:positive} the $\Pi_{N_*}$
part of the reaction at $B_{\rm ref}$ costs
$C e^{-\kappa\ep tN_*}$ in order $h$, absorbed
by \eqref{eq:PN}.

By \eqref{eq:Lref} the error in the reference columns from
the time shift costs at most
$C\EE e^{-\Lambda \theta_{\rm lo}/(2\ep)}$.
Equations \eqref{eq:currentgraph} and \eqref{eq:speeds}
give
\[
 \nm{S_N-S_{\rm ref}}\le
 C\nm{L_N-L_{\rm ref}}+
 C\EE e^{-\Lambda \theta_{\rm lo}/(2\ep)}
\]
at the corresponding times. We take $\Lambda$ large enough
that even after multiplication by $J^4\EE$ with the
constants of \eqref{eq:Lref}--\eqref{eq:LB} the time and
velocity errors are exponentially small. In particular
\[
 \nm{G_N-G_{\rm ref}}\le C P^{-3/2}+e^{-c/\ep}
\]
where $G_{\rm ref}$ denotes the comparison in
\eqref{eq:currentgraph} at the smaller rank. Here the term
$P^{-3/2}$ is needed only for $L_N$ on modes $j>P$ and its
contribution to $S_N$.

\step{3}{Direct comparison above $P$}
For $P<j<p_N$ write $U_j^N=e^{\omega_j t}\partial_j(B^N)^u$
and similarly at PDE rank. The bounds in the proof of
Lemma~\ref{lem:high} give, on $[0,\Tend]$,
\[
 \nn{U_j^N}h\le C,\qquad
 \nn{P_{\lfloor j/2\rfloor+1} U_j^N}h\le C e^{-\Lambda t}.
\]
Indeed at step $j$ we use $s=0$ and on every later step
$l>j$ we retain the extra rate $\omega_l-\omega_j-\eta$.
All these weights contain at least $\Lambda$ beyond the
respective slow rate on $n\le j/2$. The equation is
\[
 \dot U_j^N=(\Delta+\omega_j)U_j^N+
      P_N\big(D\mathcal A((B^N)^u)U_j^N-\unit j\big).
\]
The terms in parentheses have bounded norm. On $n\ge N$
the PDE heat gap after scaling is at least $cN^2$.
By forward integration from $t=0$, with $t_0=\theta_{\rm lo}/(2\ep)$,
\[
 \sup_{t_0\le t\le\Tobs}\nn{\Pi_N U_j^\infty(t)}h
 \le C(e^{-c N^2 t_0}+N^{-2})\le C' N^{-2}.
\]

On $[t_0,\Tobs]$ the two reference solutions differ by
$C e^{-\Lambda t}$ in order $h$ by the field
estimates of Step~2 without the additional tail. Let
$D_j$ denote the difference of the two scaled columns
restricted to $j/2<n<N$. On these rows the scaled heat gap
is at least $c j^2$. The difference of the terms in
parentheses on the retained rows costs at most
\[
 C\nn{D_j}h+C(e^{-\Lambda t}+N^{-2})
\]
by the derivative bounds of Lemma~\ref{lem:remote}. Integration
from $t_0$ and Gronwall, absorbing $C$ into the heat rate,
give for $t\ge2t_0$
\[
 \nn{D_j(t)}h\le C\big(
 e^{-c j^2 t_0}+j^{-2}(e^{-\Lambda t_0}+N^{-2})\big).
\]
For the time adjustment the same column equation gives
a $1/2$-H\"older bound $C(1+j^2)$ for $t\ge2t_0$.
Indeed gain one spatial derivative by integration on the
preceding half unit, and use the heat increment as in
Lemma~\ref{lem:columncompare}.

Summing the squared errors for $P<j<p_N$ and taking a square
root costs at most
\[
 C\big(N^{-3/2}
       +\poly J^{5/2} e^{-\Lambda \theta_{\rm lo}/(2\ep)}\big)
\]
by \eqref{eq:reftime} and $P\to\infty$. Here the omitted
row bound $N^{-2}$ was used on at most $N$ columns.
For $p_N\le j<J$ we have $p_N=N$, and the PDE bound
\eqref{eq:highcol} gives a further $C N^{-3/2}$.
The corrections from \eqref{eq:tail} are exponentially
small by Step~1. This proves \eqref{eq:currentdirect} for
$L_N$ and $L_\infty$. For $S_N$ and $S_\infty$ we use
\eqref{eq:currentgraph} with the velocity comparison of
Step~2 and $\nn{\dot z}h\le C\ep$ at the observations.
\end{proof}

\subsection{The two inverse errors at the same points}
An estimate for the plane now follows by using the same slow
vector on both graphs. We give the inverse errors as well,
to compare their behaviour at $N=N_*$.

\begin{proof}[Proof of Theorem~\ref{thm:D}\textup{(2)}]
For $N<N_*$ we use Lemma~\ref{lem:sumgroup}, and for
$N\ge N_*$ we use Lemmas~\ref{lem:low} and~\ref{lem:high}.
In both cases $Z=\id$ in Step~2 of
Proposition~\ref{prop:open} by the exact slow heat law.
Thus \eqref{eq:entrytangent} holds at every rank, and the
proposition gives the entrance and fixed-$\ep$ assertions,
with \eqref{eq:prepared} of
order $\ep$ since $\beta_h=1$. For $N\ge N_*$
the unit vectors on either graph have slow norm at most
one. Hence \eqref{eq:currentdirect} gives
\[
 \ang_N\le C N^{-3/2}+e^{-c/\ep}.
\]
This proves the assertion with any $D_1>4K$.
By \eqref{eq:current} the absolute current inverse error is
$O(\sqrt\ep)$ throughout this range.

In the same selection the mixed error still satisfies
\eqref{eq:mixed}. Indeed the map to the physical slow field
has differential
\begin{equation}\label{eq:projectionmixed}
 (l,v,y)\longmapsto
 \left(-\ep l,\ l P_{p_N}\dot z+
         \sum_{1\le j<p_N}e^{-\omega_jT_N}v_j\unit j+y\right),
          \qquad y=\Pi_{p_N}y .
\end{equation}
Here $v_j$ is in order-$h$ units. By the lift in
Construction~\ref{con:extension} and \eqref{eq:D0}, $y$
includes the current rows $J\le j<N$ and the supplementary
axes $j\ge N$. The partial time derivative holds these
coefficients fixed.

For $N\ge J$ multiply each initial column of the mixed
differential by $e^{\omega_jT_N}$. The inverse norm on the
range after scaling is at most $C/\ep$, by
\eqref{eq:projectionmixed} and $\nn{\dot z}h\le C\ep$.
The scaled derivative to the fast field has columns $L_N$
on slow directions. Its time column is
$\dot u-L_N\Pi_J\dot z$ by \eqref{eq:currentgraph}.
Since $\Pi_J\dot z=\ep\Delta e^{\ep T_N\Delta}\Pi_JP_Nw$
at the hit, \eqref{eq:LB} and \eqref{eq:tailnorm}--\eqref{eq:relative}
give $\nn{L_N\Pi_J\dot z}h=O(e^{-cJ^2})$.
Consequently the two individually scaled differentials at the
corresponding times differ by at most
$C N^{-3/2}+e^{-c/\ep}$ by
Proposition~\ref{prop:current}. Their norms are bounded by
$\EE$. The change to a common scaling at $T_\infty$ costs
at most $C\EE J^2|T_N-T_\infty|$, exponentially small by
the choice of $\Lambda$ in that proposition. After division
by the lower bound the relative error tends to zero, since
$N\ge J$. The relative bound on vectors holds before
scaling as well, so \eqref{eq:pseudo} applies to the original
mixed inverses.

For $N<J$ the same slow projection gives
$\nm{D_N^\dagger}\le C\ep^{-1} e^{\omega_{N-1}T_N}$.
By \eqref{eq:highcol} and \eqref{eq:relative} the last initial
PDE column, $j=J-1$, gives
$\nm{D_\infty^\dagger}\ge c e^{\omega_{J-1}T_\infty}$.
When $N<N_*$ we have $N=o(J)$ and the exponent difference
diverges by the common bounds on observation ages.
For $N_*\le N<J$ use \eqref{eq:reftime} and the last rate
gap as in Step~4 of the proof of Theorem~\ref{thm:C}.
In both cases the ratio tends uniformly to zero.
Thus at $N=N_*$ the relative mixed error tends to one
uniformly, even though both the gap and the absolute current
inverse error tend to zero.
\end{proof}

\appendix
\section{Nonvanishing of the mixed mean response}\label{app:poles}
We prove the algebraic assertion used in Lemma~\ref{lem:mass}.
Frequency ratios can be varied continuously in the coefficient
formulas of \eqref{eq:moment} even though the original frequencies
lie on a lattice. We use this freedom to test possible cancellation
by the slow equation. The pair calculation and the tree argument
are based on \cite[Lemma~25.5]{Long}.

\begin{lemma}\label{lem:poles}
Let $d=2m_0$, $m_0\ge4$. For each nonempty relatively open
patch $U$ of \eqref{eq:patch} with $B,W$ interior to the
specified rate interval, there exist $n\ge0$ and $\xi\in U$
such that $c_n(\xi)\ne0$. Here $c_n$ is the coefficient of
$\ep^n$ in the normalized integral in Step~2 of the proof of
Lemma~\ref{lem:mass}.
\end{lemma}

\begin{proof}
Suppose there is such a $U$ on which all $c_n$ vanish.
For $W$ in an open interval, $U$ meets the sphere
$\sum\xi_i^2=W$, $\sum\xi_i=0$ in a nonempty relatively
open set. At fixed $W$ each $c_n$ is rational on this
sphere. After clearing denominators we obtain identities
on the whole sphere by rational parametrization. Hence
we may also use the identities at complex ratios.
These identities concern the local expansion. They do not
involve the direction of time integration for a boundary
condition. All reaction derivatives are evaluated at real
fields. We first identify a possible pole for each of several
pairs of inputs. We will then show that the coefficient involving
all these poles is nonzero.

\step{1}{A change of scale for pairs}
Group the $2m_0$ indices into labelled pairs. For pair $i$ take
sum $\sqrt\ep\,r_i$ and sum of squares $B_i$ with
\[
 \sum_{i=1}^{m_0}r_i=0,\qquad \sum_{i=1}^{m_0}B_i=W .
\]
Initially take generic real $r_i$ and positive $B_i$. Here and
below, a set of pairs denotes also the union of their indices
in \eqref{eq:subsets}.
For a nonempty proper set $S$ of whole pairs, using $r_S,B_S$
for sums, the leading divisors in \eqref{eq:subsets} become
\begin{equation}\label{eq:divisors}
 r_S^2-B_S-p_-,\qquad -B_S .
\end{equation}
For subsets splitting a pair the fast divisor after multiplication
by $\ep$ is generically nonzero, as is the nonsingleton slow
divisor.

The original expansion was at fixed ratios. We justify the
change of scale before using \eqref{eq:divisors}. With $t$ now a formal variable,
put $\ep=\sigma t^2$ and use entries
$(t r_i\pm\sqrt{2B_i-t^2r_i^2})/2$.
For whole-pair subsets multiply the fast equation by $\sigma$.
Its divisor at $t=0$ is $r_S^2-\sigma(B_S+p_-)$.
For other subsets multiply it by $\sigma t^2$. The leading
nonsingleton slow divisors are nonzero at $t=0$ for generic
parameters. Indeed a split contributes a signed
$\sqrt{B_i/2}$ to the sum, and with just one split the only
possible nonsingleton also contains a whole pair.
All derivatives of unknown responses carry positive $t$ degree
in the recursions. In the normalized integral from
\eqref{eq:moment}, every operation beyond evaluation at
$\theta_W$ carries a positive power of $\ep$.

At each $t$ degree the coefficients, including any required finite
jets, are therefore rational in $\sigma$, regular at zero and
generically regular at one. Expanding at $\sigma=0$ gives the
same coefficients as expanding first in $\sigma$ at fixed
$t\ne0$ and then in $t$. In fact the equations after multiplication
have invertible constant divisors in the two-variable formal ring
at $(t,\sigma)=(0,0)$. The expansions at fixed $t\ne0$ vanish
by the identities on the sphere. The rational functions of
$\sigma$ must vanish at $\sigma=1$ as well. We may now work with
\eqref{eq:divisors}, using powers of $\sqrt\ep$.

\step{2}{A single pair}
For one pair put $x=r_i^2$, $B=B_i$. Symmetry gives integer
powers of $\ep$ since the two squared frequencies have sum $B$
and product $(B-\ep x)^2/4$. At a given order compute the slow
coefficient first using $-B$. In the fast equation test the
numerator at $x=B+p_-$ before division. We show that at or
before order six this remainder is nonzero as a Laurent polynomial
in $B$ on some open interval of ages $\theta_W$. At lower orders
we can assume exact division throughout the age interval, so
differentiated coefficients after division are regular as well.
At order zero the remainder is $f_{vv}$ on the branch. We may
therefore assume it vanishes.

In this step use the following notation on the branch at $\ep=0$,
with primes denoting $\partial_\theta$,
\[
 \begin{array}{llll}
 p=p_-,& q=f_v,& A=f_{uu}q,& b=f_{uv},\\
 G=g_v,& H=g_u q,& c=g_{vv},& D=g_{uv}q,\quad E=g_{uu}q^2 .
 \end{array}
\]
At order $k$ we extract the coefficient of $B^{-k}$
by writing $B=\ep L'$ and
keeping degree zero in $\ep$ as a series in $1/L'$. To verify
the rule, rewrite \eqref{eq:one} for a squared frequency $z$ as
\[
 R=\frac{\ep/z}{1-\ep}\{q+pR-\ep(\partial+a^s)R\}.
\]
Each term at order $k$ uses at most $k$ inverse powers of $z$.
Symmetric expressions in the two inverse squares use their sum
$4B/(B-\ep x)^2$ and product $4/(B-\ep x)^2$.
Thus the worst power at order $k$ is $B^{-k}$. In the slow
equation an extra $1/B$ is accompanied by $\ep$, and exact
polynomial division by $x-B-p$ in the fast row adds no negative
powers of $B$. This proves the rule inductively, including the
evaluation at $x=B+p$.

At degree zero the singleton ratios divided by $q$ are
$1/(y^2-p)$, where the two $y$ have sum $r_i$ and squared sum
$L'$. Their sum $X$ and product $Y$ satisfy
\[
 X=\frac{L'-2p}{D_0},\quad Y=\frac1{D_0},\qquad
 D_0=(L'-x)^2/4-pL'+p^2 .
\]
Let $U,V$ be the extracted pair responses with the fast one
divided by $q$. By \eqref{eq:subsets},
\begin{align*}
 (x-p)U&=V+bX+AY,\\
 (x-L'+\partial+G+HX)V&=HU+c+DX+EY .
\end{align*}
Subscripts now denote coefficients of $(L')^{-k}$. If the
full remainder at order $k$ vanishes, so does its $B^{-k}$
coefficient, tested below after division by $q\ne0$. We use
only this implication. Other Laurent coefficients can already
be nonzero, so Step~3 uses the first failure of full division.
Starting with $U_0=V_0=0$ we obtain
\begin{equation}\label{eq:pairrec}
 \begin{aligned}
 V_k&=(x+G+\partial)V_{k-1}+H(XV)_{k-1}
               -H U_{k-1}-(c+DX+EY)_{k-1},\\
 T_k(x)&=V_k+bX_k+AY_k,\qquad r_k^*=T_k(p)/4,\\
 U_k&=(T_k(x)-4r_k^*)/(x-p).
 \end{aligned}
\end{equation}
Here $x$ is fixed under $\partial$. Exact division would require
$r_k^*=0$ at every step.

For completeness put $P_*=p'+H$. Substitution in
\eqref{eq:pairrec}, using the preceding zero identities on
each line, gives
\begin{equation}\label{eq:six}
 \begin{aligned}
 r_1^*&=b-c/4,\\
 r_2^*&=(3p-G)b+A-D-b',\\
 r_3^*&=3bp^2+Ap-GA-5Hb-3bp'-E-A',\\
 r_4^*&=-P_*(4A+12bp-D),\\
 r_5^*&=-4P_*(4Hb+8Ap+24bp^2+E),\\
 r_6^*&=-4P_*(-5HA-12Hbp+12Ap^2-8Ap'+36bp^3-24bpp').
 \end{aligned}
\end{equation}
These six identities involve only polynomial arithmetic.
They can be checked with $Y_0=Y_1=0$, $Y_2=4$,
\[
 Y_{k+2}=(2x+4p)Y_{k+1}-(x^2+4p^2)Y_k,\qquad
 X_k=Y_{k+1}-2pY_k \quad(k\ge1).
\]
For instance $V_1=-c$, $U_1=0$ and $U_2=4b$ after $c=4b$.
In \eqref{eq:pairrec} one eliminates $c,b',A',D,E$ in order
using \eqref{eq:six}. We substitute in $V_k$ before differentiating
it at the next step, using also the induced identities for
$D',E'$. This is legitimate under successive vanishing on
an interval. The file \texttt{pair\_recursion.py} verifies
exactly the six polynomial identities \eqref{eq:six} in
this order. Eliminating variables requires division only
by constants and $P_*$.
By \eqref{eq:pprime}, $p'=A/p-b\to+\infty$ and $A\to-2$.
Thus $P_*$ is nonzero and the term $-8Ap'$ in the last
parenthesis dominates all its other terms on sufficiently small
sections. This proves the assertion about the single pair.

\step{3}{Simultaneous singularities}
Let $k\le6$ be the first order at which the remainder in the
\emph{full} single-pair division is not identically zero on
the age interval, possibly $k=0$. This bound on $k$ concerns
one pair. The order $n$ in Lemma~\ref{lem:poles} refers to
the normalized integral for all $d$ waves.
By continuity, some Laurent coefficient of the remainder
at order $k$ stays nonzero on a smaller age interval $I$.
Fix $W$ with $\theta_W\in I$, where $p_-(\theta_W)=-W$.
At this age the individual fast divisors are
$D_i=r_i^2+W-B_i$. Their common zero set is
\begin{equation}\label{eq:quad}
 B_i=W+r_i^2,\qquad \sum_i r_i=0,\qquad
 \sum_i r_i^2=-(m_0-1)W .
\end{equation}
The $D_i$ are independent transverse coordinates at generic
points. Variations of the $B_i$ give all directions of sum zero,
and $\sum_i r_i^2$ has nonzero differential on the sum-zero
hyperplane at these points.

We check the remaining divisors. For a set $S$ of whole pairs,
$2\le |S|<m_0$, the fast divisor on \eqref{eq:quad} is
\begin{equation}\label{eq:cluster}
 D_S=2\sum_{i<j,\ i,j\in S}r_i r_j-(|S|-1)W .
\end{equation}
Taking two opposite nonzero entries in $S$ and all others zero
gives $(m_0-|S|)W\ne0$. The sum $B_S$ is also generically nonzero.
If its complement has two or more entries, place both nonzero
entries there. For complement $\{i\}$ use $B_S=-r_i^2$.
Each $B_i$ is nonconstant, so all single-pair remainders are
nonzero generically.

The square roots of the $B_i$ admit independent sign changes
over the function field of \eqref{eq:quad}. Indeed $B_i$ has
a simple zero at a generic point with $r_i=\mathrm i\sqrt W$.
The remaining entries have sum $-\mathrm i\sqrt W$ and squared
sum $-(m_0-2)W$. Subtracting their mean leaves a nonzero squared
sum in at least two free coordinates. The section is smooth of
positive dimension, and the other $B_j$ are generically nonzero
there. No nonempty product of the $B_i$ is therefore a square,
by its odd vanishing order at such a zero. Equivalently one may
continue around each simple zero separately. Hence a signed sum
of split frequencies $\pm\sqrt{B_i/2}$ is generically nonzero.
In a slow divisor with at least two split pairs the distinct
products $\pm\sqrt{B_iB_j}$ cannot cancel identically against
each other or against a sum of whole-pair rates. For one split
and at least one whole pair only the negative sum of the latter
rates remains. The quadric \eqref{eq:quad} is irreducible, since
the quadratic form on the hyperplane is nondegenerate and the
constant is nonzero in dimension at least two. All the exclusions
can thus be made simultaneously.

Within pair $i$, its fast response first has a pole in $D_i$
at order $k$, and this pole is simple. Its slow equation uses
this response one order later. Every occurrence of a pole in $D_i$
requires the pair as a whole block in a recursive partition.
At order $m_0 k$ the coefficient of $\prod_i D_i^{-1}$ therefore
uses exactly the first pole of each pair. No positive order
remains for differentiating a pole, expanding another divisor
or taking a higher moment in the average. This argument also
applies when $k=0$.

\step{4}{The sum over partitions}
The coefficient just obtained is the product of the nonzero
remainders times a rational function $\mathcal T_{m_0}$.
It is the sum over rooted trees on the labelled pairs, with
unordered children and at least two children at every internal
vertex. A vertex with $l$ children contributes $\partial_u^l f$
at the equilibrium at $\theta_W$. Each nonroot internal vertex
also contributes $1/D_S$ for its descendant set $S$.
Indeed at the remaining order zero only fast responses propagate
from the pair poles in \eqref{eq:partition}--\eqref{eq:subsets}.
The root has no divisor by \eqref{eq:moment}.

For $m$ pairs on \eqref{eq:quad} with $m$ in place of $m_0$
we show $\mathcal T_m\ne0$ as a rational function.
For $m=2$ it equals $f_{uu}\ne0$. For $m\ge3$ restrict to
$D_{\{1,2\}}=2r_1r_2-W=0$.
Replacing $r_1,r_2$ by $r'=r_1+r_2$ gives the shorter quadric
and $B_1+B_2=W+(r')^2$. Conversely the two entries are the
roots of $X^2-r'X+W/2=0$. The divisor is simple generically,
since in the shorter variables it equals their squared sum
plus $(m-2)W$, and the roots are distinct generically.
Other divisors containing both entries or neither reduce to those
of the shorter list. For $m\ge4$, one containing just one entry
and additional indices is linear in that root with generically
nonzero coefficient. It cannot vanish identically because
$(r')^2-2W$ has a simple zero on the shorter quadric and is
not a rational square. Indeed fixing $r'=\sqrt{2W}$ leaves a
nonzero centred squared sum on the remaining entries. For $m=3$,
$r_3^2=-W/2$ on the divisor and neither $2r_1r_3$ nor $2r_2r_3$
can equal $W$.

Thus only trees directly joining the first two entries contribute
after multiplication by $D_{\{1,2\}}$ and restriction. Their sum
is $f_{uu}\mathcal T_{m-1}$, nonzero by induction.
Consequently the simultaneous Laurent coefficient of
$\prod_iD_i^{-1}$ at order $m_0k$ is nonzero. Terms
missing one pair may have higher poles in other $D_i$ but
are regular in that pair's transverse coordinate and do
not contribute to this coefficient.
This contradicts the identities in Step~1.
\end{proof}

\section*{Use of AI.}
\begingroup
\hyphenpenalty=10000\relax
OpenAI Codex (GPT-6.3 Astra) was used extensively to assist in developing and checking mathematical arguments, searching the literature, preparing and revising the manuscript, and preparing and running reproducible computational materials. The mathematical conclusions are based on the arguments presented in the paper. The author takes responsibility for the manuscript.
\par\endgroup

\end{document}